\PassOptionsToPackage{hyperfootnotes=false}{hyperref}
\documentclass[a4paper,fleqn]{cas-sc}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{mathtools}

\usepackage{amsthm}
\usepackage{microtype}
\usepackage{bookmark}
\usepackage{enumitem}
\IfFileExists{stix.sty}{%
  \IfFileExists{texmf/fonts/map/dvips/stix/stix.map}{\pdfmapfile{+stix.map}}{}%
}{}

\ExplSyntaxOn
\cs_set:Npn \__first_footerline: { \mbox{} }
\AddToHook{env/Abstract/before}{\box_set_wd:Nn \g_stm_key_box {0pt}}
\ExplSyntaxOff

\hypersetup{bookmarksnumbered=true,bookmarksopen=false,
  pdfauthor={Yang Shen},
  pdftitle={Strong generation, Zhu's algebra and C2-cofiniteness},
  pdfsubject={Cofiniteness criteria for vertex operator algebras},
  pdfkeywords={Vertex operator algebra, strong generation, rationality,
               C2-cofiniteness, Zhu algebra, one-point functions}}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\vac}{\mathbf 1}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator*{\Res}{Res}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Spec}{Spec}
\newcommand{\HH}{\mathbb H}
\newcommand{\calW}{\mathcal W}
\newcommand{\eg}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\transpose}{\mathsf t}
\newcommand{\id}{\operatorname{id}}
\newcommand{\DD}{\mathcal D}
\newcommand{\CC}{\mathcal C}
\newcommand{\m}{\mathfrak m}
\newcommand{\ch}{\mathcal Z}
\begin{document}
\shorttitle{Strong generation, Zhu's algebra and $C_2$-cofiniteness}
\shortauthors{Y. Shen}
\title[mode=title]{Strong generation, Zhu's algebra and
  \texorpdfstring{$C_2$}{C2}-cofiniteness}
\author[1]{Yang Shen}
\cormark[1]
\ead{2411837@tongji.edu.cn}
\affiliation[1]{organization={School of Mathematical Sciences, Tongji University},
  addressline={1239 Siping Road}, city={Shanghai}, postcode={200092}, country={China}}
\cortext[cor1]{Corresponding author}
\begin{abstract}
We prove that a simple vertex operator algebra $V$ is $C_2$-cofinite
if and only if $V$ is strongly finitely generated and Zhu's algebra
$A(V)$ is finite dimensional. For rational vertex operator algebras,
$C_2$-cofiniteness is therefore equivalent to finite strong generation.
We also give a proof of the rationality criterion for simple,
strongly finitely generated $V$ in terms of semisimplicity of
$A(V)$, and a counterexample when simplicity is omitted.

We allow lower-bounded integral gradings. For every vertex operator
algebra $V$ with such a grading, finite strong generation is equivalent to
$C_1$-cofiniteness of the alternating summand of $V\otimes V$
as a module over the fixed-point algebra of the transposition.
Translation acts nilpotently on the $C_1$-quotient of this module,
and its fourth power has finite rank. For nonnegatively graded
$V$, the least uniform nilpotence exponent is six.

For strongly finitely generated $V$ with finite-dimensional $A(V)$,
the modular translates of the one-point traces of simple admissible
modules span a space of dimension at most $\dim(A(V)/[A(V),A(V)])$.
When $V$ is simple, the resulting character estimate allows us
to lift each complex point of $\operatorname{Spec}(V/C_2(V))$
to a formal linear functional annihilating the deformed circle
products.
\end{abstract}
\maketitle
\makeatletter
\pdfstringdef\@pdfauthor{Yang Shen}
\pdfstringdef\@pdfsubject{Cofiniteness criteria for vertex operator algebras}
\makeatother
\setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3pt}

\section{Introduction}

One part of Zhu's conjecture \cite[Section~4.4, pp.~280--281]{Zhu}
asks whether rationality implies $C_2$-cofiniteness.
We use rationality in the sense of complete reducibility of
admissible modules \cite[Section~2]{Reg}.
We show that, for this question, it remains to prove finite
strong generation.

Throughout, a vertex operator algebra (VOA) is defined over
$\C$ and has a lower-bounded integral conformal grading
$V=\bigoplus_{d\in\Z}V_d$ and finite-dimensional weight spaces.
Write $Y(a,z)=\sum_{j\in\Z}a_jz^{-j-1}$, $L(j)=\omega_{j+1}$,
$T=L(-1)$ and $V_+=\bigoplus_{d>0}V_d$.
A finite set $G$ \emph{strongly generates} $V$ if
$V$ is spanned by
$g^1_{-n_1}\cdots g^r_{-n_r}\vac$ with $g^i\in G$,
$n_i\ge1$ and $r\ge0$. The empty word denotes the vacuum
$\vac$. Write
\[
       C_2(V)=\sum_{a\in V}a_{-2}V,\qquad R_V=V/C_2(V).
\]
The $(-1)$-product induces a commutative associative product
on $R_V$, and the zeroth product induces its Poisson bracket.
The VOA is $C_2$-cofinite if $\dim R_V<\infty$.
By Li \cite[Theorem~4.11]{Li}, finite strong generation
is equivalent to finite generation of $R_V$.

\begin{theorem}\label{thm:semi}
Let $V$ be a simple VOA. Then $V$ is $C_2$-cofinite if and
only if $V$ is strongly finitely generated and Zhu's algebra
$A(V)$ is finite dimensional.
\end{theorem}

An admissible module is a weak module
with a $\Z_{\ge0}$-grading in which $a_j$ has degree
$\wt a-j-1$ for homogeneous $a$.

\begin{corollary}\label{thm:main}
For a rational VOA, possibly nonsimple, $C_2$-cofiniteness
is equivalent to finite strong generation.
\end{corollary}
\begin{proof}
Rationality gives a finite-dimensional semisimple $A(V)$
by Dong, Li and Mason \cite[Theorem~8.1]{DLM}. We recall
the decomposition in Shen \cite[Remark~1.4]{Shen}. Shift the
grading of $V$ as an adjoint module to start at level zero.
It is admissible, so it is a direct sum of simple submodules.
They are ideals by skew symmetry and stability under $T$.
A product between distinct summands belongs to their
intersection and hence vanishes. Since $\vac_{-1}$ acts
as the identity, the projection of $\vac$ onto every
summand is nonzero. The direct sum is therefore finite. The projections of $\vac$ and $\omega$ give
each summand a simple VOA structure. Both strong generation
and finite dimensionality of Zhu's algebra pass to these
quotients. Apply Theorem~\ref{thm:semi} and take the direct
sum. The converse follows from Li's theorem.
\end{proof}

To prove Theorem~\ref{thm:semi}, filter Zhu's algebra $A(V)$ by the images of
$V_{\le d}=\bigoplus_{j\le d}V_j$. The leading terms of the
star and circle products give a canonical Poisson surjection
\cite[Proposition~2.17(c)]{DSK}, \cite[Proposition~3.3]{ALY}
\begin{equation}\label{eq:canonical}
                 \eta_V:R_V\twoheadrightarrow\gr A(V).
\end{equation}
See also Gaberdiel and Gannon \cite[Sections~III.1--III.2]{GG}
for a comparison using the weight filtration.

For a simple strongly finitely generated VOA of CFT type,
Arakawa \cite[Conjecture~1 and the paragraph following it]{Ara}
conjectured that the maximal spectra of $\gr A(V)$ and $R_V$
are isomorphic and pointed out the consequence for rational VOAs.
He proved the equality for simple affine vertex algebras at
admissible levels \cite[Theorem~9.5]{Ara}.
Theorem~\ref{thm:semi} settles the case of this conjecture
in which $A(V)$ is finite dimensional. Theorem~\ref{thm:support}
below gives another sufficient condition in terms of a character,
without a dimension bound on $A(V)$.
For a nonnegatively graded classically free vertex algebra,
Song and Zeng \cite[Theorems~1.2 and~1.3]{SZ} prove that
$\eta_V$ is an isomorphism and deduce $C_2$-cofiniteness for
rational VOAs in this class. Their isomorphism already gives
$C_2$-cofiniteness whenever $\dim A(V)<\infty$ in that setting.

For simple $V$, we will show that the kernel of $\eta_V$ is
nilpotent if $R_V$ is finitely generated and $\dim A(V)<\infty$.
Since a finitely generated commutative $\C$-algebra is
finite dimensional if its reduction is finite dimensional,
this proves the reverse implication. The forward implication
follows from \eqref{eq:canonical} and Li's theorem.

For a module $X$ over a VOA $U$ put
\[
        C_1^U(X)=\sum_{a\in U_+}a_{-1}X .
\]
We call $X$ $C_1$-cofinite if $\dim(X/C_1^U(X))<\infty$,
following Huang \cite[Section~1]{HuangDE}.
This differs from the generating-space convention of Karel
and Li \cite[Section~3]{KL}, which includes derivatives and
requires both inputs of the $(-1)$-product to have positive weight.

In CFT type, meaning $V=\C\vac\oplus V_+$, Liu
\cite[Theorem~A]{Liu} proves the equivalence in
Corollary~\ref{thm:main} assuming that every irreducible
admissible module is $C_1$-cofinite. In Liu's proof this
hypothesis gives finite-dimensional spaces of coinvariants
in the sewing argument \cite[Section~3]{Liu}. We use the
growth of the vacuum character to avoid that hypothesis.
Once $C_2$-cofiniteness is known, the following module
statement follows from Shen \cite[Theorems~1.1 and~1.2]{Shen}.

For an automorphism $g$ of finite order, use the convention
of \cite[(1.1) and the subsequent definition of $C_1^g$]{Shen}. If $ga=\eg^{2\pi\ii\alpha}a$,
$0\le\alpha<1$, the modes of $a$ on a $g$-twisted module
$X$ have indices in $\alpha+\Z$. For each integer $j\ge1$,
$C_j^g(X)$ is the sum of $a_nX$ over homogeneous eigenvectors
$a$ and allowed indices $n<1-j$, with the additional restriction
$\wt a>0$ for $j=1$. In particular, $C_1^g(X)$ agrees with
$C_1^V(X)$ for $g=1$, by the translation identity.

\begin{corollary}\label{cor:module}
Let $V$ be a rational, strongly finitely generated VOA.
Every irreducible ordinary $V$-module is $C_1$-cofinite.
More generally, let $g$ be an automorphism of $V$ of finite
order. Every irreducible weak $g$-twisted module $X$ is
ordinary and satisfies $\dim(X/C_j^g(X))<\infty$ for every
integer $j\ge1$.
\end{corollary}
\begin{proof}
By Corollary~\ref{thm:main}, $V$ is $C_2$-cofinite.
So is its quotient $A=V/\operatorname{Ann}_V X$, since
$R_V$ maps onto $R_A$. Taking $I=A$ in
the implication (c)$\Rightarrow$(a) of \cite[Theorem~1.2]{Shen}
gives both ordinariness and
$C_2$-cofiniteness of $X$. We can now apply
\cite[Theorem~1.1]{Shen} to obtain the assertion for all
$j\ge1$. The first assertion follows by taking $g=1$ and $j=1$.
\end{proof}

For $C_2$-cofinite VOAs of CFT type, see Abe, Buhl and Dong
\cite[Proposition~5.2]{ABD} for the untwisted $C_2$ assertion
and Tan \cite[Definition~2.1 and Theorem~2.14]{Tan} for all
$j\ge1$ and finitely generated weak twisted modules.
In the untwisted case Wang and Yang
\cite[Section~3.2, Proposition~3.9]{WY} treat all $j\ge1$
for simple $C_2$-cofinite VOAs allowing negative weights.
For $j\ge2$ and finite-order twists, Cao and Sun
\cite[Proposition~6.4]{CS} start from $C_2$-cofiniteness of
both the algebra and the module. Han and Shen
\cite[Corollary~5.2]{HS} require only $C_2$-cofiniteness of
the VOA and finite generation of the weak twisted module,
allowing negative weights.

Dong and Zhang \cite[Theorem~2]{DZ} prove finite generation
as a vertex algebra if the conformal class in $A(V)$ is
algebraic. Their spanning words allow nonnegative modes.
The step from rationality to finite \emph{strong} generation
is still open. For simple unitary VOAs, Dong, Ren, Xu and
Zhu \cite[Theorem~1 and Proposition~4]{DRXZ} obtain
$C_2$-cofiniteness from algebraicity of the conformal class
alone. In low weights Sun and Yang
\cite[Theorems~1.1, 1.3 and Corollary~1.2]{SYlow} give
classifications. They include the rational cases of strong
generation by $V_2$ and, in CFT type, vertex algebra generation
by $V_1$. For a simple VOA of OZ type strongly generated by
$V_2$, they need only finitely many simple ordinary modules,
a condition implied by $\dim A(V)<\infty$.

\subsection{Two tests for strong generation}

Consider the action of the transposition $\tau$ on $V\otimes V$.
Restriction of the usual vertex operators on the tensor square
makes the alternating summand an ordinary module for the
fixed-point algebra. Its $C_1$-quotient detects whether $V$ has a finite strong
generating set. In CFT type
the $C_1$-quotient of $V$ as its own module is always the vacuum
line, since $a_{-1}\vac=a$ for every positive-weight state $a$.

There is also a test using only the $(-1)$-product on $V$.
It suffices to consider squares of positive-weight vectors,
allowing sums of vectors of different weights. Polarization
then gives the symmetric part of the product. The key point
is a uniform bound on the number of derivatives that can
survive modulo these squares.

\begin{theorem}\label{thm:tests}
For any VOA $V$ put
\[
 U=(V\otimes V)^\tau,\quad
 M=\{v\in V\otimes V:\tau v=-v\},\quad
 \mathcal M=M/C_1^U(M).
\]
Write $T_M$ for the restriction of $T\otimes\id+\id\otimes T$
to $M$ and for the induced operator on $\mathcal M$.
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $V$ is strongly finitely generated.
\item The subspace $\operatorname{span}\{a_{-1}a:a\in V_+\}$
      has finite codimension in $V_+$.
\item The $U$-module $M$ is $C_1$-cofinite.
\item $\dim(\mathcal M/T_M\mathcal M)<\infty$.
\end{enumerate}
If $V_d=0$ for $d<-N$, $N\in\Z_{\ge0}$, then
$T_M^{8N+19}\mathcal M=0$. In every case $T_M^4$ on
$\mathcal M$ has finite rank, including when $\mathcal M$
is infinite dimensional. If $V_d=0$ for $d<0$, one has
$T_M^6\mathcal M=0$, and this exponent is optimal.
For $V$ of CFT type one has
a canonical isomorphism
\[
        \mathcal M/T_M\mathcal M\simeq (R_V)_+/(R_V)_+^2 .
\]
\end{theorem}

In CFT type the last isomorphism is the tensor-degree-one
case of the calculation of Gu and Sun
\cite[Theorems~5.2.6 and~5.2.7]{GS}, after separating the
two eigenspaces in tensor degree two. Their results also give
the equivalence of \textup{(i)}, \textup{(iii)} and \textup{(iv)}
for simple self-contragredient VOAs of CFT type.
Section~\ref{sec:squares} makes the comparison precise.
We estimate derivatives already modulo squares in $V_+$.
This yields \textup{(ii)}, bounds independent of the algebra
for a fixed lower weight bound, and the extension to arbitrary
lower-bounded integral gradings.

For simple $V\ne\C\vac$ the module $M$ is irreducible
by Dong and Mason \cite[Theorem~4.4]{DMG} applied to
$V\otimes V$. See also the compact-group theorem of
Dong, Li and Mason \cite[Theorem~2.4]{Compact}. To see simplicity of the tensor product,
the endomorphisms of the simple adjoint module $V$ are scalars.
Indeed they preserve the finite-dimensional space $V_0$,
so subtracting an eigenvalue there gives an endomorphism
with kernel. By the Jacobson density theorem, the associative algebra
generated by the modes in the first factor can send any
finite linearly independent list to prescribed vectors. Applied to a nonzero tensor in an ideal this produces
a pure tensor, and simplicity in each factor gives the claim.
For any rational $V$, Corollary~\ref{thm:main} and
Theorem~\ref{thm:tests} reduce $C_2$-cofiniteness to
$C_1$-cofiniteness of this one $U$-module. No rationality
assumption on $U$ is needed. The bound on translation comes from
two negative Virasoro modes. To account for nonpositive
weights we use the dependence on the two mode indices,
in particular their parities. For simple VOAs of CFT type,
\textup{(i)} also implies \textup{(iii)} by the relative
$C_2$ estimate of Riesen \cite[Proposition~4.1]{Riesen},
as explained in Section~\ref{sec:squares}.

\subsection{Semisimplicity of Zhu's algebra}

Dong and Jiang \cite[Theorem~5.3]{DJ} state that a simple VOA
is rational if and only if $A(V)$ is semisimple and every
irreducible admissible module is ordinary. See also
\cite[Theorem~6.7]{DJt} for the twisted version. McRae
\cite[Main Theorem~3]{McR} proves that semisimplicity suffices
for a nonnegatively graded simple self-contragredient
$C_2$-cofinite VOA, with further conclusions about the module
category. In CFT type, with semisimple $A(V)$, Damiolini,
Gibney and Krashen \cite[Theorem~4.0.10]{DGK} characterize
rationality by simplicity and ordinariness of the generalized
Verma modules induced from simple tops. Liu
\cite[Section~1.1, p.~2]{Liu} conjectures that finite strong
generation and semisimplicity suffice in CFT type.

Here a semisimple algebra means a semisimple ring. For $A(V)$
this implies finite dimensionality over $\C$. Indeed it is
countable dimensional, so every division algebra in its
matrix decomposition is $\C$. A transcendental element $x$
would give the uncountable linearly independent family
$(x-\lambda)^{-1}$, $\lambda\in\C$, and every algebraic
element in a division algebra over $\C$ is a scalar.

\begin{corollary}\label{cor:rational}
Let $V$ be a simple VOA with a finite strong generating set.
Then $V$ is rational if and only if $A(V)$ is semisimple.
\end{corollary}

To see how this follows from the Dong--Jiang criterion,
the tops are finite dimensional by \cite[Theorem~7.2]{DLM}.
In CFT type a finite strong generating set spans the quotient
by the Karel--Li subspace, together with the vacuum.
Thus \cite[Corollary~3.14]{KL} gives ordinariness.
For the grading used here Lemma~\ref{lem:wordbounds} gives
the required finiteness of the levels.
Section~\ref{sec:moment} gives another proof, independent of
the Dong--Jiang criterion, using Theorem~\ref{thm:semi}
and the complete one-point function criterion of Wang and Yang
\cite[Main Theorem~1.2]{WY}.
Example~\ref{ex:nonsimple} shows why simplicity matters even
in CFT type. It adapts the lattice extension of Han and Shen
\cite[Proposition~2.4]{HS}.

\subsection{A character criterion for the kernel}

For a graded space $X$ with finite-dimensional homogeneous
pieces, write $\ch_X(t)=\sum_a(\dim X_a)\eg^{-ta}$ for
its unshifted character. For a nonnegative grading and
$t>0$ allow the value $+\infty$ if the series diverges.
We will use a second grading of the underlying vertex algebra
of $V$. A conformal grading $H$ is given by a Virasoro vector
$\Omega$ with $\Omega_0=T$ and $\Omega_1=H$. Write $V^H$ for
the resulting graded space. We allow half-integral degrees,
retaining integral mode indices and ordinary locality.

\begin{theorem}\label{thm:support}
Let $V$ be a simple, strongly finitely generated VOA. Suppose
its underlying vertex algebra has a nonnegative half-integral
conformal grading $H$ with finite-dimensional homogeneous spaces,
$V^H_0=\C\vac$ and $\Omega_2 V^H_1=0$. Put $Z(t)=\ch_{V^H}(t)$.
If
\begin{equation}\label{eq:bounded}
 A=\limsup_{t\downarrow0}t\log Z(t)<\infty,\qquad
 \limsup_{t\downarrow0}\frac{Z(t)}{\sqrt{t}\,\eg^{A/t}}>
                                            \frac1{\sqrt{2\pi}} ,
\end{equation}
then the map $R_V\to\gr A(V)$ for the original integral
grading has nilpotent kernel.
\end{theorem}

Thus the two algebras have isomorphic reductions. The criterion
applies when $\log Z(t)=A/t+O(1)$. Dedushenko
\cite[Sections~5.2 and~6.2, especially (5.25) and (6.18)]{Ded}
relates high-temperature traces on a twisted Zhu algebra to
Arakawa's conjecture in the context of the Higgs branch
conjecture of Beem and Rastelli \cite[Conjecture~2]{BR}.
Dong, Ren, Xu and Zhu \cite[Proposition~4.2 and Sections~6--7]{DRXZ}
construct weighted traces that asymptotically annihilate circle
products in a new coordinate. They use positivity to test
algebraicity of $[\omega]$. We instead construct a formal
functional through each point of $\Spec R_V$ that annihilates
the deformed circle products coefficient by coefficient.
Even without finite strong generation, \eqref{eq:bounded}
bounds the Poisson ranks and forces every conformal vector
to have nilpotent class in $R_V$ (Corollary~\ref{cor:conformal}).
The rank-one Heisenberg VOA attains the threshold and shows
it is optimal for this last conclusion.

\subsection{The main steps of the proof}

Section~\ref{sec:squares} proves Theorem~\ref{thm:tests}
independently. For Theorem~\ref{thm:semi} start with
Section~\ref{sec:pairs} and return to Lemma~\ref{lem:positive}
for the trace estimates.

\smallskip
\noindent\emph{From the character to the points of the spectrum.}
Fix a unital algebra homomorphism $\xi:R_V\to\C$.
For each $n\ge1$ we assign degree $n/2$ to states $a$
for which $\xi(Y(a,z)b)=O(z^{-n})$ at infinity for every
$b\in V$. Mode words in these states define a filtration.
A degree bound for translation-invariant rational functions
makes the associated graded $W$ a vertex algebra. We prove
in Proposition~\ref{prop:transfer} that $W$ is simple and
\[
              \ch_{V^H}(t)\le\ch_W(t)\le \eg^{A/t}
                                             \quad(t>0).
\]
For the upper bound we filter $W$ a second time by the
original weight needed to lift a vector. We keep this weight
in Shen's tensor power interpolation
\cite[Propositions~2.1 and~2.3]{ShenF}. The lower bound uses
a determinant of vacuum pairings.

The estimate rules out a nonzero quasi-primary vector of
degree at least one whose zeroth product vanishes on $W$.
This lets us lift the grading of $W$ to the completion of
$V$ at $\xi$. At each point other than the vacuum augmentation,
the fields of weight $1/2$ split off as symplectic bosons. The complementary
factor has growth constant at most $A-\pi^2/3$. This permits
induction on $\lfloor3A/\pi^2\rfloor$. The induction produces
a formal functional specializing to $\xi$ and vanishing on
the deformation of Zhu's circle products. The base case
uses a finite determinant of formal trace identities in
Section~\ref{sec:cylinder}. Section~\ref{sec:induction} then
shows that every point factors through \eqref{eq:canonical}.

\smallskip
\noindent\emph{From Zhu's algebra to the character.}
Given both finiteness hypotheses,
Theorem~\ref{thm:onepoint} bounds the dimension of the space of
modular translates of simple one-point traces by
$\dim(A(V)/[A(V),A(V)])$. The proof in Appendix~\ref{app:modular}
extends Liu's argument \cite[Theorem~A.1]{Liu}. A bound
on the powers of $\log q$ permits the change of grading in
Section~\ref{sec:correct}. In Section~\ref{sec:moment} a high
even moment controls the first moment of a current. This gives
$\log\ch_{V^H}(t)=A/t+O(1)$, as needed for
Theorem~\ref{thm:support}.

\section{Strong generators and the alternating summand}
\label{sec:squares}

We prove Theorem~\ref{thm:tests} in this section. We first
record a fact about strong generators that will also be used
in the proof of convergence of traces.

\subsection{Positive weights in a lower-bounded grading}

Put $R=R_V$ and take a lower bound $-N$ for the weights of $V$,
where $N$ is a nonnegative integer. We recall Li's decreasing
filtration on $V$,
\[
 F^p V=\operatorname{span}\{a^1_{-1-k_1}\cdots a^s_{-1-k_s}w:
                  k_i\ge0,\ \textstyle\sum_i k_i\ge p\}.
\]
Here $F^1V=C_2(V)$, and the commutative differential algebra
$\gr_F V$ is differentially generated by $R$. Multiplication
and derivation are induced by the $(-1)$-product and $T$
\cite[Theorem~2.12 and Corollary~4.3]{Li}. At each fixed
weight this filtration ends in zero. Indeed for any $k\ge2$,
$F^pV\subseteq\sum_{a\in V}a_{-k}V$ for all sufficiently
large $p$ \cite[Theorem~3.5]{Li}, and the latter space is
supported in weights at least $k-1-2N$. Thus the unit
in $R$ is nonzero by \cite[Lemma~3.10]{Li}.

\begin{lemma}\label{lem:positive}
Let $V$ be a strongly finitely generated VOA. There is a
finite homogeneous set $G_+\subset V_+$ such that the vectors
$g^1_{-n_1}\cdots g^r_{-n_r}\vac$, with $r\ge1$, $g^i\in G_+$
and $n_i\ge1$, span $V_+$.
\end{lemma}
\begin{proof}
Use $A=\gr_F V$ with its ordinary weight and filtration degree.
It is differentially generated by finitely many homogeneous
$x_i$ of filtration degree zero. The derivation $\partial$ increases
both gradings by one. The ordinary weight spaces of $A$ are finite
dimensional. In a nonzero differential monomial of positive weight
multiply all nonpositive factors to give a homogeneous $a$ of
weight in $[-N,0]$, taking $a=1$ if necessary. All other factors
have the form $\partial^k y$ with
$y=\partial^{\max(0,1-\wt x_i)}x_i$ of positive weight.
If no such $y$ is nonzero the assertion is immediate. Otherwise
put $H_0=(N+1)(N+\max_y\wt y+1)$, and let $B$ be the unital
differential subalgebra generated by $A_1,\ldots,A_{H_0}$ in the
ordinary grading.

We claim that $a\partial^k y\in B$ for $k\ge N$, for all
homogeneous $a$ of weight between $-N$ and zero.
At $k=N$ this follows from its weight. For the induction use
\[
       a\partial^k y=\partial(a\partial^{k-1}y)
                            -(\partial a)\partial^{k-1}y .
\]
If $\partial a$ has positive weight it has weight one, and otherwise
the induction applies to $\partial a$. As all $y$ belong to
$B$, this deals with every monomial containing a factor
$\partial^k y$ with $k\ge N$. If all $k<N$, multiply $a$
by successive factors until the product has positive weight.
This requires at most $N+1$ factors, and the resulting weight is at
most $H_0$. Thus $A_{>0}\subseteq B$. Lift a bihomogeneous basis of
the indicated finite sum to $G_+$. Products of derivatives lift to
negative mode words by $(T^k a)_{-1}=k!a_{-1-k}$. Subtract the
lifts of each symbol in turn. At fixed weight the filtration ends
in zero, proving the assertion.
\end{proof}

\subsection{A uniform bound for translation}

Put
\[
 \mathcal J=\operatorname{span}\{a_{-1}a:a\in V_+\},
 \qquad B=V/\mathcal J,\qquad \pi:V\to B .
\]
Polarization shows that $\mathcal J$ is the span of
$a_{-1}b+b_{-1}a$ for homogeneous $a,b$ of positive weight.
In particular $\mathcal J$ is graded and stable under $T$.
Write $T$ also for the induced operator on $B$. To bound its
nilpotence exponent we must account for translates of all
nonpositive weight spaces, including the part of $V_0$
outside the vacuum line.

Abe \cite[Lemma~5.4 and Theorem~5.5]{AbeV} uses Virasoro
relations in the $C_2$-quotient of the fixed-point algebra
of the tensor square. In \cite[Section~4.3, (4.19)--(4.22)]{Abe}
he separates the two parities of a mode index in a polynomial
determinant. Here the relations take place in $B$. The
polynomial terms from nonpositive weights will cancel on
subtracting the two parity identities.

\begin{proposition}\label{prop:translation}
Let $V$ be a VOA with $V_d=0$ for $d<-N$, where $N\ge0$ is an
integer. Then
\[
                   T^{6(N+3)}B=0 .
\]
\end{proposition}

We work at a fixed output weight $D$. Write
\[
       [y]=T^{D-e}\pi(y)\in B_D\qquad(y\in V_e,\ e\le D).
\]
Thus $[Ty]=[y]$ for $e<D$. These brackets always refer to
the fixed output weight $D$. For $l\ge2$ and $e+l\le D$ put
\[
 \begin{gathered}
   g_y(l)=(l-2)!\,[L(-l)y],\qquad
   p_y(l)=\tfrac12[(T^{l-2}\omega)_{-1}y+y_{-1}T^{l-2}\omega],\\
   a_l(e)=\frac{1}{2(l-1)}-\frac{e}{2l},\qquad
   b_{l,j}=\frac{(-1)^{j+1}}{2(j+1)!(l+j)}\quad(j\ge1).
 \end{gathered}
\]

\begin{lemma}\label{lem:translateone}
For a homogeneous $y$ of weight $e$ one has
\begin{equation}\label{eq:translateone}
 g_y(l)=p_y(l)+a_l(e)[y]+\sum_{j=1}^{e+N}b_{l,j}[L(j)y].
\end{equation}
The values $p_y(l)$ are zero for $e>0$. For $e\le0$ they
are given on $2\le l\le D-e$ by a polynomial in $l$ of degree
at most $-e$.
\end{lemma}
\begin{proof}
For $v=T^{l-2}\omega$ one has $v_{-1}=(l-2)!L(-l)$. Use
\[
       v_{-1}y-y_{-1}v
        =\sum_{i\ge0}\frac{(-1)^i}{(i+1)!}T^{i+1}(v_i y),
\]
which follows by commuting the two $(-1)$-modes on $\vac$.
Only $i\ge l-2$ contribute. With $i=l-1+j$ the coefficient
after applying brackets and dividing by two is
$(-1)^{j+1}/(2(j+1)!(l+j))$ on $[L(j)y]$. The terms $j=-1,0$
give $a_l(e)[y]$. For the second assertion, $p_y$ vanishes
for $e>0$ by polarization. The translation rule gives
\[
               p_{Ty}(l)=p_y(l)-p_y(l+1)
\]
where both sides are defined. Thus the difference of order
$1-e$ vanishes wherever it is defined for $e\le0$.
If there are at most $1-e$ entries, interpolate them directly.
Otherwise the first $1-e$ entries determine a polynomial of
degree at most $-e$, and the difference equation determines
all subsequent entries.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:translation}]
Set $C=6(N+3)$. For each $D$ we prove $[x]=0$ by induction
on $d=\wt x$ for $-N\le d\le D-C$. If the interval is empty
there is nothing to prove. Suppose the assertion holds at
weights below $d$. Put $X=[x]$ and
\[
 g(l)=p_x(l)+a_l(d)X .
\]
Then $g_x(l)=g(l)$, and $g_{L(j)x}(l)=p_{L(j)x}(l)$ for $j>0$,
by Lemma~\ref{lem:translateone}. In formulas involving a variable
argument use any polynomial extension furnished by the lemma,
using zero for positive weights.

Let $m,k\ge N+2$ with $m+k\le C$. In particular $d+k>0$.
For the central charge $c$ write
\[
 \begin{aligned}
 D_{m,k}&=(m-2)!(k-2)!\,[L(-m)L(-k)x],\\
 H_{m,k}&=\frac{(m-2)!(k-2)!}{(m+k-2)!},\\
 R(m,k)&=\frac{g(k)-g(k+1)}{m-1}-\frac{d\,g(k)}m
               +2\sum_{j=1}^{d+N} b_{m,j}\,p_{L(j)x}(k),\\
 E(m,k)&=\frac{2k-1}{2k(k-1)(m+k-1)}
                  -\frac{d/(k^2-1)+c/12}{m+k}.
 \end{aligned}
\]
We claim that
\begin{equation}\label{eq:doubleidentity}
  2D_{m,k}=(k-m)H_{m,k}g(k+m)+R(m,k)+(-1)^k E(m,k)X .
\end{equation}
We will subtract the identity with $m,k$ interchanged.
The Virasoro commutator cancels the term containing $H_{m,k}$.
For fixed $m$, the only remaining dependence on $k$ that
is not rational is the factor $(-1)^k$.

To prove the identity apply \eqref{eq:translateone} to
$L(-k)x$ and commute $L(j)$ past $L(-k)$. This gives
\begin{align}
 D_{m,k}={}&a_m(d+k)g(k)+
       \sum_{j=1}^{d+N}b_{m,j}\,p_{L(j)x}(k) \notag\\
 &+\sum_{j=1}^{k-2} b_{m,j}(k+j)
                   \frac{(k-2)!}{(k-j-2)!}g(k-j)\notag\\
 &+(k-2)!\left((2k-1)b_{m,k-1}
        +\left(2kd+\frac{k^3-k}{12}c\right)b_{m,k}\right)X .
                                                    \label{eq:doublefull}
\end{align}
Indeed the commutators at $j=k-1,k$ give $L(-1)$ and
the sum of a multiple of $L(0)$ and a scalar. The commutators
at $j>k$ give only lower-weight inputs and vanish after
applying brackets by induction.

Twice the middle sum together with $-kg(k)/m$ from the first
term equals the negative of
\[
 S=\sum_{j=0}^{k-2}(-1)^j\binom{k-2}{j}
         \frac{(k+j)g(k-j)}{(j+1)(m+j)} .
\]
As a rational function of $j$, the fraction in this sum has
the partial fractions
\begin{align*}
 &\frac{(k-1)g(k+1)}{(m-1)(j+1)}
     -\frac{(k-m)g(k+m)}{(m-1)(j+m)}\\
 &\qquad+\frac{(2k-1)X}{2k(m+k-1)(k-1-j)}
     -\frac{kd X}{(k+1)(m+k)(k-j)}
\end{align*}
and a polynomial part of degree at most $N-1$, interpreted as
zero for $N=0$. The polynomial part drops out since $k-2\ge N$.
The identity
\[
 \sum_{j=0}^{r}(-1)^j\binom rj\frac1{j+h}
       =\frac{r!}{h(h+1)\cdots(h+r)}
                 \quad(h>0)
\]
follows by integrating $t^{h-1}(1-t)^r$ on $[0,1]$. Use it
also with $j$ replaced by $k-2-j$ to obtain
\[
 \begin{aligned}
 S={}&\frac{g(k+1)}{m-1}-(k-m)H_{m,k}g(k+m)\\
     &+(-1)^k\left(\frac{2k-1}{2k(k-1)(m+k-1)}
                    -\frac{d}{(k^2-1)(m+k)}\right)X .
 \end{aligned}
\]
Combining $-S$ with the last line of \eqref{eq:doublefull}
multiplied by two proves \eqref{eq:doubleidentity}.

Now $D_{m,k}-D_{k,m}=(k-m)H_{m,k}g(k+m)$ by the Virasoro
relations. Subtract the two versions of \eqref{eq:doubleidentity}.
The factorials cancel, giving
\begin{equation}\label{eq:parity}
 R(m,k)-R(k,m)-(-1)^m E(k,m)X+(-1)^k E(m,k)X=0 .
\end{equation}
Fix $m=N+3$. Regard $k$ as a variable and replace $(-1)^k$
successively by $1$ and $-1$. Both rational expressions
have a common denominator
\[
   k(k-1)(k+1)(k+m-1)(k+m)
                   \prod_{j=\max(1,d)}^{d+N}(k+j).
\]
Indeed $p_{L(j)x}=0$ for $j<d$. Thus at most $N+1$ factors
come from the product. Each nonzero $p_{L(j)x}(k)$ has
degree at most $j-d\le N$, and $g(k)=O(k^N)$ at infinity.
After clearing denominators we obtain two polynomials with
coefficients in $B_D$ of degree at most $2N+6$. The integers
$N+2\le k\le 5N+15$ include $2N+7$ of each parity and satisfy
$m+k\le C$. Neither expression has a pole on this interval.
Hence both vanish identically by \eqref{eq:parity}.
Their difference yields $E(m,k)X=0$ identically.
The first term of $E(m,k)$ has a pole at $k=1-m\le-2$
where the second is regular. Thus $X=0$.

This proves the induction, including the initial weight $-N$.
Taking $D=d+C$ for each $d$ proves the bound.
\end{proof}

\subsection{A single module for the transposition}

Let $\tau$ exchange the tensor factors, let $U=(V\otimes V)^\tau$
and let $M$ be the $(-1)$-eigenspace. Write
\[
          \mathcal M=M/C_1^U(M),\qquad
          T_{\otimes}=T\otimes\id+\id\otimes T .
\]
The restriction $T_M$ of $T_{\otimes}$ to $M$ preserves
$C_1^U(M)$ since $[T_M,a_{-1}]=(T_{\otimes}a)_{-1}$ on $M$
for $a\in U$. For $a,b\in V$ use
\[
 a^\pm=a\otimes\vac\pm\vac\otimes a,\qquad
 a\wedge b=a\otimes b-b\otimes a.
\]

In CFT type the two assertions in the last sentence of the
next lemma follow from Gu and Sun
\cite[Theorems~5.2.6 and~5.2.7]{GS}. We give a direct proof
to account for the nonpositive weights and for every graded
character of $R_V$.

\begin{lemma}\label{lem:alternating}
The following graded linear map intertwines $T$ and $T_M$
\[
     B\longrightarrow\mathcal M,\qquad
     \pi(x)\longmapsto x^-+C_1^U(M).
\]
Its cokernel is finite dimensional and killed by $T_M^{2N+1}$.
For every unital algebra homomorphism $\xi:R=R_V\to\C$ that
vanishes on $R_d$ for $d\ne0$, put $\m_\xi=\ker\xi$. There
is a graded surjection
\[
           \mathcal M/T_M\mathcal M
                         \longrightarrow\m_\xi/\m_\xi^2 .
\]
For $V$ of CFT type the first map is surjective and the
second is an isomorphism at the vacuum character.
\end{lemma}
\begin{proof}
Use the diagonal states as in the permutation identities of
Abe \cite[(3.3)]{Abe}. For $a\in V_+$ and $b\in V$,
\begin{equation}\label{eq:wedge}
           (a^+)_{-1}b^-=(a_{-1}b)^--a\wedge b .
\end{equation}
Taking $a=b$ proves that the indicated map is well defined,
and it commutes with translation. Modulo its image, only wedges
of two states of nonpositive weights are needed. They span a
finite-dimensional space. In $T_M^{2N+1}$ of such a wedge
at least one factor is translated at least $N+1$ times in
each term, hence has positive weight if nonzero. Now
\eqref{eq:wedge} applies. In CFT type the two nonpositive
factors already give zero.

The projection $V\otimes V\to R\otimes R$ is multiplicative
for the $(-1)$-product. Indeed the two mode indices sum
to $-2$, so unless both are $-1$ one is at most $-2$.
It kills $T_{\otimes}(V\otimes V)$. On the alternating subspace of
$R\otimes R$ apply $\id\otimes\xi$. Its image lies in $\m_\xi$
by antisymmetry. For a symmetric positive-weight tensor $a$,
$(\id\otimes\xi)(a)$ also lies in $\m_\xi$ by weight. Therefore
the image of $C_1^U(M)$ lies in $\m_\xi^2$. Surjectivity follows
from the images $\bar x-\xi(\bar x)1$ of $x^-$.

In CFT type $R_+=\m_\xi$ and
$R_+/R_+^2=V_+/(TV+\sum_{a,b\in V_+}\C a_{-1}b)$.
Indeed $a_{-2}b=(Ta)_{-1}b$. Modulo $TV$ the $(-1)$-product
is symmetric by skew symmetry. Thus $B/TB$ is the direct sum
of the vacuum line and $R_+/R_+^2$. As $\vac^-=0$, the
composite just constructed restricts on $R_+/R_+^2$ to the
identity through two surjections. This gives the isomorphism.
\end{proof}

\paragraph{Comparison in CFT type.}
In the notation of Gu and Sun, $W^{(2)}=V\otimes V=U\oplus M$.
Its relative $C_1$-quotient is the sum of the vacuum line and
$\mathcal M$, since $U/C_1^U(U)=\C\vac$.
By \cite[Theorem~5.2.6]{GS} its positive part identifies with
$V_+/\mathcal T_2(V)$, where $\mathcal T_2(V)$ is spanned by
\[
 b\cdot(a\cdot x)+(a\cdot b)\cdot x,\qquad
 a,b\in V_+,\quad x\in V,\qquad a\cdot b=a_{-1}b .
\]
Indeed the isomorphism there sends $a^-$ to $-2a$ modulo
$\mathcal T_2(V)$, so it intertwines translations.
Taking $x=\vac$ gives $\mathcal J\subseteq\mathcal T_2(V)$.
For $x\in V_+$ one obtains the further relation
$(a\cdot b)\cdot x-(a\cdot x)\cdot b$ modulo $\mathcal J$.
After dividing by translation,
\cite[Theorem~5.2.7 with $n=1$, and (5.20)]{GS} gives
$(R_V)_+/(R_V)_+^2$.
For simple self-contragredient $V$,
\cite[Lemma~5.1.5 and Proposition~6.2.1]{GS} give
$T^{16}\omega\in\mathcal T_5(V)\subseteq\mathcal T_2(V)$.
By \cite[Proposition~5.4.1 and Lemma~5.4.2]{GS} translation
is then nilpotent on $\mathcal M$, so finite dimensionality
can be tested after dividing by translation. The equivalence
with finite strong generation follows by graded induction and
\cite[Theorem~4.11]{Li}.

There is another way to deduce \textup{(i)}$\Rightarrow$\textup{(iii)}
in CFT type when $V$ is simple. In $V\otimes V$ take a finite
homogeneous strong generating set of positive weights consisting
of $\tau$-eigenvectors. Filter by the sum of the generator
weights, as in \cite[Section~5.1]{Riesen}. The associated
graded is commutative and associative for the $(-1)$-product,
with translations of these generators as algebra generators.
In the alternating part, every monomial of length at least two
has a positive invariant factor and an alternating complement.
Indeed, it contains either an invariant letter or at least
three alternating letters. The invariant factor and its
complement lift to states of the same parity by averaging.
Their $(-1)$-product lies in $C_1^U(M)$. Induction on the
filtration therefore leaves only single alternating letters
and their translates. By \cite[Proposition~4.1, $s=1$]{Riesen}
all sufficiently high such translates vanish in the relative
$C_2$-quotient. They vanish in $\mathcal M$ as well, since
projection onto $M$ preserves the relative relations and
$u_{-2}m=(Tu)_{-1}m$ for $u\in U$, $m\in M$.

\begin{proof}[Proof of Theorem~\ref{thm:tests}]
Assume first that $V$ is strongly finitely generated.
Use $G_+$ from Lemma~\ref{lem:positive}. Modulo $TB$, positive
weights are spanned by its image. Indeed for a word of length
at least two the outer negative mode can be written as a
$(-1)$-mode of a derivative divided by a factorial. Both
inputs then have positive weight, and their product is symmetric
modulo $TV$, hence zero in $B/TB$. A word of length one is a
translate of a generator up to a scalar. Thus $B/TB$ is finite
dimensional. By Proposition~\ref{prop:translation}, lifts of
a basis and fewer than $6(N+3)$ successive translations of
those lifts span $B$. This proves the second condition. It
implies the third by Lemma~\ref{lem:alternating}. The fourth
is immediate from the third. In all cases $T_M^{2N+1}\mathcal M$
lies in the image of $B$, so the asserted bound follows from
$2N+1+6(N+3)=8N+19$. Lemma~\ref{lem:alternating} also gives the isomorphism in
CFT type. The improvement for $N=0$ and optimality are proved in
Proposition~\ref{prop:six}. The rank assertion is
Proposition~\ref{prop:four}.

Suppose now that $\mathcal M/T_M\mathcal M$ is finite dimensional. In $R$
let $I$ be the homogeneous ideal generated by $R_{<0}$ and
the Jacobson radical of $R_0$. It is generated by finitely many nilpotents, since
the grading is bounded below and $R_{\le0}$ is finite dimensional.
In particular $I$ is nilpotent. Then $S=R/I$ is nonnegatively
graded with $S_0$ a finite product of copies of $\C$. For
each primitive idempotent $e$ of $S_0$ the projection $R\to eS$
followed by augmentation gives a character $\xi$ as in the lemma.
Consequently
\[
     \m_\xi/\m_\xi^2 \ \twoheadrightarrow\
                   (eS)_+/(eS)_+^2
\]
has finite-dimensional source. Homogeneous lifts of a basis
on the right generate $eS$ over $\C e$ by induction on weight.
Thus $S$ is finitely generated. Lift its generators to $R$ and
adjoin the chosen ideal generators of $I$. The subalgebra $R'$
so obtained satisfies $R=R'+I$ and $I^k\subset R'+I^{k+1}$
for $k\ge1$, by reducing the coefficients of the products of
ideal generators modulo $I$. Hence $R'=R$ by nilpotence.
Li's theorem gives finite strong generation.
\end{proof}

\subsection{The optimal exponent in nonnegative gradings}

When $N=0$ the parity argument can be replaced by two
commutators. We include the case $\dim V_0>1$. In this case
the terms contributed by $V_0$ must be retained.

\begin{proposition}\label{prop:six}
For every nonnegatively graded VOA $V$ one has
$T^6B=0$ and $T_M^6\mathcal M=0$. The exponent six is best
possible for both quotients, even for VOAs of CFT type.
\end{proposition}
\begin{proof}
Use brackets at output weight $D$ as in
Lemma~\ref{lem:translateone}. For $x\in V_d$ suppose that all
vectors obtained from $x$ by nonempty products of positive
Virasoro modes vanish in brackets. Then \eqref{eq:doublefull}
holds for $m,k\ge2$ with $m+k\le D-d$. Indeed this vanishing
is all that was used of the induction hypothesis. For $y\in V_0$
the polynomial $p_y$ is constant. In particular for $d>0$
only $p_{L(d)x}$ can contribute to the sum of such polynomials
in \eqref{eq:doublefull}.

Subtract the two orders in \eqref{eq:doublefull}, subtract
the commutator and divide by $(m-2)!(k-2)!$. For $d>0$
the result is
\[
             R_{m,k}(d)[x]+S_{m,k}(d)p_{L(d)x}(2)=0 .
\]
Here $S_{m,k}(d)=(b_{m,d}-b_{k,d})/((m-2)!(k-2)!)$, and
the required entries are
\begin{equation}\label{eq:smallrows}
\begin{array}{c|ccc}
(m,k)&R_{m,k}(d)& S_{m,k}(1)&S_{m,k}(2)\\ \hline
(2,3)&(c+4d-10)/60&1/48&-1/240\\
(2,4)&(2d-3)/90&1/60&-1/288 .
\end{array}
\end{equation}
For example the coefficient of $[x]$ is read directly from
\eqref{eq:parity} by setting $g(l)=a_l(d)$, $X=1$, and all
$p$'s to zero, then dividing by $2(m-2)!(k-2)!$.
For $d=0$ the constant $p_x$ cancels in $R(m,k)$, so
$R_{m,k}(0)[x]=0$. The second row at $D=6$ proves $T^6\pi V_0=0$.

Take $y\in V_0$ and $x=L(-2)y$. Then
$L(1)x=3Ty$ and $L(2)x=(c/2)y$. At $D=7,8$ all the required
lower brackets vanish and $p_y(2)=[x]$. The first row at
$D=7$ and the second at $D=8$ give
\[
      (7c-16)T^5\pi x=0,\qquad (32-5c)T^6\pi x=0 .
\]
In particular $T^6\pi L(-2)V_0=0$. Here at least one of $7c-16$ and $32-5c$ is nonzero.
For $x\in V_1$ take $D=7$.
If $c\ne16/7$ then $p_{L(1)x}(2)=[L(-2)L(1)x]=0$, and the
second row suffices. At $c=16/7$ the two rows have nonzero
determinant $(6c-31)/21600$ at $d=1$. Thus $T^6\pi V_1=0$.
For $d\ge2$ take $D=d+6$ and induct on $d$. All lower
brackets vanish by induction, and $p_{L(d)x}(2)=0$ since
$D\ge8$. The second row proves $T^6\pi V_d=0$.

Let $f(x)$ be the image of $x^-$ in $\mathcal M$.
By Lemma~\ref{lem:alternating} it remains to treat
$a\wedge b$ with $a,b\in V_0$. Its translate maps to
$f(x)$ for $x=a_{-2}b-b_{-2}a$ by \eqref{eq:wedge}.
Here $L(1)x=0$, since for $a\in V_0$ the commutator
$[L(1),a_{-2}]$ is zero. At output weight $D=6$ the first row of
\eqref{eq:smallrows} gives $(c-6)T_M^5 f(x)=0$.
To include $c=6$ we use a third factor in the product.

For $u,v,w\in V_+$ write $u\cdot v=u_{-1}v$. Applying
$(u^+)_{-1}$ to $v\wedge w$ and using \eqref{eq:wedge} yields
\begin{equation}\label{eq:triple}
              f((u\cdot v)\cdot w)=f((u\cdot w)\cdot v).
\end{equation}
Take $u=v=\omega$ and $w=x$. By antisymmetry modulo squares,
the right side of \eqref{eq:triple} equals $-f(L(-2)^2 x)$.
The iterate formula gives
\[
  (\omega_{-1}\omega)_{-1}x
    =L(-2)^2 x+2\sum_{j\ge0}L(-3-j)L(j-1)x .
\]
Since $x$ has weight one and is killed by all positive
Virasoro modes, \eqref{eq:triple} reduces to
\[
            f\big(L(-2)^2x+L(-3)Tx+L(-4)x\big)=0 .
\] We can therefore use the bracket identities
at $D=5$ and apply $B\to\mathcal M$ afterwards.
The first term is $(10-c)T_M^4 f(x)/96$ by
\eqref{eq:doublefull} with $m=k=2$, and the other two give
$T_M^4f(x)/16$ by $L(-3)T=TL(-3)-2L(-4)$ and
\eqref{eq:translateone}. Thus $(16-c)T_M^4 f(x)=0$.
Together the two equations give $T_M^5 f(x)=0$ as required.

For optimality consider the universal Virasoro vacuum VOA,
specializing to $c=16/7$ at the end of the computation.
We use the presentation of Gu and Sun
\cite[Definition~5.1.1 and Theorem~5.2.6]{GS} described above.
For any $V$ of CFT type the map $x\mapsto f(x)$ identifies
$\mathcal M$ with the quotient of $V_+$ by the linear span
of $u\cdot v+v\cdot u$ and
$(u\cdot v)\cdot w-(u\cdot w)\cdot v$ for $u,v,w\in V_+$. For completeness,
$C_1^U(M)$ is spanned by the images of the $(a^+)_{-1}$,
$a\in V_+$. Indeed the other symmetric states are spanned by
$(a^+)_{-1}b^+-(a\cdot b)^+$ for $a,b\in V_+$. The iterate
formula for the $(-1)$-mode of the first term has only
negative modes of diagonal states as outer factors, which
are $(-1)$-modes of diagonal derivatives up to scalars.
Modulo the two indicated families of relations the inverse
sends $x^-$ to $x$ and $a\wedge b$ to $a\cdot b$ for
$a,b\in V_+$. These rules kill the diagonal images by
\eqref{eq:wedge} and \eqref{eq:triple}.

For this computation only, replace the output-weight brackets
by the notation $[i_1,\ldots,i_s]=L(-i_1)\cdots L(-i_s)\vac$
for basis vectors of the universal Virasoro vacuum module,
where $i_1\ge\cdots\ge i_s\ge2$.
Order the basis of weight seven as $[3,2,2]$, $[4,3]$,
$[5,2]$, $[7]$. In these coordinates the symmetric products
of the four pairs
\[
   ([2],[3,2]),\quad ([2],[5]),\quad ([3],[2,2]),\quad ([3],[4])
\]
give the rows
\[
  \begin{pmatrix}
       2&1&3&c/2\\
       0&0&2&3\\
       2&10&10&4c+7\\
       0&2&0&1
  \end{pmatrix}.
\]
All nonzero relations of the form \eqref{eq:triple} at
weight seven have inputs of weights $2,2,3$ in some order.
As $V_2$ and $V_3$ are one dimensional and the last two
slots are alternating, there is only one such row up to
scalars. With inputs $[2],[2],[3]$ it equals the third row
minus the first. These entries follow by ordering negative
modes and using, for $l\ge2$,
\[
 (L(-l)v)_k w=\sum_{i\ge0}\binom{l+i-2}{i}
 \big(L(-l-i)v_{k+i}w+(-1)^l v_{k+1-l-i}L(i-1)w\big).
\]
The determinant is $4(7c-16)$, while rows one, two and four
are independent in the first three columns. At $c=16/7$
the functional with row of values
\[
               (27/14,\,-1/2,\,-3/2,\,1)
\]
annihilates all four relations and hence also the triple
relation. Thus $[7]$ survives in $\mathcal M$.
As $T^5\omega=5![7]$
and $B\to\mathcal M$ intertwines translation, the fifth
power is nonzero on both quotients.
\end{proof}

\subsection{The rank of the fourth power}

\begin{proposition}\label{prop:four}
Let $V$ be a VOA of central charge $c$ with weights bounded
below by $-N$, $N\in\Z_{\ge0}$. Put $C=6$ if $N=0$ and
$C=6(N+3)$ otherwise. Then
\[
 (T_M^5\mathcal M)_D=0\quad(D\ge C+2),\qquad
 (T_M^4\mathcal M)_D=0\quad(D\ge C+2,\ D\ne6-c/16).
\]
In particular $T_M^4$ has finite rank even when strong finite
generation is not assumed.
\end{proposition}
\begin{proof}
Fix $D\ge C+2$ and write $[y]$ as in
Lemma~\ref{lem:translateone}. By Propositions~\ref{prop:translation}
and~\ref{prop:six}, $[y]=0$ whenever $\wt y\le2$. For $y$ of weight $e\le0$
the first $1-e$ values of $p_y(l)$, at $2\le l\le2-e$,
are therefore zero. By the polynomial bound the entire function
on the interval is zero. Thus \emph{all} the $p_y$ vanish at
this output weight.

We first obtain $[x]=0$ in $B_D$ for $x\in V_d$, $d\le D-6$.
This holds through $d=2$. Induct on $d\ge3$. The calculation
of \eqref{eq:doublefull} for $m,k\ge2$ with $m+k\le D-d$
uses only that $d+k>0$ and that the lower brackets vanish.
In particular the coefficient of $[x]$ from $(2,4)$ in
\eqref{eq:smallrows} is still $(2d-3)/90$, proving the claim.
Here we use the direct commutator calculation, independently
of the large indices used for interpolation.

Write $[x]_M$ for the image of $[x]$ in $\mathcal M$. If
$d\ge3$, $D-d\ge4$, and $[y]_M=0$ for $\wt y<d$, we claim
\begin{equation}\label{eq:cubichigh}
                   (c+16d-32)[x]_M=0.
\end{equation}
Indeed take $u=v=\omega$, $w=x$ in \eqref{eq:triple}.
The iterate formula and polarization give
\[
     [L(-2)^2 x]_M+\sum_{j\ge0}[L(-3-j)L(j-1)x]_M=0.
\]
The terms at $j\ge2$ vanish by \eqref{eq:translateone}, since
all their lower brackets and all $p$'s vanish after projection.
Use $L(-3)T=TL(-3)-2L(-4)$ for $j=0$ and $L(0)x=dx$ for
$j=1$. By \eqref{eq:doublefull} and \eqref{eq:translateone}
the total coefficient of $[x]_M$ is
\[
 a_2(d+2)a_2(d)+3b_{2,1}+(4d+c/2)b_{2,2}
       +a_3(d)+(d-2)a_4(d)/2=-(c+16d-32)/96.
\]
This proves \eqref{eq:cubichigh}.

For $d=D-5$ the lower brackets vanish by the first induction.
Both \eqref{eq:cubichigh} and the $(2,3)$ row give relations
on $[x]_M$. Their coefficients cannot both be zero, since this
would give $12d=22$. Thus $[x]_M=0$. For $d=D-4$ the lower
brackets now vanish in $\mathcal M$, so \eqref{eq:cubichigh}
applies once more. Its only possible exception is $D=6-c/16$.
This proves both assertions since every positive weight of
$\mathcal M$ is in the image of $B$ by \eqref{eq:wedge}.
\end{proof}

For $V$ of CFT type write $Q=(R_V)_+/(R_V)_+^2$.
An immediate consequence is the comparison
\[
     \dim Q_D\ \le\ \dim\mathcal M_D\
               \le\ \sum_{i=0}^3\dim Q_{D-i}
             \qquad(D\ge8,\ D\ne6-c/16).
\]
Indeed $T_M^i$ maps $Q=\mathcal M/T_M\mathcal M$ onto
$T_M^i\mathcal M/T_M^{i+1}\mathcal M$ with degree shift $i$.
Proposition~\ref{prop:four} with $N=0$ accounts for the last
step of the filtration. Thus the two sequences of dimensions
control each other in high weights, independently of any
rationality assumption.

\section{The vacuum pairing}\label{sec:pairs}

In Sections~\ref{sec:pairs}--\ref{sec:induction} we use vertex
algebras graded by $\frac12\Z_{\ge0}$, with $\C\vac$ in degree
zero and $\deg a_j=\deg a-1-j$. We use $H$ for the degree
operator and $\chi$ for the vacuum coefficient. Homogeneous
pieces need not be finite dimensional unless specified.
We will apply the following facts both to the grading in
Theorem~\ref{thm:support} and to a grading constructed at a point.

For the single-mode spanning property see Li
\cite[Lemma~6.1.1]{LiThesis} and Dong and Mason
\cite[Proposition~4.1 and Remark~4.3]{DMG}.
We give the coefficient form since
we will need it without a restricted dual.
In any weak module, a mode word on $w$ is a sum of single modes
$a_m w$ of the same total degree, for homogeneous inputs. Indeed, choose
$L\ge0$ with $a_k w=0$ for $k\ge L$. Comparing the coefficients of
$x_0^{L-m-1}x_2^{-n-1}$ in weak associativity gives
\begin{equation}\label{eq:singlemode}
 \sum_{i\ge0}\binom{L-m+i-1}{i} a_{m-i}b_{n+i}w
 =\sum_{i=0}^L\binom Li(a_{m-i}b)_{n+i}w .
\end{equation}
On the product side $x_0+x_2$ is expanded in nonnegative powers of
$x_2$. Descend on $n$ starting above the truncation bound for $b$
on $w$, simultaneously for all $m$, and then induct on word length.

\begin{lemma}\label{lem:primaryspaces}
Let $W$ be a simple graded vertex algebra as above. Suppose
there is a degree $-1$ operator $L$ with
$\chi L=0$, $[L,T]=2H$ and
\begin{equation}\label{eq:mobgram}
 [L,Y(u,z)]=Y(Lu,z)+2zY(Hu,z)+z^2\partial_zY(u,z).
\end{equation}
For each $a\in\frac12\Z_{\ge0}$ the bilinear form
\begin{equation}\label{eq:pair}
       (v,w)_a=\chi(v_{2a-1}w),\qquad v,w\in W_a
\end{equation}
is nondegenerate. With $P_a=W_a\cap\ker L$ one has
\[
        W=\C\vac\ \oplus\!
          \bigoplus_{\substack{a>0\\ j\in\Z_{\ge0}}} T^jP_a .
\]
Translation is injective in positive degrees.
\end{lemma}
\begin{proof}
We call vectors in $\ker L$ \emph{quasi-primary}. For quasi-primary
$u\in W_a$ with $a>0$ one has
\[
           L T^j u=j(2a+j-1)T^{j-1}u\qquad(j\ge1).
\]
The spaces $W_{1/2}$ and $W_1$ are quasi-primary by the
grading and $\chi L=0$. Induct on the degree $b>1$.
On each summand $T^jP_a$ of $W_{b-1}$ the operator $LT$
acts by the nonzero scalar $(j+1)(2a+j)$. Hence $T$ is
injective on $W_{b-1}$, and for $v\in W_b$ we have
$v-T(LT)^{-1}Lv\in P_b$. This gives
$W_b=P_b\oplus TW_{b-1}$ and proves both assertions about
translation.

For nonzero quasi-primary $u\in W_a$, $a>0$, there is a least
$b>0$ with $a+b$ integral and $\chi(u_{a+b-1}W_b)\ne0$.
Indeed the ideal generated by $u$ is spanned by mode words
on the $T^j u$ for $j\ge0$, by the translation rule and skew
symmetry. One of these words has nonzero vacuum coefficient
by simplicity. Commute the translations to the left, using
$\chi T=0$, and apply \eqref{eq:singlemode}. This gives a
vacuum coefficient with $u$ in the second slot, and skew
symmetry puts it first. The other input cannot be the vacuum.
Commuting $L$ through
$u_{a+b-2}$ on $W_b$ gives
\[
  (a-b)\chi(u_{a+b-1}w)=-\chi(u_{a+b-2}Lw).
\]
The right side vanishes by minimality, so $a=b$. Also
$\chi(u_{2a-1}TW_{a-1})=0$ by $\chi T=0$ and minimality.
Thus the restriction of \eqref{eq:pair} to $P_a$ has zero
left kernel. Skew symmetry gives $(v,u)_a=(-1)^{2a}(u,v)_a$,
so the right kernel is zero as well.

For $u\in P_a$, $v\in P_b$ the same commutator shows that
$\chi(Y(u,x-y)v)$ vanishes for $a\ne b$ when $a+b$ is
integral. For $a+b$ nonintegral this follows from the grading.
When $a=b$ we have
\[
 \chi(Y(u,x)Y(v,y)\vac)=\chi(Y(u,x-y)v)
                         =(u,v)_a(x-y)^{-2a}.
\]
Differentiating $j$ times in each variable inserts $T^j$
in both slots and gives
\[
 (T^j u,T^j v)_{a+j}
     =(-1)^j\prod_{k=0}^{2j-1}(2a+k)\,(u,v)_a .
\]
For $a>0$ this scalar is nonzero. The summands at any fixed
degree are mutually orthogonal, which proves nondegeneracy.
The assertion on $W_0$ follows from $(\vac,\vac)_0=1$.
\end{proof}

All degree-one states are quasi-primary because $\chi L=0$.
If $H=\Omega_1$ is a conformal grading, then $L=\Omega_2$
satisfies \eqref{eq:mobgram} and $[L,T]=2H$. Conversely,
if $S\in W_2$ satisfies $LS=0$ and $S_0=T$, the identity
$[L,S_0]=2S_1$ gives $S_1=H$. In this case $S$ is a conformal
vector. Indeed $S_j S=0$ for $j\ge4$, $S_3 S$ is scalar by
degree, and skew symmetry gives $S_2 S=0$.

\section{A graded vertex algebra at a point}\label{sec:gram}

Let $V$ be a graded vertex algebra as in Section~\ref{sec:pairs}
with finite-dimensional homogeneous spaces. Let $\xi$ be any
complex point of $R_V$. We write $\xi$ also for the composite
$V\to R_V\xrightarrow{\xi}\C$. No compatibility of $\xi$ with
the grading is assumed. Liu \cite[Sections~4 and~7.2]{Liu}
uses Ward identities at such points and, under the hypotheses
of his Theorem~A, applies his Lemma~7.5 to show that the
augmentation is the only point. Here we use the homogeneous parts of
correlation functions evaluated at $\xi$ to construct a graded
vertex algebra $G$ and a simple quotient $W$. At this stage
the homogeneous spaces of $G$ and $W$ may be infinite
dimensional. Under a growth hypothesis on $V$,
Proposition~\ref{prop:transfer} proves that these spaces are
finite dimensional and that $G\to W$ is an isomorphism.

\subsection{A bound for translation-invariant rational functions}

\begin{lemma}\label{lem:decay}
Let $f$ be a nonzero translation-invariant rational function of
$z_1,\ldots,z_s$, homogeneous of degree $-D$, with poles only on
diagonals. For each $i$ let $n_i$ be an integer such that
$f=O(z_i^{-n_i})$ as $z_i\to\infty$, with the other variables
fixed at generic values. Then
\[
  2D\ge\sum_i n_i .
\]
At equality one has
\begin{equation}\label{eq:mob}
   \sum_i (z_i^2\partial_{z_i}+n_i z_i)f=0.
\end{equation}
\end{lemma}
\begin{proof}
Write $f=P/\prod_{i<j}(z_i-z_j)^{p_{ij}}$ with polynomial $P$.
Let $p_i$ be the sum of the exponents incident to $i$ and
$m_i=p_i-n_i$. Thus $\deg_{z_i}P\le m_i$ and $m_i\ge0$.
On the finite space of polynomials of these separate degree bounds
take the operators
\[
 e=\sum_i\partial_{z_i},\qquad
 h=\sum_i(m_i-2z_i\partial_{z_i}),\qquad
 g=\sum_i(m_i z_i-z_i^2\partial_{z_i}).
\]
They satisfy $[e,g]=h$, $[h,e]=2e$ and $[h,g]=-2g$.
Translation invariance gives $eP=0$. Put
$\lambda=\sum_i m_i-2\deg P=2D-\sum_i n_i$, so $hP=\lambda P$.
Let $k\ge1$ be minimal with $g^kP=0$, which exists since
$g$ raises total degree. Then
\[
  0=eg^kP=k(\lambda-k+1)g^{k-1}P .
\]
Thus $\lambda=k-1\ge0$, and $\lambda=0$ implies $gP=0$.
Dividing this identity by the denominator gives \eqref{eq:mob}.
\end{proof}

\subsection{The filtration from two-point functions}

Write $I=\ker(\xi:V\to\C)$. For integers $n\ge1$ put
\begin{align}
 [a,b]_n&=\xi(a_{n-1}b),\\
 D_n&=\{a\in I:[a,b]_j=0\text{ for }1\le j<n,\ b\in V\}.
                                                   \label{eq:dn}
\end{align}
The notation $[a,b]_n$ here denotes a scalar. Translation and
skew symmetry give
\begin{equation}\label{eq:gramrules}
 [a,b]_n=(-1)^n[b,a]_n,\qquad
 [Ta,b]_n=-(n-1)[a,b]_{n-1}=-[a,Tb]_n,
\end{equation}
with the translation terms zero at $n=1$. In particular
$TD_n\subset D_{n+1}$.

Regard a letter as a state $a\in D_n$ together with the
choice of $n$. Assign it degree $n/2$, independently of the
original grading. The same state can occur with different
choices of $n$. Put $C^\lambda V=V$
for $\lambda\le0$. For $\lambda\in\frac12\Z_{>0}$ let $C^\lambda V$
be the span of
\begin{equation}\label{eq:allwords}
 a^1_{m_1}\cdots a^s_{m_s}\vac,\qquad
 a^i\in D_{n_i},\quad m_i\in\Z,\quad
 \sum_i(n_i/2-m_i-1)\ge\lambda .
\end{equation}
The use of arbitrary mode indices here is important.

\begin{lemma}\label{lem:gramfil}
One has $C^{1/2}V=I$, $C^1V=D_2$ and
\begin{equation}\label{eq:tangentfil}
 (C^\lambda V)_m C^\mu V\subset C^{\lambda+\mu-m-1}V,
 \qquad TC^\lambda V\subset C^{\lambda+1}V .
\end{equation}
Thus the associated graded space
$G=\bigoplus_{\lambda\in\frac12\Z_{\ge0}} C^\lambda V/C^{\lambda+1/2}V$
is a graded vertex algebra with $G_0=\C\vac$.
\end{lemma}
\begin{proof}
Consider the homogeneous part of degree $-D$ of
\[
 \xi\big(Y(a^1,z_1)\cdots Y(a^s,z_s)\vac\big).
\]
We expand initially in the order $|z_1|>\cdots>|z_s|$.
Each such part comes from a translation-invariant rational
function with poles only on diagonals. Indeed for homogeneous inputs
this part uses the functional on a single original weight,
so the usual rationality and permutation of fields apply.
For example multiplying by pairwise locality factors permits
each field to be placed last. The product then has only
nonnegative powers of that variable, so in fixed total degree
it is polynomial.
Translation invariance follows from $\xi T=0$. For general
inputs take the finite sum over their original homogeneous
components. The following decay assertion is made for this
sum, since the $D_n$ need not be homogeneous in the original
grading. If $a^i\in D_{n_i}$, put that input first in the
expansion at infinity in $z_i$.
Its coefficients for negative modes vanish since
$\xi(a_{-1}b)=\xi(a)\xi(b)$ and $\xi(a_{-1-j}b)=0$ for $j>0$.
The coefficients for $0\le m_i<n_i-1$ vanish by \eqref{eq:dn}.
For a fixed monomial of the other variables, projection to
total degree $-D$ just selects the corresponding exponent of
$z_i$. Thus the decay is at least $n_i$ in $z_i$.
A word in \eqref{eq:allwords} is tested at $D=\sum_i(m_i+1)$.
If its assigned degree is positive the rational function
vanishes by Lemma~\ref{lem:decay}. Thus $C^{1/2}V\subset I$,
and the reverse inclusion follows from $D_1=I$.

The product bound holds by definition for a single letter.
For a word in the first slot, induct on its length by the
iterate formula. The two mode indices in each term have
the same sum, so the degree changes add as asserted. At
nonpositive filtration steps use $V=\C\vac+I$ to take
representatives of nonnegative assigned degree. The empty
word has degree zero. The iterate formula is applied to each
fixed input, so both sums truncate.
The translation bound follows by the product rule.
These bounds give the graded vertex algebra by passing the
component identities to symbols. Finally $D_2\subset C^1 V$,
and if $a\in C^1 V$, then $a_0 I\subset I$ by the product bound.
Thus $a\in D_2$.
\end{proof}

\subsection{The simple quotient and the projective vector fields}

Write $\chi$ for projection to degree zero, identified with $\C$.
Let $J_0$ be the subspace of $G$ killed by all functionals
$\chi a^1_{m_1}\cdots a^s_{m_s}$, including $\chi$, where the
letters now mean symbols of $D_n$ in degree $n/2$.
It is a homogeneous ideal. In fact it is stable under all
letter modes, hence under all modes by \eqref{eq:allwords}
and the iterate formula. It is stable under $T$ by commuting
$T$ to the left and using $\chi T=0$. Put
\[
                             W=G/J_0 .
\]
Any nonzero homogeneous vector of $W$ gives the vacuum by some
word of letter modes after scaling. For an arbitrary vector use
a word detecting its highest degree, which kills the lower
degrees. In particular $W$ is simple.

\begin{lemma}\label{lem:mob}
The degree operator $H$ on $W$ admits an operator $L$ as in
Lemma~\ref{lem:primaryspaces}. Every letter is quasi-primary for it.
\end{lemma}
\begin{proof}
The vacuum function of any list of letters on $W$ is the
homogeneous part at $2D=\sum_i n_i$ of the function in
Lemma~\ref{lem:gramfil}, or zero if $D$ is nonintegral.
For a word of total assigned degree zero, apply
\eqref{eq:tangentfil} from the right. If at any step the
representative lies in strictly higher filtration than the
assigned degree, the final state lies in $C^{1/2}V=\ker\xi$.
This also covers an intermediate negative assigned degree.
All remaining coefficients are products of symbols with output
in $G_0$, which the quotient to $W$ preserves. Consequently the vacuum
function on $W$ satisfies \eqref{eq:mob}. On formal words of modes of the letters define
$L$ by $L\vac=0$ and
\[
                     [L,u_j]=(n-2-j)u_{j+1}
        \quad(u\text{ a letter of degree }n/2).
\]
Taking coefficients in \eqref{eq:mob} says precisely that
$\chi$ vanishes on $L$ of every word. If a linear combination
of words vanishes in $W$, apply $L$ after prefixing it by any
other word and take $\chi$. All terms where $L$ acts on the
prefix vanish, so $L$ of the given combination belongs to
the common kernel of the defining tests. This proves that
$L$ is well defined on $W$. Using $[T,u_j]=-j u_{j-1}$
gives $[[L,T],u_j]=(n-2-2j)u_j=[2H,u_j]$.
Both $[L,T]$ and $2H$ kill $\vac$, so $[L,T]=2H$ on $W$.

Equation \eqref{eq:mobgram} holds on the letters by definition
and creation. To pass from $u,v$ to $u_jv$, apply the identity
to the two fields at $x,z$ and expand at $x=z+y$ by associativity.
The vector field $x^2\partial_x+z^2\partial_z$ becomes
$z^2\partial_z+(2zy+y^2)\partial_y$. On taking the coefficient
of $y^{-j-1}$ the terms independent of $z$ acting on the inputs
give
\[
 (Lu)_jv+u_j Lv+(2\deg u-2-j)u_{j+1}v=L(u_jv)
\]
for homogeneous inputs, by the identity for $u$. The other
terms give exactly the grading and derivative in
\eqref{eq:mobgram} for $u_jv$. This proves the formula on $W$.

\end{proof}

\section{Character bounds for the associated graded vertex algebra}
\label{sec:comparison}

\subsection{Interpolation with a second filtration}

For injectivity with all modes see Dong and Mason
\cite[Lemma~3.1]{DMG} and Li
\cite[Proposition~2.6 and Theorem~2.14]{LiND}.
For a finite truncation on fixed spaces see
\cite[(2.8) and Lemma~2.2]{DMcompact}.
Shen \cite[Propositions~2.1 and~2.3]{ShenF} uses an explicit
truncation and tensor powers to bound characters. Compare also
the polynomial commutator in \cite[(3.1)]{Shen}.
Here we keep a second filtration in that argument.
A vector of degree
$a$ in $W$ may require a lift of much larger weight in $V$.
We record a bound $a+b$ on this weight by a second filtration
with index $b$. The point of the next inequality is that
iteration doubles the parameter dual to $a$ and leaves the
parameter dual to $b$ unchanged.

\begin{lemma}\label{lem:interp}
Let $W$ be a nonnegatively half-integrally graded vertex
algebra satisfying the hypotheses of
Lemma~\ref{lem:primaryspaces}. For $a,b\in\frac12\Z_{\ge0}$ let
$F_bW_a$ be finite-dimensional subspaces increasing with $b$
and exhausting $W_a$, with $\vac\in F_0W_0$. Suppose
\begin{equation}\label{eq:excess}
 (F_bW_a)_m(F_{b'}W_{a'})
        \subseteq F_{b+b'}W_{a+a'-m-1}.
\end{equation}
For $t,u>0$ put
\[
 g(t,u)=\sum_{a,b\ge0}
     \dim(F_bW_a/F_{b-1/2}W_a)\eg^{-ta-ub},\qquad F_{-1/2}W_a=0.
\]
Then
\begin{equation}\label{eq:filtered-interpolation}
                  g(2t,u)^2\le g(t,u)
\end{equation}
in the extended nonnegative reals.
In particular, with no extra filtration and finite-dimensional
homogeneous spaces,
\begin{equation}\label{eq:ordinary}
                    \ch_W(2t)^2\le\ch_W(t).
\end{equation}
\end{lemma}
\begin{proof}
For $v\in W_a$, $w\in W_c$ set $B_j(v,w)=v_{a+c-j-1}w$
when $j\in a+c+\Z$, and zero otherwise. The maps $B_j$
with $0\le j\le 2a+2c$ are jointly injective on
$W_a\otimes W_c$. For $a=0$ this holds by the vacuum axiom.
Otherwise choose the $2a$ values of $j\in a+c+\Z$ with
$2c<j\le2c+2a$. For $x\in W_a$, its mode $x_m$ with
$m=a+j-c-1$ kills $W_c$, since the output degree $2c-j$
is negative. For a tensor $\sum_i v^i\otimes w^i$ in the kernel,
commuting this mode through gives
\[
    0=\sum_{\ell=0}^{2a-1}\binom{m}{\ell}
                \sum_i(x_\ell v^i)_{2a-2-\ell}w^i .
\]
These are $2a$ distinct roots of the same polynomial of degree
at most $2a-1$. The coefficient of $\binom m{2a-1}$ therefore gives
$\sum_i(x,v^i)_a w^i=0$ for every $x\in W_a$, since
$x_{2a-1}v^i=(x,v^i)_a\vac$. Nondegeneracy proves the
claim, even if $W_a$ is infinite dimensional, because only
the finite span of the $v^i$ needs to be separated.
Thus
\begin{equation}\label{eq:rectangle}
 (\dim F_b W_a)(\dim F_{b'}W_c)\le
                  \sum_{0\le j\le2(a+c)}\dim F_{b+b'} W_j .
\end{equation}

Apply this to $W^{\otimes n}$ with total degree and the sum
filtration. The latter satisfies \eqref{eq:excess} by the tensor
product mode formula. The tensor product carries the sums of $L,T,H$ and satisfies
\eqref{eq:mobgram} with vacuum coefficient killed by $L$.
It is simple. Indeed take a nonzero vector, group the terms
by an independent homogeneous list in the first factor and
choose a nonzero coefficient at the highest first degree.
By \eqref{eq:pair}, a mode in that factor takes the corresponding
basis vector to $\vac$ and kills the others of the same or lower
degree. Repeat on the other factors. Thus
Lemma~\ref{lem:primaryspaces} gives nondegeneracy at every
\emph{total} degree. The appeal to the lemma on the whole tensor power is essential
here. Equality of total degrees does not force equality of
the degrees in each tensor factor.

A basis adapted to the filtration shows that the series
for $W^{\otimes n}$ is $g^n$. In each factor keep only input degrees and
filtration steps at most a fixed integer $D$, giving a partial
sum $g_D$. Group $g_D(2t,u)^{2n}$ by the four totals $a,b,c,b'$.
For each group the multiplicity is bounded by the left side
of \eqref{eq:rectangle} for the tensor power. Every vector
counted on the right has degree at most $2(a+c)$ and filtration
step at most $b+b'$. Thus its weight in $g(t,u)^n$ is at least
$\eg^{-2t(a+c)-u(b+b')}$. We obtain
\[
         g_D(2t,u)^{2n}\le(2nD+1)^4 g(t,u)^n.
\]
Taking $n$-th roots, letting $n\to\infty$ and then letting
$D\to\infty$ gives the inequality. Taking $F_0W_a=W_a$ gives
\eqref{eq:ordinary}.
\end{proof}

\subsection{The two character bounds}

\begin{proposition}\label{prop:transfer}
Let $V$ be a graded vertex algebra satisfying the hypotheses of
Lemma~\ref{lem:primaryspaces}, with finite-dimensional homogeneous
spaces. Suppose
\[
         \limsup_{t\downarrow0}t\log\ch_V(t)\le A<\infty .
\]
For any point $\xi$ of $R_V$, the filtration of
Section~\ref{sec:gram} has simple associated graded $G=W$ with
finite-dimensional homogeneous spaces, and
\begin{equation}\label{eq:sandwich}
             \ch_V(t)\le\ch_W(t)\le\eg^{A/t}\qquad(t>0).
\end{equation}
\end{proposition}

\begin{proof}
First work with the simple quotient $W$ of $G$.
For $a,b\in\frac12\Z_{\ge0}$ let $F_b W_a$ consist of the
images in $W_a$ of $C^aV\cap V_{\le a+b}$, where
$V_{\le s}=\bigoplus_{d\le s}V_d$ in the given grading of $V$.
These finite-dimensional spaces exhaust $W_a$. To check
\eqref{eq:excess}, the $m$th product of two lifts has weight
at most $(a+a'-m-1)+(b+b')$ in $V$ and filtration at least
$a+a'-m-1$ by \eqref{eq:tangentfil}.
For the associated $g$ one has
\[
                        \ch_V(t)\ge g(t,t).
\]
Indeed choose a homogeneous basis of $W$ adapted to the
filtration. Each vector of degree $a$ entering at step $b$
has a lift of weights at most $a+b$. The lifts are independent
by taking the lowest $C$-degree in any relation. Thus the
number with $a+b\le s$ is at most $\dim V_{\le s}$. Integration
against $t\eg^{-ts}\,ds$ gives the inequality.

By Lemma~\ref{lem:mob} we can apply Lemma~\ref{lem:interp}
to $W$. Fix $r>0$ and set $t=r/2^n$. Apply
\eqref{eq:filtered-interpolation} successively at
$(t,t),(2t,t),\ldots,(2^{n-1}t,t)$ to obtain
\[
 t\log\ch_V(t)\ \ge\ t\log g(t,t)\
                         \ge\ r\log g(r,t).
\]
Let $n\to\infty$. The right side increases to $r\log\ch_W(r)$
by monotone convergence. Thus $W$ has finite-dimensional
homogeneous spaces and satisfies the upper bound.

\smallskip
\noindent\emph{The quotient map $G\to W$ is injective.}
First we show that every $D_n$ has finite codimension in $V$.
This holds for $D_1=I$. Given a finite-dimensional complement
$E_n$ to $D_n$ in $V$, consider the map
\[
 D_n/D_{n+1}\longrightarrow W_{n/2}\oplus E_n^*,
 \qquad a+D_{n+1}\longmapsto
       \big(\sigma_{n/2}(a),[a,-]_n|_{E_n}\big),
\]
where $\sigma_p$ denotes the symbol at step $p$ followed by
projection to $W_p$. This is well defined since
$D_{n+1}\subset C^{(n+1)/2}V$. For $a,b\in D_n$ we have
$[a,b]_n=(\sigma_{n/2}(a),\sigma_{n/2}(b))_{n/2}$, because
$G\to W$ preserves the vacuum component. Thus a vector in
the kernel pairs to zero with both $E_n$ and $D_n$, which
puts it in $D_{n+1}$. The target is finite dimensional by
the upper bound already proved. This proves the induction.

We now construct finite-dimensional spaces $U_n\subset D_n$
on which $[-,-]_n$ is nondegenerate and such that
\[
           D_n/D_{n+1}=\bigoplus_{k=1}^n T^{n-k}U_k
\]
with the right side understood modulo $D_{n+1}$.
For $a\in D_n$ its pairings $[a,b]_n$ vanish on derivatives
and the vacuum by \eqref{eq:gramrules}. For each $k<n$ cancel
the pairings with the previously chosen $U_k$ by subtracting
a vector in $T^{n-k}U_k$. Indeed
\[
   [T^{n-k}u,v]_n
       =(-1)^{n-k}\frac{(n-1)!}{(k-1)!}\,[u,v]_k .
\]
On $U_k\times U_k$ the right side is nondegenerate, and on
$U_k\times U_l$ it vanishes for $l>k$. Make the subtractions
in descending order of $k$. Lift the remaining space modulo $D_{n+1}$ to $U_n$.
A remaining vector pairing trivially with $U_n$ now pairs
trivially with every state at index $n$. Indeed, modulo
$D_{n+1}$, the vacuum, the chosen $U_k$ for $k\le n$, and
their translates span $V$, while $D_{n+1}$ pairs to zero
by skew symmetry. This puts the vector in $D_{n+1}$.
Triangularity of the subtractions gives directness, proving
the asserted splitting and nondegeneracy.

The inclusion $T^j U_k\subset D_{k+j}$ gives a first lower
bound on the filtration degree. The translation bound in
\eqref{eq:tangentfil} gives the stronger inclusion
$T^jU_k\subset C^{k/2+j}V$. At this degree the image in $W$
is $T^j\sigma_{k/2}(U_k)$.
These symbols are independent at every fixed degree.
Indeed those of $U_k$ are quasi-primary letters with nondegenerate
pairing, and the strings are independent by
Lemma~\ref{lem:primaryspaces}. To test any class of degree
$p>0$ in $G$, expand a representative modulo $D_{2p+1}$
by the splittings. The remainder lies in $C^{p+1/2}V$.
There can be no summands of assigned degree below $p$,
since a lowest such degree would have nonzero image in $W$.
By the same argument the part of degree $p$ is detected
in $W$. This proves injectivity.

\smallskip
\noindent\emph{The lower character bound.}
The intersection $\bigcap_\lambda C^\lambda V$ is an ideal by \eqref{eq:tangentfil}, disjoint from the vacuum
line. It is zero by simplicity. Give each homogeneous space
$V_d=V_{\le d}/V_{<d}$ the filtration induced by the intersections
$V_{\le d}\cap C^\lambda V$. This filtration terminates because
$V_{\le d}$ is finite dimensional. Lift an adapted basis of $V_d$
to $v_1,\ldots,v_m\in V_{\le d}$, with $v_i\in C^{p_i}V$ at
the largest filtration step $p_i$ of the corresponding basis
element. The matrix
\[
                      \big(\xi((v_i)_{2d-1}v_j)\big)_{i,j}
\]
is nonsingular. Indeed only the weight-$d$ components can
contribute, and their products at index $2d-1$ are already
scalars by nonnegativity. Now apply \eqref{eq:pair} on $V$.
An entry is zero if $p_i+p_j>2d$ by \eqref{eq:tangentfil}.
Choose a nonzero determinant term indexed by a permutation
$\sigma$. Summing $p_i+p_{\sigma(i)}\le2d$ gives the first
inequality below, and convexity gives the second,
\[
            \sum_{i=1}^m p_i\le md,\qquad
            \sum_{i=1}^m \eg^{-tp_i}\ge m\eg^{-td}.
\]

The symbols of these lifts are independent in $G$ over all
degrees $d$. In a relation at any fixed $C$-degree $p$,
take the largest $d$ involved. The part of weight $d$ would
give a relation in the step-$p$ quotient of the induced
filtration on $V_d$, contrary to the choice of the basis.
Summing over $d$ proves the lower bound in \eqref{eq:sandwich}.
\end{proof}

If $\ch_V$ satisfies \eqref{eq:bounded}, both bounds use
the same $t$, so $\limsup_{t\downarrow0}t\log\ch_W(t)=A$
and $\ch_W$ satisfies the second condition there as well.

\section{Quasi-primary vectors with vanishing zeroth product}\label{sec:zero}

In a VOA of CFT type, Dong, Li, Mason and Montague
\cite[Theorem~2.3]{DLMM} prove that a quasi-primary of
weight at least two is determined by its zeroth product.
For weight one, Han \cite[Theorem~1.1]{Han} proves injectivity,
and surjectivity onto the derivations, for simple rational
$C_2$-cofinite VOAs of CFT type. In the next proposition
only the three projective vector fields are given. The
character hypothesis will also handle degree one.

\begin{proposition}\label{prop:nozero}
Let $W$ satisfy the hypotheses of Lemma~\ref{lem:primaryspaces},
with finite-dimensional homogeneous spaces. Suppose
\eqref{eq:bounded} holds for $Z(t)=\ch_W(t)$. For every $d\ge1$
the map $u\mapsto u_0$ is injective on $W_d\cap\ker L$.
\end{proposition}

\begin{proof}
Suppose $u\in W_d\cap\ker L$ is nonzero and $u_0=0$ on $W$.
We will factor the character of $W$ into an oscillator
character and the character of a simple quotient of a
subalgebra. The exact constant in \eqref{eq:bounded} enters
only for one oscillator of degree one.
Put $p=2d-1$. By \eqref{eq:mobgram},
$[L,u_j]=(p-1-j)u_{j+1}$. Starting from $u_0=0$ gives
\begin{equation}\label{eq:gaps}
                           u_j=0\quad(0\le j<p)
\end{equation}
as operators on all of $W$. For $v\in W_d$ we have
$u_p v=(u,v)_d\vac$ and $u_j v=0$ for $j>p$. Thus
\begin{equation}\label{eq:weyl}
              [u_m,v_n]=\binom mp (u,v)_d
                              \delta_{m+n,p-1}\,\id_W .
\end{equation}
Define
\[
 K=\bigcap_{m\ge0}\ker u_m,\qquad
 N=\sum_{k\ge1}u_{-k}W,\qquad
 B_d(t)=\prod_{j\ge0}(1-\eg^{-t(d+j)})^{-1}.
\]
The kernel $K$ is a vertex subalgebra by the commutator formula.
It is stable under $H,T,L$ by their commutators with $u_m$.
Every mode of $K$ commutes with every $u_m$.
Moreover $N$ is stable under $H,T,L$. For $L$ at index $-1$
use $u_0=0$. Hence $K\cap N$ is an ideal of $K$ stable under
all three operators.

We prove
\begin{equation}\label{eq:factor}
       \ch_W(t)=B_d(t)^b\,\ch_P(t),\qquad
       P=K/(K\cap N),\qquad
       b=\begin{cases}1&(u,u)_d\ne0,\\2&(u,u)_d=0.\end{cases}
\end{equation}
We will also show that the vacuum pairings \eqref{eq:pair}
on $P$ are nondegenerate.

If $(u,u)_d\ne0$, take $v=u$ in \eqref{eq:weyl}.
The $u_{-k}$, $k\ge1$, act as independent polynomial variables
of degrees $d+k-1$, with partial derivatives given by the
$u_{p+k-1}$ up to nonzero scalars. Indeed the positive operators
in this list lower degree and commute. Successive Taylor
expansion gives a unique polynomial expansion with coefficients
in $K$. In any bounded degree only finitely many variables
are used. Thus $W=K\oplus N$ and \eqref{eq:factor} follows.

Suppose $(u,u)_d=0$. Then all modes of $u$ commute. Choose
$v\in W_d$ with $(u,v)_d=1$ by \eqref{eq:pair}. The following
elementary observation applies to each pair of operators in
\eqref{eq:weyl}. If $D$ lowers degree by $\delta>0$, $X$ raises
it by $\delta$ and $[D,X]=1$, then
\[
                         U=\bigoplus_{j\ge0}X^j\ker D
\]
on the graded space $U$ where they act. This follows by
applying powers of $D$ and subtracting the highest term.
In particular multiplication by $X$ is injective and
$U/XU$ has the same graded dimensions as $\ker D$.

Use first $D$ proportional to $u_{p+k-1}$ and $X=v_{-k}$,
for $k=1,2,\ldots$, passing at each step to the kernel of
$D$. At step $k$ both $u_{p+j-1}$ and $v_{-j}$ for $j>k$
preserve the kernel, by \eqref{eq:weyl} and commutation of
the $u$-modes. This gives
$\ch_K=\ch_W/B_d$, without a commutation assumption on the
$v$-modes. Next take $X=u_{-k}$ and $D$ proportional to
$v_{p+k-1}$, passing at each step to the quotient by the
image of $X$. For $j>k$ the operators $u_{-j}$ and
$v_{p+j-1}$ commute with $u_{-k}$ and hence descend to the
quotient. This gives
$\ch_{W/N}=\ch_W/B_d$. The same argument on $K$ is valid
since all $v_{p+k-1}$ preserve $K$. Thus
\[
          \ch_{K/\sum_{k\ge1}u_{-k}K}=\ch_K/B_d .
\]
All these operations stabilize in bounded degree.
Finally $K\cap N=\sum_{k\ge1}u_{-k}K$. The projection
onto $K$ by the first sequence of Taylor expansions commutes
with every $u_{-k}$. At step $j$ the projection
to $\ker D$ is $\sum_{\ell\ge0}(-1)^\ell X^\ell D^\ell/\ell!$
with $X=v_{-j}$ and $D$ a multiple of $u_{p+j-1}$. Both
commute with $u_{-k}$ by \eqref{eq:weyl} and isotropy.
The sum truncates on each vector. Applying the composite
projection to an expression in $N$ proves the assertion. This gives \eqref{eq:factor} in the isotropic case.

In both cases $\dim(W/N)_a=\dim K_a$. The pairing
\eqref{eq:pair} of $K_a$ with $N_a$ vanishes, since all
modes of a state in $K$ commute with the raising operators
$u_{-k}$, whose images have zero vacuum coefficient.
Thus $N_a$ is exactly the orthogonal complement of $K_a$.
The form is symmetric or alternating by skew symmetry, so its
restriction induces a nondegenerate pairing on $P_a$.
It is the vacuum pairing there since $N$ misses the vacuum.
In particular $P$ is simple, by using the pairing to extract
the vacuum from a highest nonzero degree. The operators $H,T,L$
descend and satisfy the same identities on $P$.

For integral and half-integral $d>0$ one has
\begin{equation}\label{eq:boson}
       \log B_d(t)=\frac{\pi^2}{6t}+
                   (d-\tfrac12)\log t+O(1).
\end{equation}
More precisely, the transformation of Dedekind's eta function
gives
\begin{equation}\label{eq:exactboson}
 B_1(t)=\sqrt{\frac{t}{2\pi}}\,\eg^{\pi^2/(6t)-t/24} B_1(4\pi^2/t),
 \qquad B_{1/2}(t)=\frac{B_1(t/2)}{B_1(t)}
            \sim 2^{-1/2}\eg^{\pi^2/(6t)} .
\end{equation}
Removing finitely many factors gives \eqref{eq:boson}.
By \eqref{eq:factor},
$\limsup_{t\downarrow0}t\log\ch_P(t)=A-b\pi^2/6$.
Iterating \eqref{eq:ordinary} for $P$ towards zero therefore
gives
\[
             \log\ch_P(t)\le (A-b\pi^2/6)/t\qquad(t>0).
\]
Substitution in \eqref{eq:factor} yields
$\log\ch_W(t)\le A/t+b(d-1/2)\log t+O(1)$.
If $b(d-1/2)>1/2$ the second limsup in \eqref{eq:bounded}
would be zero. In the remaining case $b=d=1$ the exact
formula \eqref{eq:exactboson} bounds it by $1/\sqrt{2\pi}$.
Both cases contradict \eqref{eq:bounded}.
\end{proof}

\subsection{Lifting the grading}

For the rest of the section let $V$ be a simple vertex algebra
with a nonnegative half-integral conformal grading $H=\Omega_1$,
finite-dimensional pieces, $V_0=\C\vac$ and $\chi\Omega_2=0$.
Suppose \eqref{eq:bounded} holds for $Z(t)=\ch_V(t)$. We use
this grading throughout the construction of Section~\ref{sec:gram}.
There is no finite generation assumption here.
Fix a point $\xi$ of $R_V$. By Proposition~\ref{prop:transfer},
$W=\gr^C V$ satisfies the hypotheses of
Proposition~\ref{prop:nozero}. Write $H_W$ for the degree
operator on $W$ to distinguish it from $H$ on $V$.
Write
\[
                 \DD=\varprojlim_\lambda V/C^\lambda V .
\]
This completion is separated and has associated graded $W$.
Write $C^a\DD$ for the closure of $C^a V$ in $\DD$.
For each fixed $m$, changing either input by an element of
$C^\lambda V$ changes the $m$th product by an element of
$C^{\lambda-m-1}V$. Thus translation and every fixed mode
extend continuously by \eqref{eq:tangentfil}. The derivation
rule for $a_0$ and the first-mode commutator extend since they
are finite identities. We use the completion only for fixed
modes and coefficientwise finite operations. No lower
truncation for a pair of completed inputs is required.

\begin{proposition}\label{prop:lift}
Let $V$ be a simple vertex algebra with a nonnegative
half-integral conformal grading $H=\Omega_1$, finite-dimensional
pieces, $V_0=\C\vac$ and $\chi\Omega_2=0$. Assume
\eqref{eq:bounded} for $Z(t)=\ch_V(t)$. For each point
$\xi$ of $R_V$ let $W=\gr^C V$, with $C$ the filtration at
$\xi$ defined by \eqref{eq:allwords}. There is an
isomorphism of filtered spaces
$\DD\simeq\prod_{a\ge0}W_a$ preserving the vacuum and every
fixed mode product. On the product, the filtration at $p$
consists of the families supported in degrees at least $p$. The composite
\[
                   J:V\longrightarrow\prod_{a\ge0}W_a
\]
has degree-zero component $\xi$ times the vacuum and dense
image. The algebra $W$ has a conformal vector $S$ inducing
its grading with $\chi S_2=0$. If $\xi$ is nonzero on some
positive degree, $W_{1/2}\ne0$.
\end{proposition}
\begin{proof}
Let $\widetilde\Omega=\Omega-\xi(\Omega)\vac$.
It lies in $D_2=C^1V$, since $\xi T=0$. Its mode of index zero is $T$,
which raises the filtration by one. Its symbol $u$ in degree one
therefore satisfies $u_0=0$. As it is quasi-primary, it vanishes by
Proposition~\ref{prop:nozero}. Now $\widetilde\Omega\in C^{3/2}V$,
where the symbol again has vanishing zeroth product. By
Lemma~\ref{lem:primaryspaces} this symbol is a quasi-primary vector plus
a translate from $W_{1/2}$. The quasi-primary summand also
has vanishing zeroth product since $(Tv)_0=0$. It therefore vanishes.
Subtract the translate of a lift of the
degree-$1/2$ state from $\widetilde\Omega$. The resulting
state belongs to $C^2V$ and its mode of index zero remains $T$.
Subtracting the translate of a lift from $W_1$ if needed, we
obtain $s\in C^2V$ with $s_0=T$ whose degree-two symbol $S$
is quasi-primary. Thus $S_0=T$ on $W$, and $S$ is a conformal vector
with $S_1=H_W$ by Section~\ref{sec:pairs}. Also $\chi S_2=0$, since only $W_1$
can contribute and quasi-primary vectors of distinct degrees have
zero two-point function.

On $\DD$ the operator $\widetilde H=s_1$ preserves the
filtration and acts as $a\,\id$ on the quotient
$C^a\DD/C^{a+1/2}\DD=W_a$. Every vector of $W_a$ has a
unique lift to a $\widetilde H$-eigenvector of eigenvalue $a$
in $C^a\DD$. If the error
$(\widetilde H-a)v$ first occurs in degree $b>a$, subtract
from $v$ any lift at step $b$ of that error divided by $b-a$.
Successive corrections converge in $\DD$, and any nonzero
difference between two lifts would have a lowest degree
$b>a$ with $b-a$ acting invertibly.
Summing the lifts defines a filtered linear map
$\prod_a W_a\to\DD$. It is injective by taking the lowest
nonzero component and surjective by lifting and subtracting
successive symbols. Now
\[
             [\widetilde H,v_m]=(\widetilde Hv)_m-(m+1)v_m
\]
since $s_0=T$. For lifts of degrees $a,b$ the $m$th product is either zero or
an eigenvector of eigenvalue $p=a+b-m-1$. When $p<0$ a nonzero
product is impossible, since its lowest symbol would have
eigenvalue $p$ in a nonnegative degree. When $p\ge0$ the
symbol at $p$ is the graded product, so uniqueness identifies
the product with its lift. For fixed $m$ and output degree $p$,
the equation $a+b=p+m+1$ has finitely many nonnegative
half-integral solutions. Continuity therefore gives the
identity on the whole product space. The identification also
preserves the vacuum by uniqueness.
The assertion about $J$ follows from $C^{1/2}V=\ker\xi$.

Finally, take $x$ homogeneous of degree $d>0$ with $\xi(x)\ne0$.
If $W_{1/2}=0$, then $x-\xi(x)\vac\in C^1V$.
We have already proved $\widetilde\Omega\in C^{3/2}V$.
The product bound \eqref{eq:tangentfil} therefore gives
\[
    d x=\Omega_1 x
       =(\widetilde\Omega)_1\big(x-\xi(x)\vac\big)
         \in C^{3/2+1-2}V=C^{1/2}V=\ker\xi ,
\]
contradicting $d\xi(x)\ne0$.
\end{proof}

\subsection{Splitting the degree-\texorpdfstring{$1/2$}{1/2} fields}

\begin{proposition}\label{prop:split}
In Proposition~\ref{prop:lift} put $E=W_{1/2}$ and $r=\dim E$.
Assume $r>0$. Then $r$ is even,
and there is a decomposition of graded vertex algebras
\[
                        W=B\otimes P
\]
where $B$ is the symplectic boson algebra generated by $E$.
The algebra $P$ is simple and has a conformal vector $S_P$
for its grading with $\chi\circ(S_P)_2=0$.
Moreover $\ch_P(t)$ satisfies \eqref{eq:bounded} with growth
constant $A-r\pi^2/6$. If $R_V$ is finitely generated, so is $R_P$.
\end{proposition}
\begin{proof}
For $x,y\in E$ the only possible nonzero singular product is
$x_0y=\langle x,y\rangle\vac$, a nondegenerate alternating form
by \eqref{eq:pair} and skew symmetry. Thus
$[x_i,y_j]=\langle x,y\rangle\delta_{i+j,-1}\,\id_W$.
Take $P=\bigcap_{x\in E,\,i\ge0}\ker x_i$. As in
\eqref{eq:weyl}, polynomial expansion in the negative modes
with coefficients in $P$ gives the vector space decomposition
and proves that $B$ is the vacuum oscillator algebra. The
modes of $E$ commute with the modes of $P$ by the commutator
formula, and iteration gives the same for $B$. In particular
$b_{-1}p=p_{-1}b$, and for a negative mode word $b$ on the
vacuum this is the same word on $p$. Thus the vector space
identification is $b\otimes p\mapsto b_{-1}p$. It intertwines
the fields of $B$ and $P$, hence all fields by the iterate
formula. Simplicity of
$W$ implies simplicity of $P$, since an ideal of $P$ gives
one of $W$ by tensoring with $B$.

For a symplectic basis $x_i,y_i$ with
$\langle x_i,y_j\rangle=\delta_{ij}$ put
\[
          S_B=\tfrac12\sum_i
              \big((Ty_i)_{-1}x_i-(Tx_i)_{-1}y_i\big).
\]
The normal product formula gives $(S_B)_0 x=Tx$,
$(S_B)_1x=x/2$ and $(S_B)_j x=0$ for $j\ge2$, $x\in E$.
These are the products of $S$ with $x$ as well, the last
ones by degree. Therefore $S-S_B\in P$ by skew symmetry.
Put $S_P=S-S_B$. Since $(S_B)_j P=0$ for $j\ge0$,
we have $(S_P)_0=T$, $(S_P)_1=H_W|_P$ and
$\chi\circ(S_P)_2=0$ on $P$. Skew symmetry gives $(S_P)_2 S_P=0$,
and the higher products are determined by degree as in
Section~\ref{sec:pairs}. Thus $S_P$ is a conformal vector. Finally
$\ch_W=B_{1/2}(t)^r\ch_P$ in the notation of \eqref{eq:boson}.
The asymptotic formula \eqref{eq:exactboson} subtracts
$r\pi^2/6$ from the first limsup in \eqref{eq:bounded} and
multiplies the second limsup by $2^{r/2}$ when passing
from $W$ to $P$. Thus both conditions hold for $P$.

Suppose now that $R_V$ is finitely generated. We give the
argument for finite generation of $R_P$ because the map $J$
takes values in a completion. For every integer $n>0$ it
induces an algebra surjection
\[
                    R_V\twoheadrightarrow R_W/(R_W)_{\ge n}.
\]
Indeed the target records the $(-1)$-product componentwise
and the image of every $(-2)$-product vanishes, since each
output degree uses finitely many pairs of inputs. Density
gives surjectivity. Thus the dimension of the augmentation
ideal modulo its square in this target is bounded independently
of $n$ by the size of a fixed generating set of $R_V$.
Indeed the images of those generators minus their augmentations
span the quotient. For degrees below $n$ it coincides with
the corresponding part of $(R_W)_+/(R_W)_+^2$. Hence this
last space is finite dimensional. Homogeneous lifts of a basis
generate $R_W$ by induction on degree. Finally
\[
 C_2(B\otimes P)=C_2(B)\otimes P+B\otimes C_2(P).
\]
For one inclusion use that the two mode indices in a
$(-2)$-product sum to $-3$. For the reverse inclusion take
the first input in $B\otimes\vac$ or $\vac\otimes P$.
Thus $R_W=R_B\otimes R_P$. Taking the vacuum augmentation on
$R_B$ proves the required finite generation.
\end{proof}

\subsection{What follows without finite strong generation}

Arakawa and Kawasetsu \cite[Proposition~3.3]{AK} prove
nilpotence of the conformal class for conical quasi-lisse
vertex algebras, using finiteness of the symplectic leaves.
In the setting of four-dimensional superconformal field theories
Beem and Rastelli \cite[Section~3, (3.2)]{BR} identify the same
nilpotence as a consequence of their Higgs branch conjecture.
We derive nilpotence and a bound on the Poisson ranks from
the character alone under the grading hypotheses below.

For a point $\xi$ of $R_V$ let $r_\xi$ be the rank of
the alternating form $\xi\{\bar a,\bar b\}=\xi(\overline{a_0b})$.

\begin{corollary}\label{cor:conformal}
Let $V$ be a simple vertex algebra with a nonnegative
half-integral conformal grading $H=\Omega_1$, finite-dimensional
pieces, $V_0=\C\vac$ and $\chi\Omega_2=0$. Suppose its
character satisfies \eqref{eq:bounded}. Then the class in $R_V$
of any vector $v$ satisfying $v_0=T$, $v_1v=2v$ is nilpotent.
In particular this holds for every conformal vector.
At every point $\xi$ there exists $h_\xi\in R_V$ with
\[
     \xi(\overline{Ha})=\xi\{h_\xi,\bar a\}\qquad(a\in V),
     \qquad r_\xi\le 6A/\pi^2 .
\]
At every point other than the vacuum augmentation $r_\xi\ge2$.
The Poisson center of the reduced algebra of $R_V$ is $\C$.
\end{corollary}
\begin{proof}
We use that an element of a countable-dimensional commutative
$\C$-algebra is nilpotent if it vanishes at all points.
Indeed localization at a nonnilpotent element gives a nonzero
algebra of at most countable dimension. Any maximal residue
field is $\C$ by the inverse family argument preceding
Corollary~\ref{cor:rational}.

At any point $\xi$, the element $v-\xi(v)\vac$ belongs to
$D_2=C^1V$, because $v_0=T$. Its symbol in $W_1$ has
vanishing zeroth product, hence vanishes by
Proposition~\ref{prop:nozero}. Writing $v'=v-\xi(v)\vac$ gives $v'\in C^{3/2}V$. Thus
$2v=v'_1v'\in C^1V\subseteq\ker\xi$, so $\xi(v)=0$. This
proves nilpotence.

In particular $\Omega-\xi(\Omega)\vac\in C^{3/2}V$.
For $a\in C^1V$ we get $\xi(Ha)=0$ by \eqref{eq:tangentfil}
at mode one. The functional $a\mapsto\xi(Ha)$ kills the
vacuum, so after subtracting $\xi(a)\vac$ it factors through
\[
         W_{1/2}=I/D_2,\qquad I=\ker(\xi:V\to\C).
\]
By \eqref{eq:dn} the alternating form descends to a
nondegenerate form there. In particular
$r_\xi=\dim W_{1/2}$ is finite, and representing the
functional by this form gives the asserted $h_\xi$.
If $W_{1/2}\ne0$, apply Proposition~\ref{prop:split}. The character
of the remaining factor is at least one, giving
$A-r_\xi\pi^2/6\ge0$. If $\xi$ is nonzero in positive degree,
Proposition~\ref{prop:lift} gives $W_{1/2}\ne0$, hence
$r_\xi\ge2$.

The nilradical is homogeneous and stable under all derivations.
For the latter assertion apply the $m$th power of a derivation
to $y^m=0$ and reduce modulo the nilradical. Thus the reduction
is a graded Poisson algebra with graded center. If the image
of a positive homogeneous $\bar a$ is central, then
$\xi(\overline{Ha})=\xi\{h_\xi,\bar a\}=0$ at all points.
This gives $\xi(\bar a)=0$ everywhere, proving the last claim.
\end{proof}

The rank-one Heisenberg VOA, with current $u$ such that
$u_1u=\vac$, has character $B_1$ and $u_0=0$. It attains
$1/\sqrt{2\pi}$ in the second limsup of \eqref{eq:bounded}.
Its conformal class $\bar u^2/2$ is nonnilpotent. Indeed a basis
word of weight $n$ has at most $n$ current factors, and expanding
a $(-2)$-product of weight $n$ by iterates gives at most $n-1$.
Commuting the modes does not increase that number. Thus
$u_{-1}^n\vac$ survives in $R_V$ for every $n$. This example
explains the strict inequality in Corollary~\ref{cor:conformal}
and Proposition~\ref{prop:nozero}. The optimal condition for
the kernel in Theorem~\ref{thm:support} is a separate question.

\section{A vacuum functional for a change of coordinate}
\label{sec:cylinder}

For a formal or complex parameter $s$ put
\[
 F_s(z)=\frac{s}{1-e^{-sz}},\qquad
 p_s(z)=-F_s'(z)=F_s(z)(F_s(z)-s),\qquad
 C_s(a,b)=\Res_z p_s(z)Y(a,z)b .
\]
All expansions are at $z=0$. The values at $s=0$ are
$F_0(z)=z^{-1}$, $p_0(z)=z^{-2}$ and $C_0(a,b)=a_{-2}b$.
These are the kernels of van Ekeren and Heluani
\cite[(3.11), Proposition~3.12 and Lemma~4.10]{vEH},
with $p_s$ the negative of their derivative kernel.
For the exponential-coordinate realization of Zhu's algebra
see Huang \cite[Proposition~6.3]{HuangMod}.

For fixed inputs the residue $C_s(a,b)$ is a polynomial in
$s$ by truncation. We will construct a functional vanishing
on these residues for $s=2\pi\ii$ and taking value one on
the vacuum. For an integrally graded VOA of CFT type one can
use the exponential coordinate and the vacuum projection.
The following argument also treats half-integral gradings.
The trace remains a formal series throughout. Only the scalar
entries of finite matrices will be evaluated at numerical
values of $q$. Compare Han
\cite[Proposition~3.1 and Lemma~3.2]{Han}, who uses traces on
finite sums of levels to construct a functional prescribing a
first variation of circle products.

\begin{proposition}\label{prop:cylinder}
Let $X$ be a vertex algebra with ordinary locality and a
nonnegative half-integral grading $H$ with finite-dimensional
pieces, vacuum line in degree zero, and $\deg a_m=d-1-m$
for $a\in X_d$. Suppose
\begin{equation}\label{eq:tracefinite}
 \dim\left(X\bigg/\Big(C_2(X)+
             \sum_{d\in\Z,\,a\in X_d}a_0 X\Big)\right)<\infty .
\end{equation}
Then there is a functional $\varphi$ on $X$, zero on the
nonintegral degrees, such that
\[
         \varphi(\vac)=1,\qquad
         \varphi(C_{2\pi\ii}(a,b))=0\qquad (a,b\in X).
\]
\end{proposition}

\begin{proof}
For $a\in X_d$ put $o(a)=a_{d-1}$ when $d$ is integral and
$o(a)=0$ otherwise, and extend by linearity. The formal
trace $Z(a)=\tr_X o(a)q^H$ belongs to $\C[[q^{1/2}]]$.
For real $h>0$
write
\[
 Y_h(a,z)=e^{hzd}Y(a,(e^{hz}-1)/h),\qquad
 Z_h(a)=Z(h^Ha).
\]
For $\alpha=d+\Z$ let $Q_\alpha(z,q)$ be the Laurent
expansion at $z=0$ given by
\[
 Q_\alpha(z,q)=
 \sum_{\substack{l\in\alpha\\l>0}} l e^{-lz}
 +\sum_{\substack{l\in\alpha\\l\ne0}}
     \frac{|l|q^{|l|}}{1-q^{|l|}}e^{-lz}.
\]
The first sum is interpreted via the negative derivative of
$\eg^{-\beta z}/(1-\eg^{-z})$, where $\beta$ is the least
positive member of $\alpha$. Thus $\beta=1$ or $1/2$. Its only principal term is $z^{-2}$.
The coefficients of the second sum are holomorphic in $q^{1/2}$
on the open unit disc.

First we verify the formal identities
\begin{align}
 Z_h\left(\Res_z h^2Q_\alpha(hz,q)Y_h(a,z)b\right)&=0,
                                       \label{eq:thermalone}\\
 Z_h\left(\Res_z Y_h(a,z)b\right)&=0
                                      \qquad(d\in\Z).\label{eq:thermaltwo}
\end{align}
Take homogeneous $b\in X_e$. Only $d+e\in\Z$ needs consideration.
For $h=1$ compute the trace with $q^H$ in the two orders of
$Y(x^H a,x)$ and $Y(b,1)$. With $Y(x^H a,x)$ first, expand at infinity. With this
field last, expand at zero. On $X_r$ the exponent $l$ of
$x$ is the degree of the mode of $a$. The intermediate
degree is $r-l$ in the first order and $r+l$ in the second,
so $l\le r$ and $l\ge-r$, respectively. After removing $x^d$
and multiplying by a locality factor $(x-1)^N$, both
expressions agree and are Laurent polynomials by these two
bounds. They thus come from one rational function times $x^d$. Let $O_l,I_l$ be the respective coefficients
of $x^l$ in the traces. Then $O_l=q^l I_l$ by cyclicity, since
the mode from the first field has degree $l$. The kernel
$Q_\alpha$ in the variable $x=e^z$ has coefficients of $x^{-l}$
in the two orders
\[
              \frac{l}{1-q^l},\qquad
              \frac{l q^l}{1-q^l}\qquad(l\ne0).
\]
For example the geometric function $x^{-\beta}/(1-x^{-1})$
has the expansions $\sum_{l>0}x^{-l}$ and
$-\sum_{l\le0}x^{-l}$, with $l\in\alpha$ in both sums.
Apply $-x\partial_x$ to get the terms of order zero in $q$.
The other terms are read directly from the second sum.
There is no $l=0$ term. Thus the difference between the two
constant terms in $x$ of the kernel times the trace is zero.
At fixed order in $q^{1/2}$ the sums are finite by the level
bounds. The fractional powers cancel, so the residue theorem
for $dx/x$ and associativity at $x=1$ give \eqref{eq:thermalone}
at $h=1$. In detail, at level $r$ take the diagonal block of
$Y(Y(x^d a,x-1)b,1)$. For each coefficient only the
degree-preserving mode survives on that block. Since $dx/x=dz$
and $Y(x^d a,x-1)b=Y_1(a,z)b$, the residue there is precisely
the indicated trace residue, summed with the factors $q^r$. The same argument with kernel one
gives \eqref{eq:thermaltwo} for integral $d$. The identity
$h^H Y_h(a,z)b=h^{d+e}Y_1(a,hz)b$ and a residue change give
both formulas for general $h$.

In the scalar kernels alone, set $q=\eg^{-h}$ and
$q^{1/2}=\eg^{-h/2}$. Coefficientwise in $z$,
\begin{equation}\label{eq:thermalP}
      h^2 Q_\alpha(hz,e^{-h})\longrightarrow
           \frac{\pi^2}{\sin^2\pi z}=p_{2\pi\ii}(z)
                            \qquad(h\downarrow0).
\end{equation}
The first sum contributes $z^{-2}$ to the limit. In the second
sum each coefficient is a Riemann sum. The limiting power series
is
\[
 \int_0^\infty \frac{u}{e^u-1}(e^{uz}+e^{-uz})\,du
       =\sum_{k\ge1}\left((k-z)^{-2}+(k+z)^{-2}\right).
\]
The integrand is bounded at zero and decays exponentially at
infinity on compact subsets of $|z|<1$. The partial fraction
expansion of the sine kernel gives \eqref{eq:thermalP}.

Fix $s=2\pi\ii$ and let $\CC$ be the span of the $C_s(a,b)$.
Write $a_{(f)}=\Res_z f(z)Y(a,z)$. Then
$a_{(p_s F_s^j)}X\subset\CC$ for $j\ge0$. Indeed the derivatives
of $p_s$ span $p_s\C[F_s]$, since
\[
  (p_s F_s^j)'=-(j+2)p_s F_s^{j+1}+(j+1)s\,p_s F_s^j .
\]
Integration by parts moves each derivative onto the field,
where it acts by translation. The commutator identity
\[
 [a_{(F_s)},b_{(p_s)}]
      =\sum_{j\ge0}(a_jb)_{(F_s^{(j)}p_s/j!)}
\]
therefore shows that $a_{(F_s)}$ preserves $\CC$. Since
$a_{(F_s)}\vac=a$, the inclusion $\vac\in\CC$ would imply
$\CC=X$.

Suppose this inclusion holds. Choose a finite homogeneous list
spanning the quotient in \eqref{eq:tracefinite}. Express each
member as a sum of $C_s(a,b)$ with homogeneous inputs. For
sufficiently large $B$ all these expressions have $d+e+1\le B$,
and $X_{\le B}$ contains the list and the vacuum. In the finite-dimensional space $X_{\le B}$ form a matrix
with two sets of columns. Use the argument of $Z_h$ in
\eqref{eq:thermalone} for $d+e+1\le B$, and the argument
in \eqref{eq:thermaltwo} for $d+e-1\le B$ with $d$ integral.
In both sets take $a,b$ from fixed bases of $X_d,X_e$.
The bound $B$ and the input lists are independent of $h$. All columns belong to the
indicated space by expansion in $z$. For fixed $h$ all minors
of size $\dim X_{\le B}$ vanish identically on the disc in
$q^{1/2}$. Indeed over $\C((q^{1/2}))$ the row of formal traces $Z_h$
annihilates the columns and is nonzero on the vacuum.
Thus the Taylor series of each such minor is zero. The minors
are holomorphic on the disc because they involve only kernel
coefficients and products in a finite-dimensional range of
weights. For each fixed $h$ they are identically zero, in
particular at $q^{1/2}=\eg^{-h/2}$. We take the limit only
after this specialization of the minors. The formal row of
traces is never evaluated at that point.

As $h\downarrow0$, $Y_h(a,z)b\to Y(a,z)b$ coefficientwise.
By \eqref{eq:thermalP} the first columns converge to $C_s(a,b)$
and the second to $a_0 b$. Thus the span of the limiting
columns contains the original list. To see that it contains
every $X_f$ with $f\le B$, proceed by induction on $f$.
Modulo the list each vector of $X_f$ is a sum of terms
$a_{-2}b$ and $a_0 b$ of degree $f$ as in
\eqref{eq:tracefinite}. The latter terms are limiting columns.
Replacing $a_{-2}b$ by $C_s(a,b)$ changes it only by terms
of lower degree, which are covered by induction. Hence the
limiting matrix has full row rank, contradicting the vanishing
of its maximal row minors. Hence $\vac\notin\CC$, and we may take a functional
killing $\CC$ with value one on $\vac$. Since $\CC$ is homogeneous
modulo $\Z$, we can set it to zero on all nonintegral degrees.
\end{proof}

\section{Induction and the comparison with Zhu's algebra}
\label{sec:induction}

We first work with the half-integral grading only. Throughout
this section put $s=2\pi\ii$. A normalized functional on a
graded vertex algebra $U$ will mean a linear functional
$\varphi$ with $\varphi(\vac)=1$, zero in nonintegral degrees,
and killing $C_s(a,b)$ for all inputs in $U$.

\begin{lemma}\label{lem:product}
If $\varphi_i$ is a normalized functional on $U_i$ for
$i=1,2$, then $\varphi_1\otimes\varphi_2$ is normalized on
$U_1\otimes U_2$ with the sum grading.
The algebra $B$ in Proposition~\ref{prop:split} admits such
a functional.
\end{lemma}
\begin{proof}
For any such functional, $\varphi(Y(a,z)b)$ has no positive
powers of $y=(1-\eg^{-sz})/s$. Indeed its residues against
$p_s F_s^j$ vanish for all $j\ge0$ by the integration by parts
in Proposition~\ref{prop:cylinder}, and $p_s\,dz=dy/y^2$,
$F_s=1/y$. More explicitly, the residue against $p_s F_s^j$
is the coefficient of $y^{j+1}$ after this change of variable.
The two Laurent polynomials in $y^{-1}$ multiply under
tensor products. Taking the coefficient of $y$ proves the
required vanishing. A nonintegral total degree has at least
one nonintegral summand, so normalization follows.

The algebra $R_B$ is generated by the images of $E$,
since $B$ is spanned by negative mode words in these fields.
Use the symplectic basis of Proposition~\ref{prop:split}
and the same symbols for the polynomial variables. On
$R_B$, the modes of index zero of $(x_i)_{-1}y_i$ and
$(x_i)_{-1}x_i$ act by the derivations
$-x_i\partial_{x_i}+y_i\partial_{y_i}$ and $2x_i\partial_{y_i}$
on polynomial representatives. Each positive-degree monomial
is in the image of one of these operators.
For a monomial with unequal exponents at a pair use the first
operator. If all pairs are balanced, replace a factor $x_i^k y_i^k$,
$k>0$, by $x_i^{k-1}y_i^{k+1}$ and use the second operator.
The states giving these zero modes have integral degree one.
Thus \eqref{eq:tracefinite} holds and
Proposition~\ref{prop:cylinder} applies.
\end{proof}

\begin{theorem}\label{thm:liftpoint}
Let $U$ be a simple vertex algebra with a nonnegative
half-integral conformal grading, vacuum line in degree zero
and finite-dimensional pieces. Suppose the conformal vector
$\Omega$ satisfies $\chi\Omega_2=0$, $R_U$ is finitely generated
and \eqref{eq:bounded} holds for $Z(t)=\ch_U(t)$. Then $U$
admits a normalized functional. For every point $\xi$ of
$R_U$ there is a $\C[t]$-linear map
\[
              \Lambda_t:U[t]\longrightarrow\C[[t]]
\]
with constant term $\xi$ on $U$ and
$\Lambda_t(C_t(a,b))=0$ for every $a,b\in U$.
\end{theorem}
\begin{proof}
Induct on $\lfloor 3A/\pi^2\rfloor$, which is nonnegative
since $\ch_U(t)\ge1$. Suppose first that the only point of
$R_U$ is the vacuum augmentation. By the Nullstellensatz all
the positive-degree homogeneous generators are nilpotent, so
$R_U$ is finite dimensional. Proposition~\ref{prop:cylinder}
gives a normalized functional.

We describe a rescaling that will also be used in the induction.
For a normalized functional $\varphi$ on a graded algebra $Y$,
define on its completion by degree
\begin{equation}\label{eq:scaled}
             \Phi_t\left(\sum_d w_d\right)
                  =\sum_{d\in\Z_{\ge0}}(t/s)^d\varphi(w_d).
\end{equation}
Its constant term is the vacuum projection. Extend $\Phi_t$
to formal series in $t$ by $\C[[t]]$-linearity and
coefficientwise summation. For $a\in Y_d$ and $b\in Y_e$,
the coefficient of $t^k$ in $C_t(a,b)$ has degree $d+e+1-k$.
Consequently
\[
 \Phi_t(C_t(a,b))=
   \begin{cases}
     (t/s)^{d+e+1}\varphi(C_s(a,b)) & d+e\in\Z,\\
     0 & d+e\notin\Z .
   \end{cases}
\]
Both expressions vanish. The identity extends to completed
inputs, since at order $t^\ell$ only pairs of degrees with
$d+e=\ell-1$ contribute and there are finitely many such pairs.
In particular, applying \eqref{eq:scaled} on $U$ proves the
assertion at the vacuum point as soon as a normalized
functional on $U$ is available.

Now fix any point $\xi$ different from the vacuum augmentation.
By Propositions~\ref{prop:lift} and~\ref{prop:split} we have
$J:U\to\prod_d W_d$ with $W=B\otimes P$. The growth constant
of $P$ is at most $A-\pi^2/3$, so such a point cannot occur
at induction index zero. Otherwise induction gives a normalized
functional on $P$, and Lemma~\ref{lem:product} supplies one on
$W$. With \eqref{eq:scaled} on $W$ put $\Lambda_t=\Phi_t J$.
The constant term is $\xi$. Each coefficient of $p_t(z)$ in $t$
is a scalar multiple of a single power of $z$, so preservation of
fixed modes and the finiteness just checked give
$\Lambda_t(C_t(a,b))=0$.

It remains to obtain a normalized functional on $U$ itself.
This is the assertion used when $U$ occurs as a tensor factor
at the next induction step. Since $J$ can mix the original
degrees, its extension to the degree completion of $U$ is
not automatic. Take the formal functional just constructed
at any one nonvacuum point and put
\[
       \varphi_U(v)=s^d[t^d]\Lambda_t(v)\quad(v\in U_d,\ d\in\Z),
       \qquad \varphi_U(U_d)=0\quad(d\notin\Z).
\]
Its value on the vacuum is one. For homogeneous $a,b$ of
degrees $d,e$ with $d+e$ integral, the required relation is
the coefficient of $t^{d+e+1}$ in $\Lambda_t(C_t(a,b))=0$
multiplied by $s^{d+e+1}$. For $d+e$ nonintegral all the
summands vanish separately. Applying \eqref{eq:scaled} to
$\varphi_U$ gives the remaining lift at the vacuum point.
This completes the induction.
\end{proof}

\subsection{The original integral conformal grading}

\begin{proof}[Proof of Theorem~\ref{thm:support}]
Apply Theorem~\ref{thm:liftpoint} for the grading $H$ to
an arbitrary point $\xi$ of $R_V$. Finite generation of $R_V$
follows from strong generation. We now use the original integral
grading $D=L(0)$. For the coordinate $\phi_t(z)=(\eg^{tz}-1)/t$
let $U(t)$ be the triangular operator satisfying
\begin{equation}\label{eq:deformedcoordinate}
 U(t)Y(a,z)b=Y(\eg^{tzD}U(t)a,\phi_t(z))U(t)b .
\end{equation}
Explicitly $U(t)=t^{-D}U t^D$, with $U$ as in
\eqref{eq:coordinate} below. Conjugating the field identity
there by $t^{-D}$ gives \eqref{eq:deformedcoordinate}.
Each coefficient of $t^j$ lowers the original weight by $j$,
and $U(0)=\id$. Both $U(t)$ and its inverse are polynomial
on each state by the lower bound on weights. The construction
in Section~\ref{sec:prelim} uses no finiteness hypothesis on
$A(V)$.

To specify the convention for Zhu's algebra, for $a\in V_d$ put
\[
      a*_V b=\Res_x\frac{(1+x)^d}{x}\,Y(a,x)b,\qquad
      a\circ_V b=\Res_x\frac{(1+x)^d}{x^2}\,Y(a,x)b .
\]
The span of the latter products is $O(V)$, and $*_V$ induces
the multiplication on $A(V)=V/O(V)$ \cite[Section~2]{Zhu}.
In particular $a\circ_V\vac=Ta+da$.
Let $\mathcal O_V$ be the $\C[t]$-span in $V[t]$ of
\[
              \Res_x x^{-2}(1+tx)^{\wt a}Y(a,x)b
\]
for homogeneous inputs. Each residue is polynomial by truncation,
also for negative weights. Since $x=\phi_t(z)$ gives
$p_t(z)\,dz=dx/x^2$ and $\eg^{tz}=1+tx$,
\eqref{eq:deformedcoordinate} takes the span of $C_t(a,b)$
onto $\mathcal O_V$. Thus $\Lambda_t U(t)^{-1}$ kills
$\mathcal O_V$ and has constant term $\xi$.

The highest weight parts of Zhu's products and circle products
give the graded surjection $R_V\to\gr A(V)$. If $v\in V_d$
has zero symbol in $\gr A(V)$, it equals a sum of circle
products of homogeneous states plus terms of weights less than
$d$. Give $t$ degree one and homogenize to a degree $N$ at
least $d$ and at least every $\wt a+\wt b+1$ for a circle
product $a\circ_V b$ in this expression. Each such product
becomes its indicated deformation multiplied by
$t^{N-\wt a-\wt b-1}$. Hence
\[
               t^{N-d}(v+t w(t))\in\mathcal O_V
                         \qquad(w(t)\in V[t]).
\]
Apply $\Lambda_t U(t)^{-1}$. Since $t$ is a nonzero
divisor in $\C[[t]]$, we can cancel $t^{N-d}$ and take
the constant term. This gives $\xi(v)=0$. The kernel is homogeneous
and every point annihilates it. The Nullstellensatz and finite
generation of $R_V$ imply that the kernel is nilpotent.
\end{proof}

\section{One-point traces and their modular translates}\label{sec:prelim}

We now establish the character estimate needed in
Theorem~\ref{thm:support}. Write $D=L(0)$ for the original
conformal grading and $\mu=\min\{d:V_d\ne0\}$. Throughout
Sections~\ref{sec:prelim}--\ref{sec:moment} we assume that
$V$ is strongly finitely generated and $\dim A(V)<\infty$.
We add simplicity in Sections~\ref{sec:correct}
and~\ref{sec:moment}. We first extend Liu's theorem on
one-point functions \cite[Theorem~A.1]{Liu}. For an algebra $A$ put
$\mathrm{HH}_0(A)=A/[A,A]$, where $[A,A]$ is the linear span
of commutators.

\begin{theorem}\label{thm:onepoint}
Let $V$ be a strongly finitely generated VOA with finite-dimensional
Zhu algebra. Every simple admissible module is ordinary.
The one-point traces of these modules, defined in
\eqref{eq:traces}, converge locally uniformly in the
upper half-plane. Regard each trace as a function of both
the inserted state and the modular parameter. The span
$\mathcal S$ of their $\mathrm{SL}_2(\Z)$-translates under
the action specified after \eqref{eq:traces} satisfies
\begin{equation}\label{eq:HHbound}
              \dim\mathcal S\le h,\qquad
              h=\dim\mathrm{HH}_0(A(V)).
\end{equation}
When $A(V)$ is semisimple the ordinary traces themselves form
a basis and satisfy \eqref{eq:modular}.
\end{theorem}

The last assertion in CFT type is \cite[Theorem~A.1]{Liu}.
For the $C_2$-cofinite case compare Miyamoto
\cite[Theorems~5.2 and~5.5]{Miy}, where pseudo-traces
and the commutator quotients of higher Zhu algebras occur.
For trace bases of one-point conformal blocks in the rational
case see Gao and Liu \cite[Theorem~6.17 and Remark~6.21]{GL}.
For quasi-lisse algebras see Arakawa and Kawasetsu
\cite[Theorem~5.7]{AK} on primary insertions and Arakawa,
van Ekeren and Li \cite[Theorems~1.1--1.3]{AvEL} on charged
blocks and traces under their stability hypotheses.

There is a geometric precedent for the bound \eqref{eq:HHbound}.
The nodal fiber of elliptic coinvariants is $\mathrm{HH}_0(A(V))$
\cite[Section~11, preceding (11.5)]{vEHch},
\cite[Proposition~5.2]{SYZ}. In the quasi-lisse setting of
Shan, Yan and Zhu \cite[Propositions~3.4, 5.4 and~5.5]{SYZ},
the same dimension bound follows from their results.
Indeed the generic rank of the finite module of coinvariants
is at most the dimension of the nodal fiber. On the smooth
locus the translates give horizontal functionals, determined
by their values at one point on a simply connected open set.
Here we bound the orbit of ordinary traces without assuming
quasi-lisseness or identifying it with all conformal blocks.
For \eqref{eq:HHbound} we take representatives of the full
commutator quotient and allow a nondiagonal residue matrix in
the differential system at the cusp. We give the estimates
and proof in Appendix~\ref{app:modular}.

Choose a complete set $\calW$ of simple admissible
modules with nonzero top levels. These tops are the simple
$A(V)$-modules by \cite[Theorem~7.2]{DLM}. We write
$M=\bigoplus_{n\ge0}M(n)$ with $D=h_M+n$ on $M(n)$, since
the class of $\omega$ is central and the top generates.
The lowest level of $V$, graded by $D-\mu$, is nonzero
and finite dimensional. It is an $A(V)$-module, so $A(V)$
has a nonzero trace functional and $h\ge1$.
A superscript $\transpose$ denotes transpose.

\subsection{Exponential coordinates}

For a homogeneous vector $a$ set $o(a)=a_{\wt a-1}$ and extend
linearly. We call $o(a)$ the zero mode. The term \emph{zeroth
product} always refers to $a_0$.
Use the coordinate $\phi(z)=\eg^z-1$ and the operator $U=R(\phi)^{-1}$
in the convention of \cite[(B.1)]{Liu}. Thus
\begin{equation}\label{eq:coordinate}
 \begin{gathered}
 U\vac=\vac,\qquad UTU^{-1}=T+D,\qquad
 U\omega=\omega-\tfrac{c}{24}\vac,\\
 UY(a,z)U^{-1}=Y(\eg^{zD}Ua,\eg^z-1)=Y[Ua,z].
 \end{gathered}
\end{equation}
We give the construction to check that a lower bound on weights
suffices. Write
\[
 U=\cdots\exp(b_3 L(3))\exp(-L(2)/12)\exp(L(1)/2).
\]
The first conjugation replaces $T$ by $T+D+L(1)/4$.
After removing the terms in $L(1),\ldots,L(k-1)$, cancel
the coefficient of $L(k)$ by conjugating with
$\exp(b_{k+1}L(k+1))$. This is possible because
$[L(k+1),T]=(k+2)L(k)$ and no other term changes the
coefficient of $L(k)$. The product and its inverse act by
finite sums on each vector. In the iterated commutators with $Y(a,z)$ a total lowering
$r$ gives terms $z^kY(v,z)$ with $k\ge0$ and
$\wt v=\wt a+k-r$. Thus $r\le\wt a+k-\mu$, and for the coefficient of
$z^m$ applied to $b$ also $r\le\wt a+\wt b+m-\mu$. Hence the conjugate is $Y(B(z),z)$ with $B(z)\in V[[z]]$.
Applying it to $\vac$ gives
\[
    \eg^{zT}B(z)=\eg^{z(T+D)}Ua
                 =\eg^{(\eg^z-1)T}\eg^{zD}Ua ,
\]
where the last equality follows by differentiation using
$[D,T]=T$. Thus $B(z)=\eg^{(\eg^z-1-z)T}\eg^{zD}Ua$.
Translation gives the field formula, with substitution
well defined since $\eg^z-1-z$ has order two. The formula for $\omega$ follows
from $L(2)\omega=(c/2)\vac$. The bracket grading operator is
$L[0]=UDU^{-1}$, and the bracket modes are defined by
$Y[a,z]=\sum_{m\in\Z}a[m]z^{-m-1}$.

Let $q=\eg^{2\pi\ii\tau}$, $\tau\in\HH$, and $\nu_M=h_M-c/24$.
Define
\begin{equation}\label{eq:traces}
 Z_M(a,\tau)=\tr_M o(Ua) q^{D-c/24},\qquad
 Z(a,\tau)=(Z_M(a,\tau))_{M\in\calW}.
\end{equation}
Fractional powers of $q$ use this value of $\tau$. Define
$(Z_M|_\gamma)(a,\tau)=j_\gamma(\tau)^{-d}Z_M(a,\gamma\tau)$
for $a$ of ordinary weight $d$ and extend linearly. Here
$j_\gamma(\tau)=c_\gamma\tau+d_\gamma$ for
$\gamma=\left(\begin{smallmatrix}a_\gamma&b_\gamma\\c_\gamma&d_\gamma\end{smallmatrix}\right)
\in\mathrm{SL}_2(\Z)$. Set
$\mathcal S=\operatorname{span}\{Z_M|_\gamma:M\in\calW,\ \gamma\in\mathrm{SL}_2(\Z)\}$.
This is a space of functions of both the state and the modular
parameter. When $A(V)$ is semisimple we obtain a representation
$\rho$ such that
\begin{equation}\label{eq:modular}
 Z(a,\gamma\tau)=j_\gamma(\tau)^d\rho(\gamma)Z(a,\tau)
                         \qquad(a\in V_d).
\end{equation}
Indeed the top functionals $t_M(a)=\tr_{M(0)}o(Ua)$ are linearly
independent by the matrix blocks of $A(V)$ and invertibility of
$U$. On states dual to these functionals the matrix of the
traces has constant coefficient the identity after $q^{\nu_M}$
is removed from each row. There are $h$ independent traces in
the semisimple case, proving the claim from \eqref{eq:HHbound}.

For the logarithmic expansion under $C_2$-cofiniteness see
Dong, Li and Mason \cite[Theorem~6.5]{DLMtrace}. Here
\eqref{eq:HHbound} gives an explicit uniform bound on the
logarithmic degree.

\begin{lemma}\label{lem:logs}
Under the assumptions of Theorem~\ref{thm:onepoint}, put
$s=-2\pi\ii\tau$. There is a finite set $\Xi\subset\C$ such
that for every $F\in\mathcal S$ and every $v\in V$
\begin{equation}\label{eq:logs}
 F(v,\tau)=\sum_{\lambda\in\Xi}\sum_{n\ge0}
        P_{F,v,\lambda,n}(s)\eg^{-s(\lambda+n)},
             \qquad \deg P_{F,v,\lambda,n}\le h-1 .
\end{equation}
The series converges absolutely for $\Re s>0$. Each
$P_{F,v,\lambda,n}$ is a polynomial in $s$.
\end{lemma}
\begin{proof}
The operator of translation by one in $\tau$ is invertible on
$\mathcal S$. On a generalized eigenspace its matrix acting on
a column of basis functions is $\exp(2\pi\ii\lambda I+N)$
with $N^h=0$. Multiplication of that column by
$\eg^{-2\pi\ii\lambda\tau}\exp(-\tau N)$ gives periodic
holomorphic functions. By \eqref{eq:sector} of Appendix~\ref{app:modular}
they grow at most exponentially on a vertical strip of width
one as $\operatorname{Im}\tau\to\infty$, with rate bounded
independently of the inserted state. Indeed the extra powers
of $\operatorname{Im}\tau$ for each state can be absorbed by
one fixed additional exponential. Hence as functions of $q$
they have at worst poles of uniformly bounded order at zero.
Use their Laurent series, shifting $\lambda$ by the required
integer, and undo the exponential matrix. This proves the
lemma.
\end{proof}

The next trace identity will be useful for the analytic estimates
and for the moments of a zero mode. Write
\[
 X_M(a,x)=Y_M(x^D Ua,x),\qquad
 a(f)b=\Res_{z=0}f(z)Y(a,z)b\,dz.
\]
Use the kernels
\begin{equation}\label{eq:J}
 J(z,\tau)=\frac{\eg^z}{\eg^z-1}-\frac12+
 \sum_{m\ge1}\frac{q^m}{1-q^m}(\eg^{-mz}-\eg^{mz}),
 \qquad P(z,\tau)=-\partial_z J(z,\tau).
\end{equation}
At $z=0$ their principal parts are $1/z$ and $1/z^2$.

\begin{lemma}\label{lem:trace}
Let $M\in\calW$ and $a,b\in V$ be homogeneous. On each
level of $M$ the traces of the two orders of $X_M(a,x)$
and $X_M(b,1)$ are expansions of one rational function.
Let $K_M$ be the sum of these functions with the term at
level $n$ weighted by $q^{\nu_M+n}$. Write $O_l$ for the
coefficient of $x^l$ at infinity, with $X_M(a,x)$ first,
and $I_l$ for the coefficient at zero, with $X_M(a,x)$ last.
Then, with $l\in\Z$ and coefficientwise in $q^{\nu_M}\C[[q]]$,
\begin{align}
 O_l &= q^l I_l,\qquad
 O_l-I_l = \Res_{z=0}\eg^{-lz} Z_M(Y(a,z)b,\tau)\,dz ,
                  \label{eq:OI}\\
 Z_M(a_0b)&=Z_M(a(P)b)=0,\qquad
 Z_M(a(J)b)=\tr_M o(Ua)o(Ub) q^{D-c/24}.
                  \label{eq:tracerel}
\end{align}
The expansion of $K_M$ at $x=\eg^z=1$ is $Z_M(Y(a,z)b,\tau)$.
In particular $Z_M(\omega(J)b)=(2\pi\ii)^{-1}\partial_\tau Z_M(b)$.
\end{lemma}
\begin{proof}
This is Zhu's residue calculation \cite[Section~4]{Zhu},
in the form of \cite[Lemma~B.1]{Liu}. The coefficient of $x^l$ in
$X_M(a,x)$ changes levels by $l$. On level $n$ the outer product
has no powers above $n$ and the inner one none below $-n$.
After multiplication by $(x-1)^k$ for a locality exponent $k$,
the results agree, hence are Laurent polynomials. Associativity
at $x=1$ and \eqref{eq:coordinate} give the stated expansion.
Cyclicity between levels $n$ and $n-l$ gives the first equality
in \eqref{eq:OI}. The residue theorem with $x^{-l}dx/x$ gives
the second. At $l=0$ it gives $Z_M(a_0b)=0$.

For $l\ne0$ the $x^{-l}$ coefficients of $J$ at infinity and zero
are $1/(1-q^l)$ and $q^l/(1-q^l)$, respectively, by
\eqref{eq:J}. Their contributions to the residue at $1$ cancel by
\eqref{eq:OI}, also after multiplication by $l$ for $P$.
For $J$ the two constant terms $1/2$ and $-1/2$ leave
$(O_0+I_0)/2$, the indicated zero-mode trace. These calculations
are finite at each fixed $q$-order by the two level bounds and
the Laurent polynomial coefficients of the positive powers of $q$
in $J$. Finally use $o(U\omega)=D-c/24$.
\end{proof}

\section{A positive half-integral grading}\label{sec:correct}

Let $V$ be simple and satisfy the hypotheses of
Theorem~\ref{thm:onepoint}. Our aim is to construct a conformal grading with the
positivity and vacuum properties of Theorem~\ref{thm:support}.
Wang and Yang \cite[Sections~6.1--6.2, in particular
Propositions~6.6 and~6.18]{WY} construct a correcting current
and establish the integrality of twice its zero mode in
their setting. For a simple VOA of CFT type, Sun and Yang
\cite[Proposition~3.2 and Theorem~3.9]{SYreg} prove existence
of a correction under regularity and derive the half-integral
grading from any solution of the correction equation without
assuming regularity. See also Shen \cite[Section~6.1]{ShenF}
for its use in comparing regular VOAs. Under the hypotheses of
his Theorem~A and the one-point property, Liu
\cite[Lemmas~6.1 and~6.2]{Liu} derives the correction
and the charge bound from the vacuum pairing.
For the conformal shift itself in the primary case see Dong and Mason
\cite[Sections~3 and~6]{DMshift}.

Here we adapt the lowest-weight trace argument of
\cite[Section~6.1]{WY} before $C_2$-cofiniteness is known.
We use a character of $R=R_V$ and take a power of a weight-one
insertion high enough to separate the polynomial factors in
\eqref{eq:logs}. A map into the full dual then controls the
spectrum in the presence of negative weights.

\begin{proposition}\label{thm:correct}
Let $V$ be a simple, strongly finitely generated VOA with
$\dim A(V)<\infty$, $D=L(0)$ and lowest weight $\mu$.
There are a Virasoro vector $\Omega$ with $\Omega_0=T$
and a state $j\in V_1$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The operator $j_0$ is diagonalizable with integral spectrum.
The operators $D$ and $D-j_0$ have spectra bounded below by
$\mu$ on $V$.
\item $H=\Omega_1=D-j_0/2$ gives a nonnegative half-integral
grading with finite-dimensional homogeneous spaces and vacuum
line in degree zero. Its vacuum projection kills $\Omega_2$.
\item The state $j$ is primary of weight one for $\Omega$
if nonzero. Its products satisfy $j_0 j=0$,
$j_1 j\in\C\vac$ and $j_m j=0$ for $m\ge2$.
\end{enumerate}
\end{proposition}

\subsection{The residue character of the degree-zero algebra}

For $V_d=0$ when $d<-1$, Dong and Mason
\cite[Theorem~2 and Proposition~4.3]{DMlocal} relate the
locality of the symmetrized weight-zero algebra to central
idempotents. See also Mason \cite[Lemma~6.13]{Mason} for
idempotents with vanishing singular self-products. We work
with $(R_V)_0$ and use the Li filtration to lift its
idempotents for an arbitrary lower bound.

\begin{lemma}\label{lem:origin}
The degree-zero algebra $R_0$ is local. Its residue character, extended
by zero to the other weights, is a character of $R$. Denote its
pullback to $V$ by $f$. Then
\begin{equation}\label{eq:origin}
 f(TV)=0,\quad f(a_{-1}v)=f(a)f(v),\quad
 f(x_0v)=0\quad(x\in V_1).
\end{equation}
\end{lemma}
\begin{proof}
Use the Li filtration $F$ from Section~\ref{sec:squares}.
Lift an idempotent $e\in R_0$ to $a\in V_0$. If
$\delta=a_{-1}a-a\in F^pV$, $p\ge1$, choose $x\in F^pV\cap V_0$
with symbol $-(2e-1)\gr_p\delta$. In the graded algebra
$(2e-1)^2=1$, so replacing $a$ by $a+x$ raises the filtration of the
error. Since the filtration on $V_0$ terminates, this gives a
lift satisfying $a_{-1}a=a$.
If $Ta$ had a nonzero leading symbol $y$, the translation rule
$Ta=(Ta)_{-1}a+a_{-1}Ta$ would imply $(2e-1)y=0$. Thus $Ta=0$.
The field $Y(a,z)$ is constant, and its sole mode commutes with all
fields by locality. It is idempotent since it commutes with all modes
and $a_{-1}^2\vac=a_{-1}\vac$. Simplicity gives $a=0$ or $\vac$.
The finite-dimensional commutative algebra $R_0$ is therefore local.

Each negative-weight homogeneous element of $R$ is nilpotent.
A product of opposite nonzero weights consequently lies in the
radical of $R_0$. This proves the character assertion.
Now $TV\subset C_2(V)$, and $x_0$ induces a derivation on $R_0$.
Its exponential preserves the unique maximal ideal, and the induced
derivation on $\C$ is zero. This gives \eqref{eq:origin}.
\end{proof}

\begin{lemma}\label{lem:corrector}
There is $r\in V_1$ with
\begin{equation}\label{eq:corrector}
                    f\big(L(1)-2r_1\big)=0 .
\end{equation}
\end{lemma}
\begin{proof}
We adapt \cite[Lemmas~6.3--6.5 and Proposition~6.6]{WY}
to the character in Lemma~\ref{lem:origin}. In the modular
inversion step of \cite[Lemma~6.1]{Liu} the translation
$\tau\mapsto\tau+1$ acts semisimply. We use powers of a state
to allow nontrivial Jordan blocks.
The form $B_f(x,y)=f(x_1y)$ on $V_1$ is symmetric by skew symmetry
and $fT=0$. Its radical $E$ contains $TV_0$, since
$f(v_0x)=-f(x_0v)=0$ for $v\in V_0$ and $x\in V_1$.

\smallskip
\noindent\emph{Local nilpotence.}
We first show that $a_0$ acts locally nilpotently on $V$ for
$a\in E$.
Indeed $a_0a\in TV_0$ by skew symmetry, and $a_0$ preserves $TV_0$.
Projecting $a$ to the generalized zero eigenspace of $a_0$ changes
it by an element of $TV_0$ and leaves $a_0$ unchanged.
It also leaves $f(L(1)a)$ unchanged, since $L(1)TV_0\subset TV_{-1}$. We can thus
suppose $a_0^k a=0$ for some $k$. Since
$(\operatorname{ad}a_0)^k a_m=(a_0^k a)_m=0$, each $a_m$ preserves
the generalized eigenspaces of $a_0$. If $\lambda\ne0$ is an
eigenvalue, choose a $\lambda$-eigenvector $u$ of least possible
weight $p$ in its generalized eigenspace. Then $a_m u=0$ for $m>0$.
Since $T=\omega_0$, the mode words on $u$ span the ideal
it generates, hence all of $V$. By \eqref{eq:singlemode}
one such single mode has nonzero $f$-value. Using $fT=0$,
skew symmetry then gives a homogeneous $v$ of weight $l$
with $f(u_{p+l-1}v)\ne0$. Choose $l$ minimal and set
$n=p+l-2$. Since $u_nv\in V_1$,
\[
 0=f(a_1u_nv)=\lambda f(u_{n+1}v)+f(u_n a_1v)
             =\lambda f(u_{n+1}v),
\]
a contradiction. Here $a_1v$ has weight $l-1$.

\smallskip
\noindent\emph{Traces of powers.}
Write $E_-=\ker f\cap V_{\le0}$ and
$\kappa=f(L(1)a)/2$. We claim that for $v_m=a_{-1}^m\vac$
one has
\begin{equation}\label{eq:vanishingpowers}
                    Z_V(v_m,\tau)=\kappa^m Z_V(\vac,\tau)
                       \qquad(m\ge1).
\end{equation}
First every nonempty product of modes of homogeneous letters
from $\C a+E_-$ with total mode degree zero has trace zero
on each $V_n$. The commutator of two modes of these letters is a linear
combination of modes of letters in the same subspace. In fact
$a_0a\in TV_0=T(E_-\cap V_0)$, $a_1a\in E_-$, and
$a_i a$ for $i\ge2$ has negative weight if nonzero.
For a weight-zero input use $f(a_0V_0)=f((V_0)_0 a)=0$.
The remaining singular products have negative weight.
Derivatives of $E_-$ give modes of $E_-$ by translation.

First suppose each mode in the product has degree zero.
All factors preserve the Li filtration on $V_n$. The zero
mode of a letter of negative weight has index at most $-2$,
so it strictly increases the filtration. On $\gr_F V_n$
the letters from $E_-\cap V_0$ act by multiplication by
elements of $\mathfrak r=\operatorname{rad}(R_0)$. The
operator $a_0$ acts by a derivation preserving $\mathfrak r$.
It therefore preserves the finite filtration
$\mathfrak r^k\gr_F V_n$, while multiplication by an element
of $\mathfrak r$ strictly increases its index. Thus a product
containing a letter from $E_-$ has zero trace. A nonempty
power of $a_0$ has zero trace by local nilpotence.

For the remaining products induct on the number of modes.
Move a mode $X$ of nonzero degree $k$ to the front and
then to the back. The commutators give shorter products of
total degree zero and have trace zero by induction. If $Y$
is the product of the remaining modes, we obtain
\[
   \tr_V XYq^D=\tr_V YXq^D,\qquad
   \tr_V XYq^D=q^k\tr_V YXq^D .
\]
The second identity uses cyclicity between $V_n$ and
$V_{n-k}$. Since $1-q^k\ne0$ in $\C((q))$, the formal
traces vanish, proving the assertion on each weight space.

Now $Ua=a+\kappa\vac+b$ for some $b\in E_-$ by the
triangular coordinate formula. By \eqref{eq:coordinate},
$Uv_m=(Ua)[-1]^m\vac$. Expand these bracket products in
ordinary modes. The term with only scalar inputs is
$\kappa^m\vac$. For all other terms the zero mode at any
fixed level is a finite sum of nonempty mode products as
above, by the iterate formula and truncation. Indeed discarding
the vacuum modes leaves at least one mode of $a$ or of
a letter in $E_-$, and taking the zero mode forces total
mode degree zero. This proves
\eqref{eq:vanishingpowers}.

\smallskip
\noindent\emph{The radical and modular inversion.}
For inversion let $F=Z_V|_{\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)}$.
Since $\wt v_m=m$ the identity gives
$F(v_m,\tau)=(\kappa/\tau)^m F(\vac,\tau)$. Choose $m=h$
as in Theorem~\ref{thm:onepoint}. By \eqref{eq:logs}, the
powers of $\tau$ multiplying each exponential in both $F$'s
range from zero to $h-1$. Multiply the identity by $\tau^h$.
Uniqueness of such expansions forces $\kappa=0$, since
$F(\vac,\tau)$ is not identically zero. To see uniqueness, group the exponents modulo $\Z$.
The groups are generalized eigenspaces for translation
$\tau\mapsto\tau+1$ with distinct eigenvalues, so they
separate. In a group with representative $\lambda$, remove
$\eg^{2\pi\ii\lambda\tau}$. What remains is a polynomial
in $\tau$ with periodic coefficients. A finite difference
of order equal to its degree isolates its leading coefficient
up to a nonzero factorial. Descending on the degree proves
uniqueness. The powers on the left after multiplication
by $\tau^h$ start at $h$, while those on the right end at
$h-1$.

Thus the functional $fL(1)$ on $V_1$ annihilates $E$
and is represented by $2r$ under $B_f$. Both sides of
\eqref{eq:corrector} vanish on all weights other than one.
\end{proof}

\subsection{A map to the full dual}

Following Wang and Yang \cite[Lemma~6.8]{WY}, first project
the shifted vector to generalized charge zero. Let $Q=r_0$.
It commutes with $D$ and $T$. Skew symmetry gives
$Q\omega\in T^2V_0$ and $Qr\in TV_0$. In the first calculation
$-Tr+TDr=0$. Project $\omega+Tr$ to the generalized zero
eigenspace of $Q$ in $V_2$ and denote this projection by $\Omega$.
The other components belong to $T^2V_0$ since $Q$ is invertible
on their generalized eigenspaces and preserves $T^2V_0$. Thus
\begin{equation}\label{eq:Omega}
 \Omega=\omega+T\widetilde r,\qquad
 \widetilde r-r\in TV_0,\qquad
 \Omega_0=T,\quad H=\Omega_1=D-Q,\quad
 A=\Omega_2=L(1)-2\widetilde r_1 .
\end{equation}
In this section $A$ denotes $\Omega_2$. We have $[D,A]=-A$ and $fA=0$ by \eqref{eq:corrector} and
$f(v_0 V_1)=0$ for $v\in V_0$.

\begin{lemma}\label{lem:bound}
The operator $D-2Q$ is semisimple on $V$ with integral eigenvalues
at least $\mu$ and finite-dimensional eigenspaces. Moreover $H$
has the grading in Proposition~\ref{thm:correct}\textup{(b)}.
\end{lemma}
\begin{proof}
We use a single map encoding the pairings between different
weights. Compare \cite[(6.1)]{Liu} on quasi-primary states
and \cite[Theorem~6.10 and Proposition~6.18]{WY} for the
zero-charge space and integrality.
Define $\mathcal J:V\to V^*$ by
$\mathcal J(v)(u)=f(Y(v,1)u)$. Only one mode contributes for each
pair of homogeneous inputs. This is an injection. If
$\mathcal J(v)=0$, then $f(Y(v,1)Y(a,x)u)$ vanishes in the expansion
at $x=0$. Since $f\in V'$, this is a rational matrix coefficient.
Locality and associativity identify its expansion at $x=1$ with
$f(Y(Y(a,x-1)v,1)u)$. Thus $a_m v\in\ker\mathcal J$ for all $a\in V$ and $m\in\Z$,
including $T v=\omega_0 v$. The kernel is an ideal and
$\mathcal J(\vac)=f\ne0$, proving injectivity by simplicity.

Use the commutator
\[
 [A,Y(v,z)]=Y(Av,z)+2zY(Hv,z)+z^2\partial_zY(v,z).
\]
For $v,u$ of ordinary weights $d,l$, respectively, applying $f$ to
the derivative term at $1$ gives $-(d+l)\mathcal J(v)(u)$.
The resulting identity is
\begin{equation}\label{eq:Jconj}
        \mathcal J(D-2Q+A)=(D-A)^\transpose\mathcal J .
\end{equation}
Here no commutation between $Q$ and $A$ has been assumed.
Since $D-A=\eg^{-A}D\eg^A$, the right hand operator is conjugate
to $D^\transpose$ on the full dual $\prod_{k\ge\mu}V_k^*$.
For $D^\transpose$ the equation
$(D^\transpose-\lambda)^k\psi=0$ reads
$(l-\lambda)^k\psi_l=0$ in every component. Thus a nonzero
generalized eigenvector is an eigenvector supported on one weight.
The conjugation is defined on the full dual because $A$ is
locally nilpotent on $V$. Since $\mathcal J$ is injective,
$D-2Q+A$ on each invariant finite-dimensional $V_{\le d}$
is semisimple with spectrum in $\Z_{\ge\mu}$.
Taking the successive quotients shows the same for $D-2Q$ on $V_d$.
In particular $Q$ is semisimple, so $Q\Omega=0$ and $[Q,A]=0$.

We can now conjugate on both sides of \eqref{eq:Jconj}. The injection
\[
 \widetilde{\mathcal J}=(\eg^{-A})^\transpose\mathcal J\eg^A
 \quad\text{satisfies}\quad
 \widetilde{\mathcal J}(D-2Q)=D^\transpose\widetilde{\mathcal J}.
\]
Indeed $[D-2Q,A]=-A$ now gives
$D-2Q+A=\eg^A(D-2Q)\eg^{-A}$.
Thus every eigenspace of $D-2Q$ injects into a single $V_k^*$.
For a joint $(D,Q)$ vector $v$ of label $(d,\beta)$ put $k=d-2\beta$.
Its $H$-weight is $(d+k)/2\ge(d+\mu)/2$, which also gives finite
multiplicities for $H$. It suffices to evaluate
\[
 \widetilde{\mathcal J}(v)(u)=f(Y(\eg^Av,1)\eg^{-A}u),\qquad u\in V_k.
\]
If $d+k<0$, every contributing index is at most $-2$, so this
value vanishes. If $d+k=0$, only $f(v_{-1}u)=f(v)f(u)$ can contribute.
When $k\ne0$ the latter is zero as well. When $d=k=0$
we obtain $\widetilde{\mathcal J}(v)=f(v)f$ in the full
dual, since both sides are supported at weight zero.
As $\widetilde{\mathcal J}(\vac)=f$, injectivity gives
$v=f(v)\vac$. Thus $H$ has no negative weights and its
degree-zero space is the vacuum line.
\end{proof}

\subsection{The current}

\begin{proof}[Conclusion of the proof of Proposition~\ref{thm:correct}]
The functional $f$ annihilates $Q V$ by \eqref{eq:origin}.
Since $fD=0$ as well, it is the vacuum projection for $H$,
and $fA=0$ was proved above.
Since $H\Omega=2\Omega$, Lemma~\ref{lem:bound} gives
$\Omega_m\Omega=0$ for $m\ge4$ and $\Omega_3\Omega\in\C\vac$.
Skew symmetry yields $\Omega_2\Omega=0$. Together with
\eqref{eq:Omega} these products give the Virasoro relations.
Let $j/2$ be the projection of
$\widetilde r$ to the kernel of $Q$. As $Q\widetilde r\in TV_0$,
we have $j/2-\widetilde r\in TV_0$ and $j_0=2Q$.
Then $Hj=j$, and $Aj\in\C\vac$ vanishes by $fA=0$.
All $\Omega_m j$ for $m\ge3$ vanish by the $H$-grading,
proving primarity when $j\ne0$. As $j_0j=2Qj=0$, the only
possibly nonzero $j_mj$ for $m\ge0$ is $j_1j=K\vac$ for
some $K\in\C$.

\end{proof}

\section{The character of the corrected grading}\label{sec:moment}

We finish the proof without reality assumptions on the
central charge or lowest weights. For a simple $C_2$-cofinite
VOA, the estimate for $D$ in Lemma~\ref{lem:moment} already
follows by taking the adjoint module in
Shen \cite[Theorem~7.3]{Shen}. We need the estimate for both
$D$ and $H$ before $C_2$-cofiniteness is known.
To control the first moment
we use one high even moment. Its order depends only on the
dimension $h$ of the commutator quotient of Zhu's algebra.
For transformation laws of current traces see Miyamoto
\cite[Main Theorem]{MiyTheta} and Krauel and Mason
\cite[Theorem~1]{KM}. Here $j$ need not be primary for the
original conformal vector and the one-point system can have
logarithmic terms. We need only a bound on the powers of
$1/t$ that occur in each moment.

\begin{lemma}\label{lem:moment}
Let $V$ be a simple, strongly finitely generated VOA with
$A(V)$ finite dimensional. Take $j,H$ as in Proposition~\ref{thm:correct}.
For some $A\ge0$ one has
\[
 \log\tr_V\eg^{-tD}=A/t+O(1),\qquad
 \log\tr_V\eg^{-tH}=A/t+O(1)\qquad(t\downarrow0).
\]
\end{lemma}
\begin{proof}
For $t>0$ put
\[
         Z(t)=\tr_V\eg^{-tD},\qquad
         \mathsf{M}_m(t)=\tr_V j_0^m\eg^{-tD}\qquad(m\ge0).
\]
Thus $\mathsf{M}_0=Z$. We first control the powers of $1/t$ in
the modular expansions of these moments. We then prove
$|\mathsf{M}_1(t)|/Z(t)=O(t^{-1})$ and use this estimate to compare
the characters for $D$ and $H$.

\smallskip
\noindent\emph{The range of powers after inversion.}
Set $s=1/t$. We claim that for every $m\ge0$ there is an
absolutely convergent expansion
\begin{equation}\label{eq:moment-range}
 \eg^{c/(24s)}\mathsf{M}_m(1/s)=
 \sum_{\lambda\in\Xi}\sum_{n\ge0}
       P_{m,\lambda,n}(s)\eg^{-4\pi^2s(\lambda+n)},
 \qquad
 P_{m,\lambda,n}\in\sum_{k=\mu}^{m+h-1}\C s^k .
\end{equation}
Here $\Xi$ and $h$ are as in Lemma~\ref{lem:logs}.
For $m=0$ the lower bound on $k$ can be replaced by zero.

For $v\in V_b$, the definition of the slash action gives
\[
 Z_V(v,\ii/(2\pi s))=(2\pi\ii s)^b F(v,2\pi\ii s),
 \quad F=Z_V|_{\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)}.
\]
This proves the assertion for $m=0$ using \eqref{eq:logs},
with lowest possible power zero. To treat the moments write
$j_1j=K\vac$. For the bracket products one has $j[0]j=0$,
$j[1]j=K\vac$ and $j[k]j=0$ for $k\ge2$. In fact
$\wt j=1$, so the singular part results from expanding
$K\eg^z/(\eg^z-1)^2$. Set $v_l=j[-1]^l\vac$,
$\widehat Z_V(v,\tau)=\tr_V o(v)q^{D-c/24}$ and
$E_2=1-24\sum_{n\ge1}nq^n/(1-q^n)$. Then
\begin{equation}\label{eq:Wickpower}
 \tr_V\eg^{xj_0}q^{D-c/24}
  =\exp(K E_2 x^2/24)
       \sum_{l\ge0}\frac{x^l}{l!}\widehat Z_V(v_l,\tau).
\end{equation}
This is a formal identity in $x$. Indeed $j[1]v_l=lKv_{l-1}$
and $j[k]v_l=0$ for $k\ge2$. Apply \eqref{eq:tracerel} to
$U^{-1}j,U^{-1}v_l$, noting that $[z]J=E_2/12$.
The calculation works with any $j_0^r$ inside the trace,
since $j_0$ commutes with both fields. Writing
$T_{r,l}=\tr_V j_0^r o(v_l)q^{D-c/24}$ gives
\[
          T_{r+1,l}=T_{r,l+1}+(K E_2/12)lT_{r,l-1}.
\]
Repeated application gives
$T_{m,0}=\sum_{i=0}^{\lfloor m/2\rfloor}
\frac{m!}{2^i i!(m-2i)!}(K E_2/12)^i T_{0,m-2i}$,
since the coefficient counts the ways to choose $i$
unordered disjoint pairs among $m$ indices. This proves
\eqref{eq:Wickpower}.

The weights in $U^{-1}v_l$ are at most $l$. The transformation
of $J$ in Appendix~\ref{app:modular} gives
$E_2(-1/\tau)=\tau^2 E_2(\tau)+6\tau/(\pi\ii)$ by taking the
linear coefficient. Thus each contraction costs at most two
powers of $s$, proving the stated range for $\mathsf{M}_m$ by
\eqref{eq:Wickpower} and \eqref{eq:logs}. The expansions
converge absolutely, and after finitely many leading real
exponential rates there is a strictly smaller rate bounding
the tail up to a fixed power of $s$. This follows by comparison
with the absolutely convergent series at a fixed $s>0$.

\smallskip
\noindent\emph{A uniform lower bound on the positive ray.}
After combining equal exponents the leading part for $Z$ has
the form
\begin{equation}\label{eq:exponential}
 Z(1/s)=\eg^{-c/(24s)}\eg^{As}s^p
                  \left(G(s)+O(s^{-1})\right),
\end{equation}
where $0\le p\le h-1$ is an integer, $A\ge0$ since $Z\ge1$,
and $G$ is a nonzero finite sum of exponentials with distinct
real frequencies. On every interval of a sufficiently large
fixed length the average of $|G|^2$ is at least half the sum
of squared moduli of its coefficients by direct integration.
In a fixed interval ending at $s$ choose a point with $|G|$
bounded below accordingly. Monotonicity in $s$ of
$\eg^{\mu/s}Z(1/s)$ then gives a uniform lower bound.
Consequently
\begin{equation}\label{eq:power}
                  Z(1/s)\asymp \eg^{As}s^p\qquad(s\to\infty).
\end{equation}

\smallskip
\noindent\emph{From a high moment to the first moment.}
On $V_d$ the absolute value of every $j_0$-eigenvalue is
$O(d-\mu+1)$. Indeed by Lemma~\ref{lem:positive},
positive weights are spanned by negative
mode words in a finite list of positive weights. Take the
$j_0$-eigencomponents of the letters. The length at weight
$d>0$ is at most $d$ and the eigenvalues add. The remaining
spaces are finite dimensional. Hence for fixed $m$
\[
 |\mathsf{M}_m(t)|\le C_m t^{-2m} Z(t-t^2)
      =O\big(\eg^{A/t} t^{-p-2m}\big)\qquad(t\downarrow0).
\]
For $m>0$, the factor $(d-\mu+1)t^2\eg^{-t^2d/m}$ is
bounded uniformly in $d\ge\mu$ and $0<t<1/2$. The second
estimate follows from \eqref{eq:power} since
$(t-t^2)^{-1}-t^{-1}$ stays bounded.

Group identical exponents in \eqref{eq:moment-range}. If the
largest real exponential rate $A_m$ exceeded $A$, let $p_m$
be the highest power of $s$ at rate $A_m$. Dividing by
$\eg^{A_m s}s^{p_m}$, the last bound would force a nonzero
trigonometric polynomial to tend to zero. This contradicts
the mean-square estimate above. Hence \eqref{eq:moment-range}
gives $\mathsf{M}_m(1/s)=O(\eg^{As}s^{m+h-1})$, a bound that also
holds for an identically vanishing moment.
Choose an even $m>h$. By H\"older's inequality on a joint
eigenbasis with probabilities $\eg^{-d/s}/Z(1/s)$,
\[
 \frac{|\mathsf{M}_1(1/s)|}{Z(1/s)}
   \ \le\ \left(\frac{\mathsf{M}_m(1/s)}{Z(1/s)}\right)^{1/m}
   =O(s^{1+(h-1-p)/m})=o(s^2).
\]
Thus $\mathsf{M}_1(1/s)=o(\eg^{As}s^{p+2})$. A nonzero term at
rate $A$ with highest power at least $p+2$ would again
contradict the mean-square estimate. The powers in
\eqref{eq:moment-range} are integers, so the highest
remaining power at that rate is at most $p+1$.
This proves $\mathsf{M}_1(t)=O(t^{-1} Z(t))$.

\smallskip
\noindent\emph{Comparison of the two gradings.}
The map $\widetilde{\mathcal J}$ in Lemma~\ref{lem:bound}
embeds each eigenspace of $D-j_0$ into the dual of the
corresponding eigenspace of $D$. Cauchy--Schwarz and
Jensen's inequality on the joint eigenbasis give
\[
 Z(t)\exp\left(\frac{t\mathsf{M}_1(t)}{2Z(t)}\right)
       \ \le\ \tr_V\eg^{-tH}
       \ \le\ \left(Z(t)\tr_V\eg^{-t(D-j_0)}\right)^{1/2}
       \ \le\ Z(t).
\]
For the left inequality use
$\eg^{-tH}=\eg^{-tD}\exp(tj_0/2)$ and the probability
weights $\eg^{-td}/Z(t)$. For the upper bound write
$H=(D+(D-j_0))/2$ and use the eigenspace injection.
The exponent in the lower bound stays bounded. Hence
$\tr_V\eg^{-tH}\asymp \eg^{A/t}t^{-p}$ by \eqref{eq:power}.
Applying \eqref{eq:ordinary} to the corrected grading and
iterating towards zero gives $\tr_V\eg^{-tH}\le\eg^{A/t}$
for all $t>0$. This forces $p=0$ and proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:semi}]
If $\dim R_V<\infty$, Li \cite[Theorem~4.11]{Li} gives a
finite strong generating set and the surjection
$R_V\to\gr A(V)$ gives $\dim A(V)<\infty$. Conversely assume
both finiteness conditions. Theorem~\ref{thm:onepoint},
Proposition~\ref{thm:correct} and
Lemma~\ref{lem:moment} give the hypotheses of
Theorem~\ref{thm:support}. Indeed
$\log\ch_{V^H}(t)=A/t+O(1)$ makes the second limsup in
\eqref{eq:bounded} infinite. Hence $I=\ker\eta_V$ is
nilpotent. The algebra $R_V$ is finitely generated and
commutative, so it is Noetherian. Each $I^k/I^{k+1}$ is
therefore a finitely generated module over the finite-dimensional
quotient $R_V/I=\gr A(V)$. There are only finitely many
nonzero successive quotients, giving $\dim R_V<\infty$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rational}]
The forward direction is \cite[Theorem~8.1]{DLM}. Conversely
Theorem~\ref{thm:semi} gives $C_2$-cofiniteness. By
Theorem~\ref{thm:onepoint} every simple admissible module
is ordinary and the full vector of one-point traces satisfies
\eqref{eq:modular}. We check the coordinate convention in
Wang and Yang's criterion.
The complete one-point functions of
\cite[Definitions~2.24 and~2.27]{WY} are $Z_M((2\pi\ii)^D v,\tau)$.
Indeed their coordinate operator is $U\circ (2\pi\ii)^D$, that is,
the composition of $U$ in \eqref{eq:coordinate} with dilation
by $(2\pi\ii)^D$. To see this, both operators conjugate $T$ to
$2\pi\ii(T+D)$ by \cite[Lemma~2.26]{WY} and \eqref{eq:coordinate}.
Write $U_{\mathrm{geom}}$ for the operator in
\cite[Definition~2.24]{WY}. Then
$U_{\mathrm{geom}}^{-1}\circ U\circ(2\pi\ii)^D$ commutes with $T$. It is a
product of exponentials of positive Virasoro modes, since the
dilations cancel after conjugation. Its logarithm is a sum of
positive Virasoro modes, finite on each vector by the lower
bound. A first nonzero term $b_k L(k)$ would contribute
$b_k(k+1)L(k-1)$ to the commutator with $T$, with no other
term of the same degree. This is impossible, since
$L(k-1)=0$ would imply $D=0$ by repeated commutation
with $T$, and then $L(k)=0$. Thus the two operators agree. By \cite[Definition~2.28]{WY} their $S$ acts by
$F(v,\tau)\mapsto F((-\tau^{-1})^D v,-1/\tau)$.
Thus taking
$\gamma=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
in \eqref{eq:modular} gives, for $F_M(v,\tau)=Z_M((2\pi\ii)^D v,\tau)$,
\[
     (S F_V)(v,\tau)=\sum_{M\in\calW}\rho(\gamma)_{V,M}
                         F_M(v,\tau)\qquad(v\in V,\ \tau\in\HH).
\]
The coefficients are independent of $v$ and $\tau$, as required
in \cite[Main Theorem~1.2]{WY}. This proves rationality.
\end{proof}

\begin{example}\label{ex:nonsimple}
There is a nonsimple VOA of CFT type with a finite strong
generating set and semisimple Zhu algebra that is not rational.
We adapt the square-zero lattice extension of Han and Shen
\cite[Proposition~2.4]{HS}, where $L(0)$ acts semisimply on
every weak module. We choose the lattice so that the ideal
also has zero image in Zhu's algebra. For the general notion
of a square-zero extension see \cite[Definition~1.3]{HuangExt}.
For the lattice fields
and the classification of irreducible modules we use
\cite[(3.26) and Theorem~3.3]{DongL}.

Let $\Gamma$ be the $E_8$ lattice, consisting of the vectors in
$\Z^8\cup(\Z+\tfrac12)^8$ whose coordinate sum is even. Write
$\alpha=e_1-e_2$ and put
\[
   L=\{\beta\in\Gamma:(\alpha,\beta)\in2\Z\},\qquad
   \delta=e_2-e_3.
\]
Since $(\alpha,\delta)=-1$, $L$ has index two in $\Gamma$.
Use the decomposition $V_\Gamma=U\oplus M$ with $U=V_L$ and
$M=V_{L+\delta}$. For $s\ne0$ put $D_s=\id_U\oplus s\,\id_M$
and define
\[
        Y_s(a,z)b=D_s^{-1}Y(D_sa,z)D_sb.
\]
Only products of two vectors of $M$ change, each by the
factor $s^2$. The VOA identities are polynomial in $s$
coefficientwise and hold at $s=0$ as well. Call the resulting
VOA $X$. It has the original grading, so it is of CFT type.
The square-zero ideal $M$ has no complement in the adjoint
module. A complement would contain $\vac$ since $M_0=0$
and submodules are stable under $L(0)$. It would then contain
$X$ because $a_{-1}\vac=a$. Thus $X$ is not rational.

Fix a basis of $L$. Use the corresponding eight Heisenberg
states and all $e^\beta$ with $\beta\in\Gamma$ of norm at most
a fixed bound, chosen as follows. For every $\beta$ above the
bound, some basis vector or its negative $a$ satisfies
$(a,\beta)\ge(a,a)$. Such a bound exists because bounded
pairings with a basis bound the norm. Enlarge it to include
the basis vectors and their negatives. The leading term of the field of
$e^a$ on $e^{\beta-a}$ is a nonzero multiple of
$z^{(a,\beta-a)}e^\beta$, unchanged by the specialization.
Since $(a,\beta-a)\ge0$, this leading term is obtained by
a negative mode. Also $\|\beta-a\|<\|\beta\|$. Induction
on squared norm and application of Heisenberg creation
operators now prove finite strong generation.

We have $A(X)=A(U)\oplus I$ as a vector space, with $I$ the
image of $M$, since the projection to $U$ splits the inclusion.
By \cite[Theorem~3.16]{Reg} and
\cite[Theorems~7.2 and~8.1]{DLM}, $A(U)$ is semisimple with
blocks indexed by $L^*/L$.
The four cosets represented by $0,\delta,\alpha/2,\delta+\alpha/2$
have lowest weights
\[
                    0,\quad 1,\quad 1/4,\quad 3/4 .
\]
Indeed $L^*=\Gamma+\Z\alpha/2$ by unimodularity and the index,
and squared norms in each coset are constant modulo $2\Z$.
The last two representatives have squared norms $1/2$ and
$3/2$, hence are minimal. The second coset has no zero
vector and contains $\delta$, of squared norm two.

Write $E_\lambda$ for the simple top corresponding to
$\lambda+L$. Each simple $A(U)$-bimodule is of the form
$E_\lambda\otimes E_\nu^*$. Since $[\omega]$ is central
in $A(X)$, its left and right actions on $I$ agree. The
four distinct lowest weights therefore force $\lambda=\nu$
modulo $L$ in every summand of $I$. The eigenvalues of
$\alpha_0$ on $E_\lambda$ lie in $(\alpha,\lambda)+2\Z$.
Their differences are even integers, so the commutator
with $[\alpha_{-1}\vac]$ has only even eigenvalues on
$E_\lambda\otimes E_\lambda^*$. By Zhu's commutator
formula the map $M\to I$ intertwines $\alpha_0$ with this
commutator. On $M$ the eigenvalues lie in
$(\alpha,\delta)+2\Z=-1+2\Z$. Hence the map is zero and
$A(X)=A(U)$ is semisimple.

For comparison, the rank-one example in
\cite[Proposition~2.4]{HS} has nonsemisimple Zhu algebra.
In their notation $K=\Z a$, $(a,a)=2$, $B=\C[\epsilon]/(\epsilon^2)$
and the extension is
$(V_{2K}\otimes 1)\oplus(V_{a+2K}\otimes\epsilon)$.
Restrict $V_{a/2+K}\otimes B$ to this subalgebra. On the lowest
space the zero mode of $e^a\otimes\epsilon$ takes
$e^{-a/2}\otimes1$ to a nonzero multiple of
$e^{a/2}\otimes\epsilon$, by \cite[(3.26)]{DongL}.
Thus the image of the square-zero ideal in Zhu's algebra is
nonzero, and its square is zero by the star product formula.
\end{example}

\appendix
\renewcommand{\thetheorem}{\Alph{section}.\arabic{theorem}}
\renewcommand{\thesubsection}{\Alph{section}.\arabic{subsection}}
\section{One-point traces for a lower-bounded grading}\label{app:modular}

We prove Theorem~\ref{thm:onepoint} by adapting Liu's proof
of \cite[Theorem~A.1]{Liu}, given in the appendices of that
paper. Two changes are needed. Nonpositive generators can
make the weight of a word small compared with its length,
so we use a second measure to control reordering. Also,
multiplication by the conformal class on the commutator
quotient can have Jordan blocks. We count solutions of the
system at the cusp using generalized eigenspaces.

Throughout this appendix $V$ is strongly finitely generated,
$V_d=0$ for $d<-N$ with $N\in\Z_{\ge0}$, and $A(V)$ is finite
dimensional. We impose no condition on the $C_1$-quotients
of the simple modules.

By \cite[Theorem~7.2]{DLM} there are finitely many simple
admissible modules $M$ up to isomorphism, and their tops are
finite dimensional. The action of $D$ there
is a scalar $h_M$ by centrality of the class of $\omega$. Generation
from the top and the grading commutator give $D=h_M+n$ on level
$n$. Finiteness of the levels will follow from the reordering
argument below.

\subsection{Reordering modes and bounding coefficients}

We adapt the estimates of \cite[Lemma~C.1]{Liu}.
For a positive grading, ordered negative modes give the
usual partition estimate, as in
\cite[Corollary~3.14 and Remark~3.15]{KL}.
Here the commutation step must decrease a positive integer
even when the letters have nonpositive weights.

Take $G_+$ from Lemma~\ref{lem:positive}.
Adjoin a homogeneous basis of $V_{\le0}$ containing $\vac$ to $G_+$
and discard $\vac$, using the empty word for it. Denote the resulting
set by $G$. For a mode product $X=g^1_{m_1}\cdots g^r_{m_r}$ put
\[
 c(g)=\max(1,\wt g),\qquad s(X)=\sum_i c(g^i),\qquad
 B=N+1,\qquad d(X)=\deg X+B s(X),
\]
where $\deg X$ is the sum of the mode degrees.
For a strong word $w=g^1_{-n_1}\cdots g^r_{-n_r}\vac$,
$n_i\ge1$, use $d(w)$ for the last quantity. Each letter contributes
$\wt g^i+n_i-1+B c(g^i)\ge n_i$ to $d(w)$. Thus for
$d\in\Z_{\ge0}$ the set $\mathcal U_d$ of strong words of
size at most $d$ is finite, and $s(w)=O(d)$ on this set.
Include the empty word, of size zero. Word sizes depend on the
expressions, and we keep track of these expressions even when they
represent the same state.

For $g,h\in G$ and $k\ge0$ the finitely many nonzero products
$g_k h$ admit strong word expansions with
\begin{equation}\label{eq:strictcost}
                     s\le c(g)+c(h)-1 .
\end{equation}
For a positive output use Lemma~\ref{lem:positive} and
$\wt(g_k h)\le\wt g+\wt h-1$. A nonpositive output is a linear
combination of single basis vectors and the vacuum. Consequently
in the formula
\begin{equation}\label{eq:swap}
            [g_m,h_n]=\sum_{k\ge0}\binom mk(g_k h)_{m+n-k}
\end{equation}
every expanded commutator preserves the total degree and strictly
decreases $s$ and $d$.

Here and in the sequel a fixed finite family of states is expanded
once in strong words, split into homogeneous parts. To expand a
mode of one of these words on a prescribed level use derivatives
and
\begin{equation}\label{eq:normal}
 (a_{-1}b)_m=\sum_{i<0}a_i b_{m-1-i}
                      +\sum_{i\ge0}b_{m-1-i} a_i .
\end{equation}
If initial and final levels are at most $M_0$, intermediate levels
in this step are at most $M_0+C$. In the first sum the intermediate
level is the final one plus $i+1-\wt a$, and in the second it is
the initial one plus $\wt a-1-i$. There are $O(M_0+1)$ nonzero
choices. Fixed derivatives introduce only polynomial factors in
the indices. Iterating the fixed number of steps gives a coefficient
sum bounded by $(2+M_0)^C$ and the same intermediate bound after
enlarging $C$. The value of $s$ is at most that of the original
strong word. All coefficient sums in this appendix are sums of
absolute values.

\begin{lemma}\label{lem:wordbounds}
Fix a finite family of homogeneous states and a constant
$C_0\ge0$. The constants $C$ below may depend on $V$, $G$,
the family, its chosen strong word expansions and $C_0$.
They are uniform in $M\in\calW$ and the specified levels.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\dim M(n)\le\exp(C\sqrt{n+1})$ for every $n\ge0$.
\item For $M_0,L\ge1$ one can choose norms on all levels through
$M_0$ so that a product of $l\le L$ modes of the fixed
states, with initial, intermediate and final levels in
$[0,M_0]$, has operator norm at most
$(2+M_0+L)^{C(l+1)}$.
\item Let at most two such modes of total degree $\delta$ act on
$w\in\mathcal U_d$, with intermediate and output weights at most
$d+C_0$. The result has an expansion in strong words $w'$ with
\[
 d(w')\le d(w)+\delta+B s_0,\qquad
 \text{coefficient sum}\le\exp(C(d+1)\log(d+2)),
\]
where $s_0$ is an upper bound on $s$ in the expansions of the
inserted states together. For a single $g_m$ take $s_0=c(g)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Order modes with positive degrees first and refine to a total order.
Induction on $s$ and then on inversions using \eqref{eq:swap}
places every word in order. Applied to the top, negative degrees
kill and zero degrees preserve the top. The simple module is spanned
by these words on the top since \eqref{eq:normal} expands arbitrary
modes there. Each generator has only one mode of each positive
degree, giving
\[
 \sum_{n\ge0}\dim M(n)\eg^{-tn}\le
       \dim M(0)\prod_{k\ge1}(1-\eg^{-tk})^{-|G|}\quad(t>0).
\]
The logarithm of the product is bounded by
$|G|\sum_{j\ge1}1/(tj^2)$. Take $t=(n+1)^{-1/2}$ for (a).

For (b) let $x=2+M_0+L$ and $K=B_0 x^{B_0}$ with $B_0$ fixed
sufficiently large. Use a fixed top norm and the quotient norms
\[
 \|v\|_n=\inf_{v=\sum_X Xu_X}\sum_X K^{s(X)}\|u_X\|_0 ,
\]
over all products of positive-degree generator modes of degree $n$
applied to top vectors. This is a quotient of a finite-dimensional
normed space. Attach the $l$ modes before a product $X_0$. Expanding
them gives products of $s\le s(X_0)+Cl=O(x)$, with coefficient sum
at most $x^{Cl}$ and levels at most $M_0+C$.
Move nonpositive-degree modes to the right, preserving order within
the two groups. Swapping adjacent modes of degrees $k\le0$ and $l'>0$
replaces the intermediate level $n+l'$ by $n+k$, where
$n$ is the input level of the pair. This cannot increase
the maximum level. A commutator followed by its expansion
can increase that maximum by a fixed constant and decreases
$s$ by at least one. Thus along every branch there
are $O(x)$ replacements and all levels and indices stay $O(x)$.

One grouping of a word $X$ requires at most $s(X)^2$ direct swaps.
Leave all commutator terms for the induction on $s$. Their coefficient
sum in this grouping is bounded by a fixed polynomial $P(x)$ by
\eqref{eq:normal}, \eqref{eq:swap} and the fixed range of $k$.
Choose $K\ge2P(x)$ also dominating the norms of every degree-zero
generator mode on the tops. Induction gives
$\|Xu\|\le2K^{s(X)}\|u\|_0$ on top vectors for each product in
this calculation. In fact the directly grouped term costs at most
$K^{s(X)}\|u\|_0$, and all commutators together cost at most
$2P(x)K^{s(X)-1}\|u\|_0$. Taking the infimum over the input
expansions proves (b). The same quotient norms can be defined on
higher intermediate levels with this fixed $K$ when needed.

For (c) use levels on $V$ given by weight plus $N$, and move
nonnegative \emph{indices} to the right. Initial levels throughout
the given strong word are bounded by $d+N$ because its suffixes
have size at most $d$. A direct swap of $g_m h_n$ with $m\ge0$,
$n<0$ can now increase the intermediate level. The new one is at
most the input level of the pair plus $\max_{g\in G}(\wt g-1)_+$.
There are $O(d+1)$ replacements along a branch and at most
$O((d+1)^2)$ direct swaps between them. Hence levels and mode indices
are bounded by $O((d+1)^3)$. The coefficient sum for one grouping
is still polynomial in $d+2$. The same induction with
$K=B_0(d+2)^{B_0}$ bounds the output coefficient sum by the claimed
exponential, since the directly grouped term kills the vacuum or
is a single strong word. Total degree is preserved and $s$ never
increases, giving the size bound.
\end{proof}

\subsection{Convergence and covariance}

We follow \cite[Proposition~C.2 and Lemma~B.2]{Liu}, keeping
the size $d$ in the sector estimates.

Use $\mathcal S$ as in Section~\ref{sec:prelim} and put
$s=-2\pi\ii\tau$, $x=\Re s$, so $q=\eg^{-s}$. Write
$F_w(s)=F(w,\tau)$ for $F\in\mathcal S$.

\begin{lemma}\label{lem:sector}
All one-point series converge locally uniformly in $\HH$. For every
$F\in\mathcal S$ and $0<\theta<\pi/2$ there is $C$ independent of
$d,w,s$ with
\begin{equation}\label{eq:sector}
 |F_w(s)|\le \eg^{Cx}(2+x+d)^{C(d+1)}
 \quad (x\ge1,\ |\arg s|\le\theta,\ w\in\mathcal U_d).
\end{equation}
Furthermore
\begin{equation}\label{eq:cov}
 F_{a_0v}=F_{a(P)v}=0,\qquad F_{\omega(J)v}=-\partial_s F_v .
\end{equation}
\end{lemma}
\begin{proof}
Changing variables in \eqref{eq:coordinate} gives
\[
 U(a_m v)=\Res_y(\log(1+y))^m Y((1+y)^{D-1}Ua,y)Uv\,dy .
\]
On a generator the coefficient sum for modes of index $m+p$, $p\ge0$,
is bounded by $C^{1+|m|+p}$, by Cauchy's estimate on a fixed small
circle for $(\log(1+y)/y)^m(1+y)^{D-1}Ua$. Each increment $p$
lowers the output weight by at least $p$. Thus along a word of size
at most $d$ the total increment is at most $d+N$. The length is
at most $d$, the sum of absolute indices is at most $2d+N$ and
the coefficient sum is at most $(d+2)^{C(d+1)}$ after counting the
choices of increments.

To compute zero modes on $M(n)$ apply
\[
 (a_m v)_k=\sum_{i\ge0}(-1)^i\binom mi
           \big(a_{m-i}v_{k+i}-(-1)^m v_{k+m-i}a_i\big)
\]
recursively. The intermediate level is the final one plus
$m-i+1-\wt a$ or the initial one plus $\wt a-1-i$. Thus all levels
are at most $n+C(d+1)$ and $i=O(n+d+2)$ throughout. For $m=-r<0$
use $|\binom{-r}i|\le(r+i)^r$, and for $m\ge0$ use $2^m$ for the
coefficient sum. With Lemma~\ref{lem:wordbounds}(b) applied to the
finite family of homogeneous components of the $Ug$, this gives
\[
 |\tr_{M(n)}o(Uw)|\le \dim M(n)(2+n+d)^{C(d+1)} .
\]
Part (a) implies the asserted convergence. On the sector the identity
$\operatorname{Im}(\gamma\tau)=\operatorname{Im}\tau/|j_\gamma|^2$
gives $\operatorname{Im}(\gamma\tau)\ge c_1/x$ and
$|\gamma\tau|\le c_2 x$ for each fixed $\gamma$. The factor
$j_\gamma^{-\wt w}$ costs at most $C^{d+1}(1+x)^N$.
In the resulting sum use half of the decay $\eg^{-c_3 n/x}$ to
absorb the polynomial in $n$, at cost
$(2+x+d)^{C'(d+1)}$. Completing the square in $\sqrt n$ for the
other half and using (a) costs $\eg^{C'x}$ with a constant independent
of $d$. This proves \eqref{eq:sector}.

For \eqref{eq:cov} apply Lemma~\ref{lem:trace} and the identities
of \cite[(B.4)]{Liu}, with $j=j_\gamma$,
\[
 j^{-1}J(z/j,\gamma\tau)=J(z,\tau)+\frac{c_\gamma z}{2\pi\ii j},
 \qquad
 j^{-2}P(z/j,\gamma\tau)=P(z,\tau)-\frac{c_\gamma}{2\pi\ii j}.
\]
To see the first identity, $J$ is odd, with simple poles of
residue one on $2\pi\ii(\Z+\tau\Z)$. Its increments for
$2\pi\ii$ and $2\pi\ii\tau$ are $0,-1$, as follows by
shifting the geometric series in \eqref{eq:J}. Since
$1/j=a_\gamma-c_\gamma\gamma\tau$ and
$\tau/j=-b_\gamma+d_\gamma\gamma\tau$, the transformed
kernel has increments $c_\gamma/j,-d_\gamma/j$.
The difference between the two sides is thus entire, doubly
periodic and odd, hence zero. Differentiate for the second
identity.
For $F=Z_M|_\gamma$ the identity for $a_0v$ follows by
homogeneity. The constant correction for $P$ contributes
a multiple of $F_{a_0v}$ and hence vanishes. To check the
sign for $J$, take $v\in V_d$ and write $\tau'=\gamma\tau$.
The substitution $z=jw$ in the transformed residue gives
\[
 F_{\omega(J)v}
 =j^{-d-2}\frac{1}{2\pi\ii}\frac{\partial Z_M}{\partial\tau'}
                       (v,\tau')
   -\frac{c_\gamma}{2\pi\ii j}\,F_{\omega_1v}
 =\frac{1}{2\pi\ii}\partial_\tau
        \big(j^{-d}Z_M(v,\gamma\tau)\big).
\]
Here $\omega_1v=dv$ and $\partial_\tau(\gamma\tau)=j^{-2}$.
This proves \eqref{eq:cov} for all integral weights.
\end{proof}

\subsection{Reduction at the cusp}

The reduction below follows \cite[Lemma~D.1]{Liu}.
We keep a basis of the entire commutator quotient in place
of the representatives dual to simple top traces.

In this subsection set
\[
 J_0(z)=\frac{\eg^z}{\eg^z-1},\qquad
 P_0(z)=-J'_0(z)=J_0(z)^2-J_0(z).
\]
The constant coefficients in $q$ of $J$ and $P$ are
$J_0-1/2$ and $P_0$, respectively. Write $a*b=a(J_0)b$
and $a\circ b=a(P_0)b$. Substitution of $x=\eg^z-1$ in
\eqref{eq:coordinate} gives
$U(a*b)=(Ua)*_V(Ub)$ and $U(a\circ b)=(Ua)\circ_V(Ub)$.
The residue uses just finitely many modes even for negative weights
in the binomial expansion. Also $U(a_0b)$ represents the commutator
of $Ua,Ub$ in $A(V)$ \cite[(2.1.4)]{Zhu}. Thus $U$
identifies the quotient by the span of all $a\circ b$ and
$a_0 b$ with $\mathrm{HH}_0(A(V))$. Write
$\eta$ for the quotient map and choose states $e_1,\ldots,e_h$
mapping to a basis. Since $[U\omega]=[\omega]-c/24$ is central,
multiplication by this class acts on the quotient. Put
\[
 z_F=(F_{e_i})_{i=1}^h,\qquad
 \eta(\omega*e_i)=\sum_{j=1}^h\Lambda_{ij}\eta(e_j).
\]
Also choose a finite set $\mathcal A$ representing a basis
modulo just the circle products, with $\vac\in\mathcal A$.

\begin{lemma}\label{lem:cusp}
There are constants $0<q_0<1$, $K_0>0$ and an integer
$D_0\ge1$ with the following property. For every
$d\in\Z_{\ge0}$ and $w\in\mathcal U_d$, there are coefficients
independent of $F$ such that for all $F\in\mathcal S$ and
$0<|q|\le q_0$,
\begin{align}
 F_w&=\sum_i p_{wi}F_{e_i}+
        q\sum_{v\in\mathcal U_{d+D_0}}p_{wv}(q)F_v,\label{eq:reduction}\\
 z_F'+\Lambda z_F&=q\sum_{v\in\mathcal U_{D_0}}h_v(q)F_v .
                                               \label{eq:system}
\end{align}
The prime denotes $\partial_s$. The $p_{wi}$ are constants.
The functions $p_{wv}$ and $h_v$ are holomorphic on a
neighborhood of $|q|\le q_0$, and the vector functions $h_v$
are independent of $d,w$. Uniformly for $|q|\le q_0$ we have
\[
   \sum_i|p_{wi}|+\sum_v|p_{wv}(q)|\le\exp(P_d),
        \qquad P_d=K_0(d+1)^2\log(d+2).
\]
\end{lemma}
\begin{proof}
Write $P=P_0+qE$. By \eqref{eq:cov} and integration by parts
applied to the translates $T^k a$,
\begin{equation}\label{eq:D2}
 F_{a(P_0^{(k)})v}
    =-q\sum_{r\ge0}([z^r]\partial_z^k E) F_{a_r v}.
\end{equation}
Here $E$ is holomorphic for $|z|\le2$ and $|q|\le q_0$ with
$q_0$ sufficiently small. The coefficients on the right are
bounded by $C^{k+1}k!$ before the factor $q$, by Cauchy's estimate.
For any fixed finite family in $\ker\eta$,
\eqref{eq:D2} and $F_{a_0b}=0$ express its traces as $q$ times
traces on finitely many fixed strong words with bounded holomorphic
coefficients. Thus each $F_a$ for $a\in\mathcal A$ has the required
expansion with constant coefficients given by the coordinates
of $\eta(a)$. The same calculation for
$\omega*e_i-\sum_j\Lambda_{ij} e_j$ gives
\eqref{eq:system}, since the constant term of $\omega(J)e_i$ is
$\omega*e_i-\omega_0e_i/2$ and the higher $q$ terms have regular
kernels at $z=0$.

We prove \eqref{eq:reduction} with $F_{a*w}$ on the left,
$a\in\mathcal A$, by induction on $d(w)$. The empty word was just
treated. Let $w=g_{-n}v$, $n\ge1$, of size $d$. Replace the first
mode by $g(J_0)$ for $n=1$ and by
$(-1)^{n-2}g(P_0^{(n-2)})/(n-1)!$ for $n\ge2$. The differences
are combinations of $g_m v$ with $m\ge0$. By the precise bound in
Lemma~\ref{lem:wordbounds}(c) their strong words have size at most
\begin{equation}\label{eq:strictsize}
 d(v)+\wt g-m-1+B c(g)=d-n-m\le d-1 .
\end{equation}
Thus all these terms under $a*$ can be reduced inductively.

For $n\ge2$ commute $a(J_0)$ past $g(P_0^{(n-2)})$. The commutator
is
\[
       \sum_{j\ge0}(a_jg)(J_0^{(j)}P_0^{(n-2)})/j!.
\]
Each kernel is a linear combination of derivatives of $P_0$, since
$P_0^{(k)}$ is divisible by $P_0$ as a polynomial in $J_0$ and has
degree $k+2$ there. Apply \eqref{eq:D2} both to the commutator and
to the term after interchange.

For $n=1$ use the residue form of the Jacobi identity
\cite[(D.6)]{Liu}. With $\widetilde f(y)=f(-y)$ it reads
\begin{equation}\label{eq:D6}
 (a(f)g)*v=\sum_{k\ge0}\frac{(-1)^k}{k!}
   \left\{ a(f^{(k)})\big(g(y^kJ_0)v\big)
          -g(J_0\widetilde f^{(k)})(a_k v)\right\}.
\end{equation}
Indeed expand $f(x-y)$ in powers of $y$ in the first product
and $\widetilde f(y-x)$ in powers of $x$ in the second.
For a fixed $v$ both sums truncate, since $y^kJ_0(y)$
starts at order $k-1$ and $a_kv=0$ for large $k$.
For $f=J_0$ the first term at $k=0$ is $a*(g*v)$.
Every other outer kernel is in the derivative span of $P_0$
because $J_0'=-P_0$ and $J_0\widetilde J_0=-P_0$. Write $a*g$
as a linear combination of members of $\mathcal A$ and finitely
many circle products $b\circ c$. Each resulting $F_{a'*v}$ is
covered by induction since $d(v)\le d-1$. For $(b\circ c)*v$ use
\eqref{eq:D6} again with $f=P_0$. All outer kernels now admit
\eqref{eq:D2}.

There are only finitely many pairs $a,g$ and thus a fixed finite
set of states in all the decompositions. After \eqref{eq:D2} the
terms carrying $q$ have inputs $b_r v$ or $b_r c_m v$, with
$r\ge0,\ m\ge-1$ and $b,c$ from a fixed finite family. Their total
mode degrees have a fixed upper bound, as do the increments at
intermediate stages. Hence by Lemma~\ref{lem:wordbounds}(c)
their output sizes are at most $d(v)+D_0$ with $D_0$ independent
of $d$. We can use the same $D_0$ for the initial fixed expansions.

For the coefficient bound all nonzero indices $r,|m|$ are
$O(d+1)$ by the ordinary lower bound $-N$. So are the derivative
orders, since $n\le d$, $a_jg$ truncates uniformly and
$y^k J_0$ starts at $y^{k-1}$. The principal part of $P_0^{(j)}$
is the single term $(-1)^j(j+1)!z^{-j-2}$, so the coefficients
in its derivative basis are read off by residues. On $|z|=1$,
Cauchy's estimate on circles of radius $1/2$ bounds the $j$th
derivatives of $J_0,P_0$ by $C^{j+1}j!$. This bounds the kernel
coefficients, including the remainders of the first mode replacement.
Using \eqref{eq:D2}, the polynomial number of mode choices and
Lemma~\ref{lem:wordbounds}(c), the coefficient sum in one step
is at most $\exp(C(d+1)\log(d+2))$.

Only terms without $q$ are reduced further in this induction.
By \eqref{eq:strictsize} and the decrease from $w$ to $v$, each
such step decreases size by at least one. Thus the product of the
bounds from size $d$ to zero is at most $\exp(P_d)$ after enlarging
$K_0$, and every term carrying $q$ stays in $\mathcal U_{d+D_0}$.
Taking $a=\vac$ proves the lemma.
\end{proof}

\subsection{Uniqueness and dimension}

\begin{lemma}\label{lem:flat}
Let $F\in\mathcal S$. If $F_v(x)=O_{v,a}(\eg^{-ax})$ on the
positive real axis for every $v$ and every $a>0$, then $F=0$.
\end{lemma}
\begin{proof}
Following the proof of \cite[Proposition~E.1]{Liu}, we first extend the decay
from the positive axis to every closed sector
$|\arg s|\le\theta<\pi/2$. The uniform size increment $D_0$
in \eqref{eq:reduction} will then give a bound of the form
$\exp(-c|s|^{4/3})$ on a sector of opening greater than
$3\pi/4$.

Fix $v\in V$, $a>0$ and $\theta<\theta'<\pi/2$.
Use \eqref{eq:sector} on the larger sector to bound $F_v$
by $O(\eg^{Ax})$ for some $A>0$. Choose $L,M>0$ with
$L-M\tan\theta\ge a$ and $L-M\tan\theta'\le-A-1$.
On $0\le\arg s\le\theta'$ apply the maximum principle to
\[
          F_v(s)\exp((L+\ii M)s-\epsilon\eg^{-\ii\theta'}s^2)
\]
outside a fixed inner circle. The quadratic term has strictly
negative real part there for $\epsilon>0$. Send the outer radius
to infinity and then $\epsilon$ to zero. The bound on the
inner circle is uniform for $0<\epsilon\le1$. We obtain
$F_v(s)=O_{v,a,\theta}(\eg^{-ax})$ on the smaller upper
sector. Changing both signs of $\ii$ gives the same bound
on the lower sector.

Fix $3\pi/8<\theta<\pi/2$, and
$a>\max(0,1+\max_{\lambda\in\Spec\Lambda}\Re\lambda)$. Set
$M_d(s)=\eg^{ax}\max_{w\in\mathcal U_d}|F_w(s)|$ with $x$ large
enough for Lemma~\ref{lem:cusp}. Iterate \eqref{eq:reduction} a
fixed number $n_0>a+C$ of times, where $C$ is the constant in
\eqref{eq:sector}. At each step expand only the terms with the
accumulated power of $q$. The last remainder has factor $q^{n_0}$
and size at most $d+n_0D_0$. All other terms use $z_F$ with its
sectorial decay. Thus
\begin{equation}\label{eq:Md}
 M_d(s)\le\exp(C'(d+1)^2\log(d+2))(2+x+d)^{C'(d+1)} .
\end{equation}
Horizontal rays to the right stay in the sector. By rapid decay,
integration of \eqref{eq:system} gives
\[
 z_F(s)=-\int_0^\infty \eg^{t\Lambda}\eg^{-(s+t)}
       \sum_{v\in\mathcal U_{D_0}} h_v(\eg^{-(s+t)}) F_v(s+t)\,dt.
\]
Take $\kappa=(a+1-\max_{\lambda\in\Spec\Lambda}\Re\lambda)/2>0$,
so $\|\eg^{t\Lambda}\|\eg^{-(a+1)t}\le C\eg^{-\kappa t}$ for
$t\ge0$, and put
$\mathcal K f(s)=f(s)+\int_0^\infty\eg^{-\kappa t}f(s+t)\,dt$.
Substitution into \eqref{eq:reduction} gives, increasing $K_0$,
\[
 M_d(s)\le\eg^{-x+P_d}\mathcal K M_{d+D_0}(s)
 \le\exp\Big(-nx+\sum_{j=0}^{n-1}P_{d+jD_0}\Big)
                      \mathcal K^n M_{d+nD_0}(s).
\]
Apply \eqref{eq:Md} at the total displacement $t$.
For $A_0=2+x+d+nD_0$ and $p=C'(d+nD_0+1)$ one has
$(A_0+t)^p\le(A_0+2p/\kappa)^p\eg^{\kappa t/2}$.
The resulting integral factor is at most $(1+2/\kappa)^n$.
For fixed $d$ the logarithm of the bound is thus at most
\[
      -nx+C_d(n+1)^3\log(n+2)+C_d(n+1)\log(2+x+n).
\]
With $n=\lfloor x^{1/3}\rfloor$ this yields
$|F_w(s)|\le\exp(-c_w|s|^{4/3})$ throughout the sector at large $x$.

If $F_w$ is nonzero, choose $R$ large with $F_w(R+1)\ne0$ and
$3/4<\alpha<2\theta/\pi$. The holomorphic function
\[
          G(\xi)=F_w\left(R+
                   \left(\frac{1+\xi}{1-\xi}\right)^\alpha\right)
\]
on the disk, with the right half-plane branch, is bounded by one.
On $\xi=r\eg^{\ii\varphi}$ with $|\varphi|\le1-r$ the modulus of
the argument of $F_w$ is at least $c(1-r)^{-\alpha}$. The circle
average of $\log|G|$ is at most $-c'(1-r)^{1-4\alpha/3}$, which
tends to $-\infty$, contrary to Jensen's lower bound $\log|G(0)|$.
Thus $F_w$ vanishes for every strong word $w$. These words
span $V$, so $F=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:onepoint}]
We use the filtration by rates of decay in
\cite[Appendix~F, (F.1)]{Liu}. On each successive quotient
we take a vector limit for every generalized eigenspace.
In any finite-dimensional
subspace $E\subseteq\mathcal S$, let $E_b$ consist of functions
whose value on each fixed input is $O(\eg^{-bx})$ on the positive
axis. By \eqref{eq:sector}, $E_{b_0}=E$ for a sufficiently negative
$b_0$. Choose it below the smallest real part of an eigenvalue
of $\Lambda$ so that every $b_k=b_0+k/2$, $k\ge0$, avoids
all these real parts. Write $b=b_k$ and
$b'=b+1/2$. For $F\in E_b$ the right side of \eqref{eq:system}
is $O(\eg^{-(b+1)x})$.

Project to the generalized eigenspace of an eigenvalue
$\lambda$ of $\Lambda$, writing the projected vector and
restricted operator as $y$ and $B$. If $\Re\lambda<b'$,
the limit of $\eg^{xB}y(x)$ exists by integration. It is
automatically zero when $\Re\lambda<b$. For zero limit,
integration from infinity gives $y(x)=O(\eg^{-(b+1)x})$,
since $\|\eg^{tB}\|\le C(1+t)^{h-1}\eg^{t\Re\lambda}$.
For $\Re\lambda>b'$ integration from a fixed point instead
gives $y(x)=O(\eg^{-b'x})$, since both $\Re\lambda$ and
$b+1$ strictly exceed $b'$. The limits for
$b<\Re\lambda<b'$ vanish on $E_{b'}$. Conversely, if all
these limits vanish, then $z_F(x)=O(\eg^{-b'x})$ by the
preceding estimates. For each fixed strong word, the second
term in \eqref{eq:reduction} is $O(\eg^{-(b+1)x})$.
Consequently $F\in E_{b'}$. The limits therefore induce
an injection of $E_b/E_{b'}$ into the direct sum of the
generalized eigenspaces in the strip, so
\[
 \dim(E_b/E_{b'})\le
   \sum_{b<\Re\lambda<b'} \dim\ker(\Lambda-\lambda I)^h .
\]

Beyond all the real parts the filtration stabilizes, necessarily
at zero by Lemma~\ref{lem:flat}. Summing the bounds gives
$\dim E\le h$. This proves \eqref{eq:HHbound}. The semisimple
case follows as explained after \eqref{eq:modular}.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies\\
in the manuscript preparation process}
\phantomsection\addcontentsline{toc}{section}{Declaration of generative AI and AI-assisted technologies}
The author used Astra6.3 in preparing this manuscript.
The author takes full responsibility for its content.

\clearpage
\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{1pt}
\urlstyle{same}
\phantomsection
\noindent\small\emph{Note.} For works with an arXiv identifier, numbered
results and page references follow the version listed here.

\end{document}